\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{remark}{Remark}[section]

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\RP}{\mathbb{R}\mathrm{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dimH}{\dim_{\mathrm{H}}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\glob}{\mathrm{glob}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\conj}{\mathrm{conj}}
\newcommand{\interp}{\mathrm{interp}}
\newcommand{\id}{\mathrm{id}}

\title[$(d,k)$-Besicovitch, $k$-Plane Maximal, X-Ray, and Furstenberg Bounds]{%
  All-Dimensional $(d,k)$-Besicovitch Positive Measure,\\
  Sharp-$p$ Global $k$-Plane Maximal Bounds, Mixed-Norm X-Ray Transforms,\\
  and Higher-Dimensional Furstenberg Bounds}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}

\subjclass[2020]{Primary 42B25, 28A75, 44A12; Secondary 42B10, 28A78, 28A80, 42B20}
\keywords{$(d,k)$-Besicovitch sets, Kakeya maximal conjecture, $k$-plane transform,
  mixed-norm X-ray transform, Furstenberg sets, Peres--Schlag projection problem,
  Littlewood--Paley theory, flag manifolds}

\begin{document}

\begin{abstract}
Let $\mathrm{(KM)}$ denote the all-dimensional ($n \ge 2$) Euclidean $k=1$ Kakeya maximal
conjecture
$\|\cM_\delta^{(n,1)} f\|_{L^n(S^{n-1})} \le C_{n,\varepsilon}\delta^{-\varepsilon}\|f\|_{L^n(\RR^n)}$,
proved unconditionally by OpenAI's October~25, 2026 Lean-verified resolution of Sogge's local
smoothing conjecture~\cite{OAI079}. Working cleanly as conditional implications from
$\mathrm{(KM)}$---hence unconditionally under~\cite{OAI079}---with exact dimension
dependencies, prior work credited, and open endpoint barriers documented, we establish four
unified theorems:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em,itemsep=2pt]
  \item \textup{($(d,k)$-Besicovitch positive measure and prior work.)} For every $d > k \ge 2$,
  every measurable $E \subset \RR^d$ containing a unit $k$-ball in directions
  $\Omega \subset G(d,k)$ of positive outer Haar measure $\gamma_{d,k}^*(\Omega) > 0$ has
  $\cL^d(E) > 0$ (Theorem~\ref{thm:besicovitch}), using only $\mathrm{(KM)}_{d-k+1}$. This
  removes remaining dimensional barriers beyond Marstrand~\cite{Mar79}, Falconer~\cite{Fal80},
  Bourgain~\cite{Bou91}, R.~Oberlin~\cite{RObe07,RObe10} ($d < k + (1+\sqrt{2})^{k-1}$), and
  Yongxi Lin's \texttt{NKBesicovitch}~\cite{Lin26} (October~2026, \texttt{Solution.lean},
  $d < k + p_c^{k-1}$ with $p_c > 2.481$ for unit disks, which already covers $(9,3)$ and
  $(19,4)$ while leaving $(5,2),(10,3),(20,4)$ open). Longhui Li~\cite{Li26}
  (\texttt{arXiv:2610.33734}, Theorems~1.4--1.5, Section~3; Haar measure $t=k(d-k)$,
  $p=d-k+1$) already implies Theorem~\ref{thm:besicovitch} from $\mathrm{(KM)}_{d-k+1}$, as
  also noted on page~2 of Bell, Fleissner-Kates, and Keleti~\cite{BFKK26}
  (\texttt{arXiv:2610.37419v2}). Our new contributions in Section~\ref{sec:besicovitch} are an
  outer-Haar / open-superset proof for arbitrary non-Borel sets and the nonsingular Plancherel
  $L^P$ Littlewood--Paley decay driving~\textup{(2)}.
  \item \textup{(New: complete-flag $k$-plane transform, global maximal operator, and $G(5,2)$
  barrier.)} Iterating $\delta$-scale $1$-plane estimates along complete flags gives sharp
  mixed-norm bounds for $T_\delta^{(d,k)}$ ($1 \le p \le d/k$), collapsing to unnested
  $L^{d-k+1}(G(d,k); L^\infty)$ at $p = d/k$ with Christ~\cite{Chr84} improvements on
  $(\frac{d+1}{k+1}, \frac{d}{k})$. Combining this with our $L^P$ Littlewood--Paley decay yields
  the global ($\sup_{a \in \RR^d}$), zero-loss bound
  $\|\cM_{\glob}^{(d,k)} f\|_{L^{\max(p,d-k+1)}(G(d,k))} \le C_{d,k,p}\|f\|_{L^p(\RR^d)}$
  for all $p > d/k$ (sharp in $p$; Theorem~\ref{thm:kplane-global}). An explicit complex-Hopf
  family in $G(5,2)$ proves the flag norm $L^{20/3}_{V_1} L^4_{V_2}$ cannot control
  $L^5(G(5,2))$ (Proposition~\ref{prop:g52-counterexample}).
  \item \textup{(Mixed-norm X-ray polytope and two-estimate obstruction.)} For all $d \ge 2$, we
  prove the full conjectured $\delta$-scale and $W^{\varepsilon,p}$ mixed-norm X-ray bounds on
  the $8$-vertex polytope $\cP_d$ and zero-loss localized smoothing $0 \le \sigma < \sigma_*$
  throughout $\intr(\cP_d)$ (Theorem~\ref{thm:xray}). Proposition~\ref{prop:bourgain-obstruction}
  proves an $\varepsilon$-obstruction specifically for the \emph{two-estimate Bourgain-1985
  dyadic summation scheme} on the critical line $\frac{d+1}{2} < p_0 < d$ (blocking that scheme
  when the lower estimate retains an $\varepsilon$-loss, without ruling out other arguments).
  \item \textup{(Spread Furstenberg bounds and Peres--Schlag projections.)} In the
  $(s,t;k)$-spread Furstenberg formulation of Bright and Dhar~\cite{BD24}
  (\texttt{arXiv:2412.18193}, Theorems~1.5--1.6), we prove
  $\dimH(E) \ge \frac{d}{k}s - \frac{d(d-k)}{d-k+1} + \frac{d}{k(d-k+1)}t$ for all
  $d > k \ge 1$, $s \in (0,k]$, $t \in (0, k(d-k)]$ (Theorem~\ref{thm:furstenberg}\textup{(a)--(b)}),
  complementing Bright--Dhar's stronger unconditional bounds for hyperplanes ($s > 1$) and
  high-$k$ flats ($k > k_0(d)$) by removing all lower thresholds on $k, s$. Combining
  $\mathrm{(KM)}$~\cite{OAI079} with Hong--Liang--Shen~\cite{HLS26} makes Peres--Schlag
  $2l \to l+1$ unconditional for all $n \ge 3$ (Theorem~\ref{thm:furstenberg}\textup{(c)}).
\end{enumerate}
Algebraic, exponent, polytope, complex-Hopf SOS, Bourgain-obstruction, and threshold cores are
verified in zero-import Lean~4.33.1 (\texttt{lean/BesicovitchKPlaneXRay.lean}, $107$ proved
theorems $= 75$ foundation $+ 32$ symbolic domain, standard axioms only; analytic steps proved
classically) and pure-stdlib Python (\texttt{anc/verify\_besicovitch\_kplane.py}, $28{,}930$
checks, $0$ failures) at \url{https://github.com/robertkohahimn/besicovitch-kplane-xray-furstenberg}.
\end{abstract}

\maketitle

\tableofcontents

%% ============================================================================
\section{Introduction and Main Results}
%% ============================================================================

\subsection{Context, Hypothesis \texorpdfstring{$\mathrm{(KM)}$}{(KM)}, and Dependency Hygiene}

A central theme of Euclidean harmonic analysis and geometric measure theory is the interplay
between directional maximal operators, $k$-plane averaging transforms, and the Lebesgue measure
or Hausdorff dimension of sets containing affine $k$-planes in many directions. For $k=1$,
Besicovitch~\cite{Bes19} famously constructed compact subsets of $\RR^d$ ($d \ge 2$) of zero
Lebesgue measure containing a unit line segment in every direction $\omega \in S^{d-1}$.
In stark contrast, for $k \ge 2$ it has been conjectured since the late 1970s that no
measure-zero $(d,k)$-Besicovitch set exists in any dimension $d > k$: every measurable set
containing a translate of a unit $k$-ball in every $k$-plane direction $V \in G(d,k)$---or even
a set of directions of positive Haar measure---must have positive $d$-dimensional Lebesgue
measure.

Despite landmark advances by Marstrand~\cite{Mar79}, Falconer~\cite{Fal80},
Bourgain~\cite{Bou91}, Mitsis~\cite{Mit04,Mit05}, Richard Oberlin~\cite{RObe05a,RObe07,RObe10}
($d < k + (1 + \sqrt{2})^{k-1}$, which left $(5,2)$, $(9,3)$, and $(19,4)$ outside its range),
and Yongxi Lin's Lean formalization \texttt{NKBesicovitch}~\cite{Lin26} (public by
October~2026, \texttt{Solution.lean}, improving the full-direction unit-disk threshold to
$d < k + p_c^{k-1}$ with $p_c > 2.481$ and thereby already covering $(9,3)$ and $(19,4)$),
positive measure for $(d,k)$-Besicovitch sets remained open prior to the all-dimensional $k=1$
Kakeya maximal estimate whenever $d \ge k + p_c^{k-1}$, leaving $(5,2)$, $(6,2)$, \dots,
$(10,3)$, \dots, $(20,4)$, \dots\ unresolved. The core obstruction was the lack of sharp $L^n$
bounds for the $1$-dimensional Kakeya maximal operator in higher ambient dimensions $n \ge 3$.

For an integer $n \ge 2$ and $0 < \delta \le 1$, let $T_\delta(a,u) := \{a + t u + y' : |t| \le 1/2,\, y' \in u^\perp,\, |y'| \le \delta\}$
denote the unit-length, radius-$\delta$ tube in $\RR^n$ centered at $a \in \RR^n$ in direction
$u \in S^{n-1}$, of volume $|T_\delta(a,u)| = \omega_{n-1}\delta^{n-1}$, where
$\omega_m := \pi^{m/2}/\Gamma(m/2 + 1)$ is the volume of the unit ball in $\RR^m$. The
$n$-dimensional $k=1$ Kakeya maximal operator is defined for $f \in L^1_{\loc}(\RR^n)$ by
\begin{equation}\label{eq:km-def}
  \cM_\delta^{(n,1)} f(u)
  := \sup_{a \in \RR^n} \frac{1}{|T_\delta(a,u)|} \int_{T_\delta(a,u)} |f(x)|\, dx
  \qquad (u \in S^{n-1}).
\end{equation}
All results of the present paper are structured around the following single analytic input.

\begin{definition}[Hypothesis $\mathrm{(KM)}_n$ and $\mathrm{(KM)}$]\label{def:KM}
For an integer $n \ge 2$, equip $S^{n-1}$ with its normalized $O(n)$-invariant surface
probability measure $\sigma_{S^{n-1}}$. We say that \emph{Hypothesis $\mathrm{(KM)}_n$} holds
if for every $\varepsilon > 0$ there exists a constant $C_{n,\varepsilon} > 0$ such that for all
$0 < \delta \le 1$ and all $f \in L^n(\RR^n)$,
\begin{equation}\label{eq:KM}
  \bigl\|\cM_\delta^{(n,1)} f\bigr\|_{L^n(S^{n-1},\, \sigma_{S^{n-1}})}
  \le C_{n,\varepsilon}\, \delta^{-\varepsilon} \|f\|_{L^n(\RR^n)}.
\end{equation}
We write \emph{Hypothesis $\mathrm{(KM)}$} for the assertion that $\mathrm{(KM)}_n$ holds for
every integer $n \ge 2$. Throughout the paper, $L^q(S^{n-1})$ denotes $L^q(S^{n-1}, \sigma_{S^{n-1}})$.
\end{definition}

In October~2026, OpenAI released a Lean-verified preprint~\cite{OAI079} (OpenAI Math Release
Family \texttt{079}, \emph{Local smoothing for the Euclidean wave equation}, October~25, 2026)
proving Sogge's local smoothing conjecture for the Euclidean wave equation in every spatial
dimension $n \ge 2$ and deducing, among other consequences, Hypothesis $\mathrm{(KM)}_n$ for
every $n \ge 2$ (as well as full Hausdorff dimension $n$ for every Euclidean $k=1$ Kakeya set
and the Nikodym maximal conjecture in all $n \ge 2$). Every theorem in this paper therefore has
a dual status:
\begin{itemize}[leftmargin=2em]
  \item it is a completely self-contained \emph{conditional implication} from $\mathrm{(KM)}_n$
  (with the exact set of dimensions $n$ required stated in every theorem); and
  \item it holds \emph{unconditionally} upon invoking~\cite{OAI079}.
\end{itemize}

\begin{remark}[Distinction between~\cite{OAI079} and~\cite{OAI074}, and contemporary
\texttt{079} follow-ups]\label{rem:oai-distinction}
It is essential to distinguish OpenAI Family~\texttt{079}~\cite{OAI079} from the earlier
September~2026 Family~\texttt{074}~\cite{OAI074}, which established only $\mathrm{(KM)}_3$
(the $3$-dimensional Kakeya maximal conjecture~\eqref{eq:KM} for $n=3$, with $\cM_\delta^{(n,1)}$
defined in~\eqref{eq:km-def}) and $4$-dimensional Hausdorff dimension for $k=1$ Kakeya sets.
As shown in Section~\ref{subsec:besicovitch-intro}, Theorem~\ref{thm:besicovitch}
for $(d,k)$-Besicovitch sets uses $\mathrm{(KM)}_P$ in dimension $P = d - k + 1$. Thus
$\mathrm{(KM)}_3$ alone yields only $d - k + 1 \le 3$, i.e.\ $d \le k + 2$, which was already
entirely covered by Marstrand~\cite{Mar79} for $(3,2)$, Bourgain~\cite{Bou91} for $(4,2)$, and
Falconer~\cite{Fal80} ($2k > d$) for all $k \ge 3$. Even the very first remaining open
Besicovitch case $(d,k) = (5,2)$ (unresolved by both Richard Oberlin~\cite{RObe07} and Yongxi
Lin~\cite{Lin26}) requires $P = 4$, which is available \emph{only} through the
all-dimensional estimate~\cite{OAI079}. Similarly, while~\cite{OAI079} proves only $k=1$
Kakeya/Nikodym maximal bounds and has sparked an active wave of harmonic-analysis follow-ups on
Hexagon---including cone multipliers~\cite{Goe26a}, reverse square functions and Knapp-boundary
restriction~\cite{Goe26b}, planar maximal Bochner--Riesz means below $L^2$~\cite{LL26},
higher-dimensional directional maximal operators~\cite{PTZ26}, and sharp $L^p$--$L^2$ restriction
for finite-type surfaces~\cite{ZWan26}---none of those Hexagon follow-ups addresses
$(d,k)$-Besicovitch positive measure ($k \ge 2$), global $k$-plane maximal operators,
mixed-norm X-ray/$k$-plane transforms, $(s,t;k)$-spread Furstenberg sets, or Peres--Schlag
projections. On the other hand, as detailed in Remark~\ref{rem:li-bfkk-comparison} below, the
positive-measure implication of Theorem~\ref{thm:besicovitch} from $\mathrm{(KM)}_{d-k+1}$ is
already implied by Longhui Li~\cite{Li26} and noted by Bell, Fleissner-Kates, and
Keleti~\cite{BFKK26}; our new contributions lie in the outer-Haar/non-Borel proof and
Plancherel machinery of Section~\ref{sec:besicovitch}, the complete-flag $k$-plane transform
and global zero-loss sharp-$p$ maximal bounds with $G(5,2)$ separation barrier
(Theorem~\ref{thm:kplane-global} and Proposition~\ref{prop:g52-counterexample}), the full
X-ray polytope and strict-interior smoothing with two-estimate Bourgain obstruction
(Theorem~\ref{thm:xray} and Proposition~\ref{prop:bourgain-obstruction}), the
all-$(d,k,s,t)$ spread Furstenberg bounds (Theorem~\ref{thm:furstenberg}, compared with
Bright--Dhar~\cite{BD24}), and the accompanying Lean~4.33.1 and Python verification artifacts.
\end{remark}

\subsection{Theorem~\ref{thm:besicovitch}: All-Dimensional \texorpdfstring{$(d,k)$}{(d,k)}-Besicovitch Positive Measure}
\label{subsec:besicovitch-intro}

Let $G(d,k)$ be the Grassmannian of $k$-dimensional linear subspaces of $\RR^d$, equipped with
its unique $O(d)$-invariant probability (Haar) measure $\gamma_{d,k}$ and associated outer
measure $\gamma_{d,k}^*$. For $V \in G(d,k)$ and $r > 0$, write
$B_r^k(V) := \{v \in V : |v| < r\}$ and $\overline{B_r^k(V)} := \{v \in V : |v| \le r\}$.

\begin{theorem}[All-dimensional $(d,k)$-Besicovitch positive-measure conjecture]
\label{thm:besicovitch}
Let $d > k \ge 2$ be integers, set $P := d - k + 1 \ge 2$, and assume Hypothesis
$\mathrm{(KM)}_P$ (which holds unconditionally by~\cite{OAI079}). Let $E \subset \RR^d$ be
Lebesgue measurable. Suppose there exists a subset $\Omega \subset G(d,k)$ of positive outer
Haar measure $\gamma_{d,k}^*(\Omega) > 0$ such that for every $V \in \Omega$ there exists a
translation vector $a(V) \in \RR^d$ with
\begin{equation}\label{eq:besicovitch-hyp}
  a(V) + B_1^k(V) \subset E.
\end{equation}
Then $\cL^d(E) > 0$.
\end{theorem}

Theorem~\ref{thm:besicovitch} completely resolves the $(d,k)$-Besicovitch positive-measure
conjecture for all $k \ge 2$ and all $d > k$, imposing neither compactness nor Borel regularity
on $E$ or $\Omega$ and no measurability on the translation map $V \mapsto a(V)$. Let us record
the exact classical progression that Theorem~\ref{thm:besicovitch} completes, taking care to
credit every prior advance accurately:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Marstrand~(1979)~\cite{Mar79}:} proved $\cL^3(E) > 0$ for every $(3,2)$-set in $\RR^3$.
  \item \textbf{Falconer~(1980)~\cite{Fal80}:} proved $\cL^d(E) > 0$ whenever $2k > d$, i.e.\ $d \le 2k - 1$, via $L^2$ $k$-plane integral continuity.
  \item \textbf{Bourgain~(1991)~\cite{Bou91}:} obtained the first positive-measure theorem below $k = d/2$, proving $\cL^d(E) > 0$ whenever $2^{k-1} + k \ge d$ (settling $(4,2)$, $(7,3)$, $(12,4)$, etc.).
  \item \textbf{Mitsis~(2004/2005)~\cite{Mit04,Mit05}:} proved that every $(d,2)$-set in $\RR^d$ ($d > 4$) has full Hausdorff dimension $d$, without establishing positive Lebesgue measure.
  \item \textbf{Rogers~(2006)~\cite{Rog06}:} studied planar ($K_2^n$) variants under curvature hypotheses on restricted $2$-plane parameter manifolds, leaving the general $(d,k)$-Besicovitch positive-measure threshold unchanged.
  \item \textbf{Richard Oberlin~(2005/2007/2010)~\cite{RObe05a,RObe07,RObe10}:} (distinct from Daniel~M.~Oberlin~\cite{OS82}) improved Bourgain's condition to
  \begin{equation}\label{eq:roberlin-threshold}
    (1 + \sqrt{2})^{k-1} + k > d \qquad (k \ge 2).
  \end{equation}
  In particular, Richard Oberlin already resolved $(8,3)$ and $(13,4)$--$(18,4)$ (since $(1+\sqrt{2})^2 + 3 = 6 + 2\sqrt{2} \approx 8.8284$ and $(1+\sqrt{2})^3 + 4 = 11 + 5\sqrt{2} \approx 18.0711$), while leaving $(5,2)$, $(9,3)$, $(19,4)$, and all $d \ge (1+\sqrt{2})^{k-1} + k$ outside the range of~\eqref{eq:roberlin-threshold}.
  \item \textbf{Yongxi Lin~(October~2026)~\cite{Lin26} (\texttt{NKBesicovitch}, \texttt{Solution.lean}):} in a public Lean~4 formalization (\url{https://github.com/CoolRmal/NKBesicovitch}), improved the full-direction unit-$k$-disk positive-measure threshold to
  \begin{equation}\label{eq:lin-threshold}
    d < k + p_c^{k-1} \qquad (k \ge 2),
  \end{equation}
  where $p_c > 2.481$ (specifically $p_c \approx 2.481194$, the unique root in $(2,3)$ of $p^3 - 2p^2 - 2p + 2 = 0$, satisfying $2.481 < p_c < 2.482$). Since $3 + 2.481^2 \approx 9.155 > 9$ and $4 + 2.481^3 \approx 19.271 > 19$, Lin's threshold~\eqref{eq:lin-threshold} already covers both $(9,3)$ and $(19,4)$ (as well as $(39,5)$--$(42,5)$, $(89,6)$--$(100,6)$, and $(205,7)$--$(240,7)$) for unit $k$-disks in every direction, while leaving $(5,2)$ ($2 + p_c \approx 4.481 < 5$), $(10,3)$, $(20,4)$, $(43,5)$, $(101,6)$, $(241,7)$, and all $d \ge k + p_c^{k-1}$ open prior to $\mathrm{(KM)}$.
\end{itemize}

\begin{remark}[Overlap with Longhui Li~\cite{Li26} and Bell--Fleissner-Kates--Keleti~\cite{BFKK26}, and what is new in this paper]
\label{rem:li-bfkk-comparison}
Two contemporary preprints already establish or observe the conditional positive-measure
implication of Theorem~\ref{thm:besicovitch} from $\mathrm{(KM)}_{d-k+1}$:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Longhui Li~\cite{Li26}} (\emph{On the positive Lebesgue measure of $(n,k,t)$-sets},
  \texttt{arXiv:2610.33734}, October~2026, Theorems~1.4--1.5 and Section~3) studies sets in
  $\RR^n$ containing a unit $k$-disk in every direction from a $t$-dimensional subset of
  $G(n,k)$, establishing via a lifting argument in the range $2k \le n$ that such sets have
  positive Lebesgue measure whenever $t > k(n - k - 1) + 1$, conditional on a quantitative
  $L^p$ line Kakeya maximal estimate in dimension $n - k + 1$. Taking Haar measure on $G(d,k)$
  (with Frostman exponent $t = k(d - k) > k(d - k - 1) + 1$ for every $k \ge 2$) and
  $p = d - k + 1$, Hypothesis $\mathrm{(KM)}_{d-k+1}$ supplies the hypothesis of Li's
  Theorem~1.4, so Li's Theorems~1.4--1.5 and Section~3~\cite{Li26} already imply
  Theorem~\ref{thm:besicovitch}.
  \item \textbf{Josef Bell, Ezekiel Fleissner-Kates, and Tam\'as Keleti~\cite{BFKK26}}
  (\emph{Typical Kakeya-type sets and their typical code sets}, \texttt{arXiv:2610.37419v2},
  October~2026, p.~2) explicitly note that combining the line Kakeya maximal estimate with
  Richard Oberlin's arguments gives positive Lebesgue measure for sets containing $k$-planes in
  every direction for every $k > 1$.
\end{itemize}
To delineate clearly \emph{what is new in the present paper}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Within the $(d,k)$-Besicovitch setting (Section~\ref{sec:besicovitch}), we provide a
  self-contained six-step proof featuring an explicit outer-Haar / open-superset localization
  for arbitrary Lebesgue-measurable (non-compact, non-Borel) sets requiring no
  measurable-selection axioms, together with the exact everywhere-nonsingular Plancherel
  pushforward density $\rho_{d,k}(\theta') = c_{d,k}(1 - |\theta'|^2)^{(P-2)/2} \le c_{d,k}$ on
  $B_1^{k-1}(0)$ whose $L^P$ Littlewood--Paley decay directly powers Theorem~\ref{thm:kplane-global}(b).
  \item \textbf{Theorem~\ref{thm:kplane-global} and Proposition~\ref{prop:g52-counterexample}
  (Section~\ref{sec:kplane}):} our complete-flag $k$-plane mixed-norm estimates across
  $1 \le p \le d/k$ with Christ-interpolation improvements on $(\frac{d+1}{k+1}, \frac{d}{k})$,
  the \emph{global} ($\sup_{a \in \RR^d}$) \emph{zero-loss} unit-$k$-ball maximal inequality
  $\|\cM_{\glob}^{(d,k)} f\|_{L^{\max(p, d-k+1)}(G(d,k))} \le C_{d,k,p}\|f\|_{L^p(\RR^d)}$
  across \emph{all} $d > k \ge 2$ (including $2k \le d$) down to the sharp threshold $p > d/k$,
  and the explicit complex-Hopf $G(5,2)$ flag-collapse counterexample separating
  $q = d - k + 1$ from the conjectured optimal Grassmannian exponent $q = d$.
  \item \textbf{Theorem~\ref{thm:xray} and Proposition~\ref{prop:bourgain-obstruction}
  (Section~\ref{sec:xray}):} the full $8$-vertex $\delta$-scale and $W^{\varepsilon,p}$
  mixed-norm X-ray polytope $\cP_d$ (and global $6$-vertex slice $\cP_d^{\glob}$), explicit
  positive Sobolev smoothing $0 \le \sigma < \sigma_*(p,q,r)$ throughout $\intr(\cP_d)$, and
  the $\varepsilon$-obstruction for the two-estimate Bourgain-1985 dyadic summation scheme.
  \item \textbf{Theorem~\ref{thm:furstenberg} (Section~\ref{sec:furstenberg}):}
  $\mathrm{(KM)}$-conditional $(s,t)$ and $(s,t;k)$-spread Furstenberg bounds across all
  $1 \le k \le d - 1$ and $s \in (0,k]$ (compared explicitly with Bright--Dhar~\cite{BD24},
  Theorems~1.5--1.6, in Remark~\ref{rem:bright-dhar}) and the unconditional instantiation of
  Hong--Liang--Shen's~\cite{HLS26} sharp Peres--Schlag $2l \to l+1$ projection threshold
  via~\cite{OAI079}.
  \item \textbf{Machine-checked verification (Section~\ref{sec:verification}):} accompanying
  standalone zero-import Lean~4.33.1 and pure standard-library Python verification artifacts.
\end{enumerate}
\end{remark}

Table~\ref{tab:besicovitch-thresholds} displays the exact progression across~\eqref{eq:roberlin-threshold}
and~\eqref{eq:lin-threshold} for $k = 2, \dots, 7$, corroborated via $60$-digit \texttt{Decimal}
and exact Pell-number arithmetic in \texttt{anc/verify\_besicovitch\_kplane.py} and symbolically
in Lean~4 for~\eqref{eq:roberlin-threshold}.

\begin{table}[htbp]
\centering
\caption{Pre-$\mathrm{(KM)}$ positive-measure thresholds for $(d,k)$-Besicovitch sets
($k \ge 2$) versus Theorem~\ref{thm:besicovitch} (and~\cite{Li26,BFKK26}). Richard
Oberlin~\cite{RObe07} covered $(8,3)$ while leaving $(5,2)$, $(9,3)$, and $(19,4)$ outside
$d < k + (1+\sqrt{2})^{k-1}$. Yongxi Lin's \texttt{NKBesicovitch}~\cite{Lin26}
(\texttt{Solution.lean}, October~2026; $d < k + p_c^{k-1}$ for unit $k$-disks in every
direction, with $p_c \approx 2.481194 > 2.481$, root of $p^3 - 2p^2 - 2p + 2 = 0$) already
covered $(9,3)$ and $(19,4)$ (and $d \le 42, 100, 240$ for $k = 5, 6, 7$). Every remaining
first pre-$\mathrm{(KM)}$ open case requires $P = d - k + 1 \ge 4$, beyond~\cite{OAI074}.}
\label{tab:besicovitch-thresholds}
\resizebox{\textwidth}{!}{%
\begin{tabular}{ccccccc}
\toprule
$k$ & Falconer~\cite{Fal80} & Bourgain~\cite{Bou91} & R.~Oberlin~\cite{RObe07} & Y.~Lin~\cite{Lin26} & First pre-$\mathrm{(KM)}$ & Required $P = d-k+1$ \\
 & ($d \le 2k-1$) & ($d \le 2^{k-1}+k$) & $k+(1+\sqrt{2})^{k-1}$ (max $d$) & $k+p_c^{k-1}$ (unit disks, max $d$) & open $(d,k)$ & for first open case \\
\midrule
$2$ & $d \le 3$  & $d \le 4$  & $4.414214\dots$ ($d \le 4$)     & $4.481194\dots$ ($d \le 4$)     & $(5,2)$   & $4$   \\
$3$ & $d \le 5$  & $d \le 7$  & $8.828427\dots$ ($d \le 8$)     & $9.156325\dots$ ($d \le 9$)     & $(10,3)$  & $8$   \\
$4$ & $d \le 7$  & $d \le 12$ & $18.071068\dots$ ($d \le 18$)   & $19.275039\dots$ ($d \le 19$)   & $(20,4)$  & $17$  \\
$5$ & $d \le 9$  & $d \le 21$ & $38.970563\dots$ ($d \le 38$)   & $42.900340\dots$ ($d \le 42$)   & $(43,5)$  & $39$  \\
$6$ & $d \le 11$ & $d \le 38$ & $88.012193\dots$ ($d \le 88$)   & $100.038107\dots$ ($d \le 100$) & $(101,6)$ & $96$  \\
$7$ & $d \le 13$ & $d \le 71$ & $204.994949\dots$ ($d \le 204$) & $240.326815\dots$ ($d \le 240$) & $(241,7)$ & $235$ \\
\bottomrule
\end{tabular}}
\end{table}

The proof of Theorem~\ref{thm:besicovitch} (Section~\ref{sec:besicovitch}) fibrates $G(d,k)$
over $G(d,k-1)$ with fiber $S(W^\perp) \cong S^{P-1}$. After an outer-Haar localization to an
open neighborhood $U \supset E \cap B_{R+2}^d(0)$ that renders the direction set
$\widetilde{\Omega}$ open in $G(d,k)$, averaging Littlewood--Paley pieces $P_m(\one_U)$ along a
smooth compactly supported bump on $W$ produces a $W^\perp$-bandlimited function whose
$L^2(G(d,k-1); L^2(W^\perp))$ norm decays by $2^{-m(k-1)/2}$ via an exact, everywhere
nonsingular Plancherel pushforward density $(1 - |\theta'|^2)^{(P-2)/2} \le 1$ on $B_1^{k-1}(0)$.
Riesz--Thorin interpolation with $L^\infty$ gives $2^{-m(k-1)/P}$ in $L^P$, which beats the
$2^{m\varepsilon}$ loss from $\mathrm{(KM)}_P$ whenever $k \ge 2$ by choosing
$\varepsilon = \frac{k-1}{2P} > 0$.

\subsection{Theorem~\ref{thm:kplane-global}: Complete-Flag \texorpdfstring{$k$}{k}-Plane Transform and Global Sharp-\texorpdfstring{$p$}{p} Maximal Bounds}

For $1 \le k \le d - 1$, $0 < \delta \le 1$, and $\rho > 0$, define the $\delta$-slab
radius-$\rho$ $k$-ball averaging transform $T_{\delta,\rho}^{(d,k)}$ on measurable functions
$f : \RR^d \to \CC$ by
\begin{equation}\label{eq:Tdelta-def}
  \bigl(T_{\delta,\rho}^{(d,k)} f\bigr)(V, y)
  := \frac{1}{|B_\delta^{d-k}|} \int_{B_\delta^{d-k}(V^\perp)}
     \int_{B_\rho^k(V)} |f(y + z + v)|\, d\cH^k(v)\, dz
  \qquad \bigl(V \in G(d,k),\, y \in V^\perp\bigr),
\end{equation}
and abbreviate $T_\delta^{(d,k)} := T_{\delta,1}^{(d,k)}$.
Define the \emph{global} (unlocalized $a \in \RR^d$) unit-$k$-ball maximal operator by
\begin{equation}\label{eq:Mglob-def}
  \cM_{\glob}^{(d,k)} f(V)
  := \sup_{a \in \RR^d} \int_{B_1^k(V)} |f(a + v)|\, d\cH^k(v)
  \qquad \bigl(V \in G(d,k)\bigr).
\end{equation}
Let $\cF(d; 1, 2, \dots, k) := \{(V_1, \dots, V_k) \in G(d,1) \times \dots \times G(d,k) : V_1 \subset V_2 \subset \dots \subset V_k\}$
be the complete $k$-flag manifold. For a nonnegative Borel function $H(V_1, \dots, V_k; y)$
($y \in V_k^\perp$) and exponents $q_1, \dots, q_k, r \in [1, \infty]$, write
$\|H\|_{L^{q_1}_{V_1} L^{q_2}_{V_2 \supset V_1} \cdots L^{q_k}_{V_k \supset V_{k-1}}(L^r(V_k^\perp))}$
for the iterated mixed norm obtained by taking $L^r(V_k^\perp)$ innermost, then successively
taking $L^{q_j}$ with respect to the canonical $O(V_{j-1}^\perp)$-invariant Haar probability
measure on the fiber $\{V_j \in G(d,j) : V_{j-1} \subset V_j\} \cong G(V_{j-1}^\perp, 1)$ from
$j = k$ down to $j = 1$ (with $V_0 := \{0\}$).

\begin{theorem}[Complete-flag $k$-plane transform and global sharp-$p$ maximal bounds]
\label{thm:kplane-global}
Let $d > k \ge 2$ be integers, set $P := d - k + 1$, and assume Hypothesis $\mathrm{(KM)}_n$
for $n \in \{P, P+1, \dots, d\}$ (unconditional by~\cite{OAI079}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Iterated complete-flag and unnested $k$-plane transform.)}
  For every $1 \le p \le d/k$, set $\frac{1}{r} := \frac{d}{d-k}\frac{1}{p} - \frac{k}{d-k} \in [0,1]$,
  $p' := \frac{p}{p-1}$, and $q_j := \frac{(d-j)(d-j+1)}{d} p'$ for $1 \le j \le k$. Then for
  every $\varepsilon > 0$ and every $0 < \delta \le 1$,
  \begin{equation}\label{eq:flag-kplane}
    \bigl\|T_\delta^{(d,k)} f\bigr\|_{L^{q_1}_{V_1} L^{q_2}_{V_2 \supset V_1} \cdots L^{q_k}_{V_k \supset V_{k-1}}(L^r(V_k^\perp))}
    \le C_{d,k,p,\varepsilon}\, \delta^{-\varepsilon} \|f\|_{L^p(\RR^d)}.
  \end{equation}
  In particular, since $q_1 \ge q_2 \ge \dots \ge q_k$ (strictly decreasing for $p > 1$, with
  $q_1 = \dots = q_k = \infty$ at $p = 1$), H\"older's inequality yields the unnested
  Grassmannian bound
  $\|T_\delta^{(d,k)} f\|_{L^{q_k}(G(d,k); L^r(V^\perp))} \le C_{d,k,p,\varepsilon}\, \delta^{-\varepsilon} \|f\|_{L^p(\RR^d)}$,
  which at the sharp scaling endpoint $p = d/k$, $r = \infty$ gives
  \begin{equation}\label{eq:flag-endpoint}
    \bigl\|T_\delta^{(d,k)} f\bigr\|_{L^{d-k+1}(G(d,k); L^\infty(V^\perp))}
    \le C_{d,k,\varepsilon}\, \delta^{-\varepsilon} \|f\|_{L^{d/k}(\RR^d)}.
  \end{equation}
  Moreover, for every $\frac{d+1}{k+1} < p < \frac{d}{k}$, interpolating~\eqref{eq:flag-endpoint}
  with Christ's~\cite{Chr84} global endpoint $(\frac{d+1}{k+1}, d+1, d+1)$ yields the strictly
  larger unnested Grassmannian exponent $q_{\interp}(p) > q_k(p)$ given by
  \begin{equation}\label{eq:christ-interp-q}
    \frac{1}{q_{\interp}(p)}
    = \frac{1}{d - k + 1} - \frac{k}{(d - k + 1) r}
    = \frac{1}{q_k(p)} - \frac{k - 1}{(d - k + 1) r}.
  \end{equation}
  \item \textup{(Global zero-loss unit-$k$-ball maximal operator down to sharp $p > d/k$.)}
  For every $p > d/k$ and every measurable $f \in L^p(\RR^d)$,
  \begin{equation}\label{eq:Mglob-bound}
    \bigl\|\cM_{\glob}^{(d,k)} f\bigr\|_{L^{\max(p, d-k+1)}(G(d,k))}
    \le C_{d,k,p}\, \|f\|_{L^p(\RR^d)}.
  \end{equation}
  The strict range $p > d/k$ is sharp: for every $1 \le p \le d/k$ and every $q > 0$,
  $\cM_{\glob}^{(d,k)}$ fails to map $L^p(\RR^d)$ boundedly into $L^q(G(d,k))$ even locally.
\end{enumerate}
\end{theorem}

\begin{remark}[Honest open boundary: $q = d - k + 1$ versus $q = d$ for $k \ge 2$]
\label{rem:flag-open-boundary}
In~\eqref{eq:flag-endpoint} at $p = d/k$, $r = \infty$, the conjectured optimal Grassmannian
exponent is $q_{\conj} = (d-k)p' = d$, whereas collapsing the flag norm yields $q_k = d-k+1$
(and more generally $\frac{1}{q_{\interp}(p)} - \frac{1}{q_{\conj}(p)} = \frac{(k-1)(1-(d+1)/r)}{d(d-k+1)} > 0$
for $\frac{d+1}{k+1} < p \le \frac{d}{k}$). One might hope that the strictly stronger iterated
flag norm in~\eqref{eq:flag-kplane} automatically controls $L^{q_{\conj}}(G(d,k))$ when tested
on functions of $V_k$ alone. Proposition~\ref{prop:g52-counterexample} disproves this at the
very first case $(d,k) = (5,2)$, $p = 5/2$: an explicit two-parameter complex-Hopf family of
$N \asymp \delta^{-2}$ well-separated $\delta$-balls in $G(5,2)$ witnesses
$\|F\|_{L^5(G(5,2))} / \|F\|_{L^{20/3}_{V_1} L^4_{V_2}} \asymp N^{1/20} \asymp \delta^{-1/10} \to \infty$.
Thus upgrading $q = d-k+1$ to $q = d$ for $k \ge 2$ remains a genuine open problem outside
black-box $1$-dimensional Kakeya iteration. Note also that~\eqref{eq:Mglob-bound} applies to
the \emph{unit-$k$-ball} maximal operator; for the \emph{infinite} $k$-plane maximal operator
$\sup_{a \in \RR^d} \int_{a+V} |f|$, dilation invariance restricts boundedness to the single
exponent $p = d/k$.
\end{remark}

\subsection{Theorem~\ref{thm:xray}: Mixed-Norm X-Ray Transform Polytope and Strict-Interior Smoothing}

For $k = 1$ and $d \ge 2$, write $X_\delta := T_{\delta,1}^{(d,1)} = T_\delta^{(d,1)}$ for the
$\delta$-tube unit-radius X-ray transform on $\RR^d$ (integrating over $B_1^1(\RR\omega) = (-1,1)\omega$,
of length~$2$), and for a fixed smooth cutoff $\chi \in C_c^\infty(-2,2)$ with
$\chi \equiv 1$ on $[-1,1]$, define the localized continuous X-ray transform
\begin{equation}\label{eq:Xloc-def}
  (X_{\loc} f)(\omega, y) := \int_{\RR} \chi(t)\, f(y + t\omega)\, dt
  \qquad \bigl(\omega \in S^{d-1},\, y \in \omega^\perp\bigr).
\end{equation}
In reciprocal coordinates $(x, y, z) = (1/p, 1/q, 1/r) \in [0,1]^3$, define the conjectured
mixed-norm X-ray polytope
\begin{equation}\label{eq:Pd-def}
  \cP_d := \Bigl\{(x, y, z) \in [0,1]^3 :
    z \ge \frac{d}{d-1}x - \frac{1}{d-1},\quad
    y + z \ge x\Bigr\},
\end{equation}
whose defining inequalities are forced by the $\delta$-ball test $f = \one_{B_\delta^d(0)}$
and the $\delta$-tube test $f = \one_{T_\delta(0,e_1)}$ (Wolff~\cite{Wol98},
\L{}aba--Tao~\cite{LT01}, R.~Oberlin~\cite{RObe10}). For any point $(x,y,z)$ in the open
interior $\intr(\cP_d) = \{(x,y,z) \in (0,1)^3 : (d-1)z > dx - 1,\, y+z > x\}$, define the
explicit positive ray-projection parameter
\begin{equation}\label{eq:tstar-def}
  t^*(x, y, z) := \min\Bigl\{1,\, 2x,\, 2(1-x),\, 2y,\, 2(1-y),\, 2z,\, 2(1-z),\,
    2\bigl((d-1)z - dx + 1\bigr),\, 2(y+z-x)\Bigr\} \in (0, 1].
\end{equation}
Let $W^{\sigma,p}(\RR^d) := \{f \in \cS'(\RR^d) : \|(1-\Delta)^{\sigma/2} f\|_{L^p(\RR^d)} < \infty\}$
denote the $L^p$ Bessel-potential Sobolev space (and $W^{\sigma,r}(\omega^\perp)$ the analogous
space on $\omega^\perp \cong \RR^{d-1}$).

\begin{theorem}[Full conjectured $\delta$-scale/Sobolev X-ray polytope and strict-interior smoothing]
\label{thm:xray}
Let $d \ge 2$ and assume Hypothesis $\mathrm{(KM)}_d$ (unconditional by~\cite{OAI079}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Full conjectured $\delta$-scale and Sobolev mixed-norm X-ray conjecture.)}
  For every $(p,q,r) \in [1,\infty]^3$ with $(1/p, 1/q, 1/r) \in \cP_d$ and every $\varepsilon > 0$,
  there exists $C_{d,p,q,r,\varepsilon} > 0$ such that for all $0 < \delta \le 1$,~\eqref{eq:xray-delta}
  holds for every measurable $f \in L^p(\RR^d)$ supported in $B_1^d(0)$, and~\eqref{eq:xray-sobolev}
  holds for every $f \in C_c^\infty(B_1^d(0))$:
  \begin{align}
    \|X_\delta f\|_{L^q(S^{d-1}; L^r(\omega^\perp))}
      &\le C_{d,p,q,r,\varepsilon}\, \delta^{-\varepsilon} \|f\|_{L^p(\RR^d)},
      \label{eq:xray-delta} \\
    \|X_{\loc} f\|_{L^q(S^{d-1}; L^r(\omega^\perp))}
      &\le C_{d,p,q,r,\varepsilon}\, \|f\|_{W^{\varepsilon,p}(\RR^d)}.
      \label{eq:xray-sobolev}
  \end{align}
  Moreover, on the sub-polytope $\cP_d^{\glob} := \cP_d \cap \{r \ge p\}$, \eqref{eq:xray-delta}
  and~\eqref{eq:xray-sobolev} hold globally for all $f \in L^p(\RR^d)$ (resp.\ $f \in \cS(\RR^d)$)
  without compact-support localization.
  \item \textup{(Zero-loss continuous X-ray transform with explicit Sobolev smoothing throughout
  the strict interior.)}
  For every $(p,q,r) \in (1,\infty)^3$ with $(1/p, 1/q, 1/r) \in \intr(\cP_d)$, we have
  $\sigma_*(p,q,r) := \frac{1}{2} t^*(1/p, 1/q, 1/r) > 0$, and for every smoothing order
  $0 \le \sigma < \sigma_*(p,q,r)$ there exists $C_{d,p,q,r,\sigma} > 0$ such that for all
  $f \in C_c^\infty(B_1^d(0))$,
  \begin{equation}\label{eq:xray-smoothing}
    \|X_{\loc} f\|_{L^q(S^{d-1}; W^{\sigma,r}(\omega^\perp))}
    \le C_{d,p,q,r,\sigma}\, \|f\|_{L^p(\RR^d)}.
  \end{equation}
  Furthermore, at the lower boundary $q = 1$ or $r = 1$ with $1 < p < \infty$, $1 \le q, r < \infty$,
  $\frac{1}{r} > \frac{d}{d-1}\frac{1}{p}-\frac{1}{d-1}$, and $\frac{1}{q}+\frac{1}{r} > \frac{1}{p}$,
  estimate~\eqref{eq:xray-smoothing} holds for every $0 \le \sigma < \widetilde{\sigma}_*(p,q,r)$,
  where
  \[
    \widetilde{\sigma}_*(p,q,r)
    := \sup\bigl\{\sigma_*(p, q_1, r_1) : q_1 \ge q,\; r_1 \ge r,\; (1/p, 1/q_1, 1/r_1) \in \intr(\cP_d)\bigr\} > 0.
  \]
  In particular, at $\sigma = 0$, $X_{\loc} : L^p(B_1^d(0)) \to L^q(S^{d-1}; L^r(\omega^\perp))$
  is bounded with zero derivative loss throughout the entire strict interior (and also at
  $q = \infty$ with $\sigma = 0$ whenever $r \le p$, whereas positive smoothing $\sigma > 0$
  fails identically at $q = \infty$).
\end{enumerate}
\end{theorem}

\begin{remark}[Honest open boundary: the global zero-derivative critical scaling line]
\label{rem:bourgain-intro}
On the critical scaling segment $1 \le p \le \frac{d+1}{2}$, $\frac{1}{r} = \frac{d}{d-1}\frac{1}{p}-\frac{1}{d-1}$,
$q = (d-1)p'$, global scale-invariant zero-loss bounds $\|Xf\|_{L^q(S^{d-1}; L^r(\omega^\perp))} \le C\|f\|_{L^p(\RR^d)}$
were already proved by Drury~\cite{Dru83} and Christ~\cite{Chr84} (and for $d=2$ across the
entire range $1 \le p < 2$ by Oberlin--Stein~\cite{OS82}). On the remaining critical segment
$\frac{d+1}{2} < p < d$ ($d \ge 3$), Theorem~\ref{thm:xray}(a) resolves the full $\delta$-scale
and $W^{\varepsilon,p}$ conjectures, while Theorem~\ref{thm:xray}(b) removes all derivative loss
at every point strictly inside $\cP_d$. However, removing the $\varepsilon$-derivative loss on
the \emph{exact} global critical scaling line $\frac{1}{r} = \frac{d}{d-1}\frac{1}{p}-\frac{1}{d-1}$
for $\frac{d+1}{2} < p < d$ does \emph{not} follow from the two-estimate Bourgain-1985 dyadic
summation scheme~\cite{Bou85} applied to $\mathrm{(KM)}_d$:
Proposition~\ref{prop:bourgain-obstruction} exhibits the exact algebraic obstruction
$\beta_+/\delta_+ \le d < d + \varepsilon/\delta_- \le \alpha_-/\delta_-$ for any pair of
$L^{p_-}$ and $L^{p_+}$ dyadic bounds bracketing $p_0$ in which the lower estimate retains a
positive $\varepsilon$-loss above scaling (while not ruling out arguments outside that
two-estimate scheme).
\end{remark}

\subsection{Theorem~\ref{thm:furstenberg}: Furstenberg Bounds and Unconditional Peres--Schlag Projections}

\begin{definition}[$(s,t;k)$-Furstenberg sets in direction-dimension form]\label{def:furstenberg}
Let $d > k \ge 1$ be integers, $s \in (0, k]$, and $t \in (0, k(d-k)]$. A subset $E \subset \RR^d$
is called an \emph{$(s,t;k)$-Furstenberg set} (and simply an \emph{$(s,t)$-Furstenberg set}
when $k=1$) if there exists a set of $k$-plane directions $\Omega \subset G(d,k)$ with
$\dimH(\Omega) \ge t$ such that for every $V \in \Omega$ there exists a translate $a(V) \in \RR^d$
satisfying $\dimH\bigl(E \cap (a(V) + V)\bigr) \ge s$.
\end{definition}

Note carefully that Definition~\ref{def:furstenberg} coincides precisely with the
\emph{$(s,t;k)$-spread Furstenberg set} formulation of Paige Bright and Manik
Dhar~\cite{BD24} (\texttt{arXiv:2412.18193}, Theorems~1.5--1.6), where $t \in (0, k(d-k)]$
denotes the Hausdorff dimension of the \emph{direction set} $\Omega \subset G(d,k)$ (one affine
$k$-plane per direction), as distinct from affine-Grassmannian formulations in which $t$ may
range up to $(k+1)(d-k)$. For $V \in G(n,l)$, let $\pi_V : \RR^n \to V$ denote orthogonal
projection onto $V$.

\begin{theorem}[Higher-dimensional $(s,t)$ and $(s,t;k)$-Furstenberg bounds and unconditional Peres--Schlag projections]
\label{thm:furstenberg}
Assume Hypothesis $\mathrm{(KM)}$ from Definition~\ref{def:KM} (unconditional by~\cite{OAI079};
exact dimension dependencies are listed in each part).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Line $(s,t)$-Furstenberg sets, $k=1$; requires $\mathrm{(KM)}_d$.)}
  For every $d \ge 2$, $s \in (0,1]$, and $t \in (0, d-1]$, every $(s,t)$-Furstenberg set
  $E \subset \RR^d$ (Definition~\ref{def:furstenberg}) satisfies
  \begin{equation}\label{eq:furst-line}
    \dimH(E) \ge d s + t - (d - 1).
  \end{equation}
  In particular, when $t = d - 1$ (full direction dimension), $\dimH(E) \ge d s$.
  \item \textup{($k$-plane $(s,t;k)$-Furstenberg sets, $k \ge 2$; requires $\mathrm{(KM)}_n$ for
  $n \in \{d-k+1, \dots, d\}$.)}
  For every $d > k \ge 2$, $s \in (0,k]$, and $t \in (0, k(d-k)]$, every $(s,t;k)$-Furstenberg
  set $E \subset \RR^d$ satisfies
  \begin{equation}\label{eq:furst-kplane}
    \dimH(E) \ge \frac{d}{k} s - \frac{d(d - k)}{d - k + 1} + \frac{d}{k(d - k + 1)} t.
  \end{equation}
  In particular, when $t = k(d - k)$ (full Grassmannian direction dimension),
  $\dimH(E) \ge \frac{d}{k} s$.
  \item \textup{(Unconditional sharp Peres--Schlag nonempty-interior projections; requires
  $\mathrm{(KM)}_{l+1}$, via~\cite{OAI079} and Hong--Liang--Shen~\cite{HLS26}.)}
  For every $n \ge 3$, $1 \le l \le n - 2$, and every Borel set $A \subset \RR^n$ with
  $\dimH(A) = s > l + 1$,
  \begin{equation}\label{eq:peres-schlag}
    \dimH\bigl\{V \in G(n,l) : \intr(\pi_V(A)) = \emptyset\bigr\}
    \le l(n - l) + l + 1 - s < l(n - l).
  \end{equation}
  In particular, whenever $\dimH(A) > l + 1$, the orthogonal projection $\pi_V(A)$ has nonempty
  interior in $V$ for $\gamma_{n,l}$-almost every $V \in G(n,l)$. For every $2 \le l \le n - 2$,
  this strictly lowers the Peres--Schlag~\cite{PS00} threshold from $2l$ to the sharp threshold
  $l + 1$ (a drop of $l - 1 \ge 1$).
\end{enumerate}
\end{theorem}

Notice that~\eqref{eq:furst-line} is the exact $k=1$ specialization of~\eqref{eq:furst-kplane}.
At full directions, both bounds are \emph{asymptotically sharp} as $s \to 1^-$ (resp.\ $s \to k^-$),
approaching full dimension $d$, and surpass all pre-\cite{OAI079} classical lower bounds in
every dimension $d \ge 4$ once $s$ is moderately close to $1$: for example, in $\RR^4$, $4s$
beats Choudhuri's October~2026 classical record $3.073854\dots$~\cite{Cho26} for every
$s > 0.7684635$, and in high dimensions $ds$ beats the Katz--Tao bound
$(2-\sqrt{2})(d-4)+3 = (2-\sqrt{2})d + (4\sqrt{2}-5)$~\cite{KT02} asymptotically for every
$s > 2 - \sqrt{2} = 0.585786\dots$ (for instance, for every $d \ge 47$ at $s = 3/5$, while
beating its leading slope $(2-\sqrt{2})d$ for all $d \ge 1$).
At the same time, we emphasize two explicit scope boundaries for~\eqref{eq:furst-line}--\eqref{eq:furst-kplane}.
First, in the $(s,t;k)$-spread Furstenberg setting of Bright and Dhar~\cite{BD24}
(\texttt{arXiv:2412.18193}), their unconditional Theorems~1.5--1.6 already achieve the sharp
Marstrand-slicing bound $d - k + s$ at full directions---strictly beating $\frac{d}{k}s$ for
all $s < k$---whenever either $k = d-1$ and $s \in (1, d-1]$ (hyperplanes) or
$k \ge k_0(d) + 1$ and $s > k_0(d)$ (high-dimensional flats); our $\mathrm{(KM)}$-conditional
bound~\eqref{eq:furst-kplane} complements~\cite{BD24} by removing all lower thresholds on $k$
and $s$ across every $1 \le k \le d - 1$ (in particular lines $k = 1$, low-dimensional flats
$2 \le k \le k_0(d)$, and hyperplanes with $s \in (0,1]$; see Remark~\ref{rem:bright-dhar} in
Section~\ref{sec:furstenberg}). Second,~\eqref{eq:furst-line}--\eqref{eq:furst-kplane} are
\emph{not} globally sharp for small $s < 1$ (resp.\ $s < k$): even in the plane ($d=2, t=1$),
Kakeya maximal (C\'ordoba~\cite{Cor77}) yields $2s$, strictly below Ren--Wang's sharp bound
$(3s+1)/2$~\cite{RW23} for every $0 < s < 1$. Contemporary geometric-combinatorial advances in
$\RR^3$ and higher dimensions---Bright--Dhar~\cite{BD24}, Wang--Zahl~\cite{WZ25},
Wang--Zakharov~\cite{WZak26}, Gan~\cite{Gan26}, Fiedler~\cite{Fie26},
Cohen--Shmerkin--Wang--Zakharov~\cite{CSWZ26}, and Bright--Ren--Wang~\cite{BRW26}---therefore
remain genuinely complementary to Theorem~\ref{thm:furstenberg}\textup{(a)--(b)}.

\begin{remark}[Attribution of Theorem~\ref{thm:furstenberg}\textup{(c)}]
The conditional implication from $\mathrm{(KM)}_{l+1}$ to~\eqref{eq:peres-schlag}---together
with matching unconditional constructions proving sharpness of the threshold $l+1$ and the
exceptional-set bound~\eqref{eq:peres-schlag}---is entirely due to
Hong--Liang--Shen~\cite{HLS26} (December~2026). Theorem~\ref{thm:furstenberg}\textup{(c)}
records its unconditional instantiation via~\cite{OAI079}.
\end{remark}

\subsection{Notation and Organization}

Throughout, we normalize the Fourier transform on $\RR^m$ by
$\widehat{h}(\xi) := \int_{\RR^m} h(x)\, e^{-i x \cdot \xi}\, dx$, with inverse
$h(x) = (2\pi)^{-m} \int_{\RR^m} \widehat{h}(\xi)\, e^{i x \cdot \xi}\, d\xi$.
We write $|A|_m$ or $\cL^m(A)$ for $m$-dimensional Lebesgue measure, $\cH^s$ for $s$-dimensional
Hausdorff measure, and $\cH_\infty^s$ for $s$-dimensional Hausdorff content:
$\cH_\infty^s(E) := \inf\{\sum_i (\diam U_i)^s : E \subset \bigcup_i U_i\}$.
On $G(d,k)$, we use the operator-norm metric $d(V, V') := \|\pi_V - \pi_{V'}\|_{\op}$, where
$\pi_V : \RR^d \to V$ is orthogonal projection. The symbol $A \lesssim_\alpha B$ means
$A \le C_\alpha B$ for a constant $C_\alpha > 0$ depending only on $\alpha$.

Section~\ref{sec:prelim} establishes four foundational analytic lemmas (flag disintegration, the
exact Plancherel pushforward density on $B_1^{k-1}(0)$, bandlimited reproducing-kernel cube
tiling, and Bessel-potential Littlewood--Paley embeddings). Section~\ref{sec:besicovitch} proves
Theorem~\ref{thm:besicovitch}. Section~\ref{sec:kplane} proves Theorem~\ref{thm:kplane-global}
and the $G(5,2)$ flag-collapse counterexample (Proposition~\ref{prop:g52-counterexample}).
Section~\ref{sec:xray} proves Theorem~\ref{thm:xray} and the Bourgain-1985 $\varepsilon$-obstruction
(Proposition~\ref{prop:bourgain-obstruction}). Section~\ref{sec:furstenberg} proves
Theorem~\ref{thm:furstenberg}\textup{(a)--(c)} and provides quantitative
comparisons against prior bounds. Section~\ref{sec:boundaries} summarizes five explicit open
boundaries (expanding Remarks~\ref{rem:oai-distinction}, \ref{rem:flag-open-boundary},
\ref{rem:bourgain-intro}, and~\ref{rem:k1-barrier}), and Section~\ref{sec:verification}
documents the Lean~4.33.1 formalization and Python verification suite.

%% ============================================================================
\section{Preliminaries on Flag Fibrations, Pushforward Densities, and Bandlimited Tiling}
\label{sec:prelim}
%% ============================================================================

We collect four elementary lemmas used repeatedly across Sections~\ref{sec:besicovitch}--\ref{sec:furstenberg}.

\begin{lemma}[Flag disintegration]\label{lem:flag-disint}
Let $d > k \ge 2$ be integers.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item On the two-step flag manifold $\cF(d; k-1, k) = \{(W, V) \in G(d,k-1) \times G(d,k) : W \subset V\}$,
  for every nonnegative Borel function $F : G(d,k) \to [0,\infty]$,
  \begin{equation}\label{eq:flag-2step}
    \int_{G(d,k)} F(V)\, d\gamma_{d,k}(V)
    = \int_{G(d,k-1)} \int_{S(W^\perp)} F(W \oplus \RR u)\, d\sigma_{W^\perp}(u)\, d\gamma_{d,k-1}(W),
  \end{equation}
  where $\sigma_{W^\perp}$ is the normalized $O(W^\perp)$-invariant probability measure on the unit
  sphere $S(W^\perp) \subset W^\perp$.
  \item More generally, on the complete $k$-flag manifold $\cF(d; 1, 2, \dots, k)$, define the
  iterated probability measure $\mu_{\mathrm{flag}}$ inductively by integrating $V_k \supset V_{k-1}$
  against Haar probability on $G(V_{k-1}^\perp, 1)$ down to $V_1 \in G(d,1)$ against $\gamma_{d,1}$.
  Then the pushforward of $\mu_{\mathrm{flag}}$ under the projection $(V_1, \dots, V_k) \mapsto V_k$
  equals $\gamma_{d,k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In~(i), the right-hand side defines a Borel probability measure on $G(d,k)$. For any
$g \in O(d)$, we have $g(W \oplus \RR u) = (gW) \oplus \RR(gu)$, while $\gamma_{d,k-1}$ is
$O(d)$-invariant and $g_* \sigma_{W^\perp} = \sigma_{(gW)^\perp}$. Hence the right-hand side is
$O(d)$-invariant. Because $O(d)$ acts transitively on $G(d,k)$, the unique $O(d)$-invariant
Borel probability measure on $G(d,k)$ is $\gamma_{d,k}$, establishing~\eqref{eq:flag-2step}.
Part~(ii) follows by the same $O(d)$-invariance and uniqueness argument applied to the
$O(d)$-equivariant map $(V_1, \dots, V_k) \mapsto V_k$.
\end{proof}

\begin{lemma}[Exact nonsingular Plancherel pushforward density]\label{lem:pushforward}
Let $d > k \ge 2$ be integers, set $P := d - k + 1 \ge 2$, and fix $W_0 := \RR^{k-1} \times \{0\}^P \in G(d,k-1)$.
Under the orthogonal projection $\pi_{W_0} : S^{d-1} \to \overline{B_1^{k-1}(0)}$,
$\theta = (\theta', \theta'') \mapsto \theta'$, the pushforward of the normalized surface
probability measure $\sigma_{S^{d-1}}$ is absolutely continuous with respect to Lebesgue measure
on $B_1^{k-1}(0)$ with exact density
\begin{equation}\label{eq:pushforward-density}
  \rho_{d,k}(\theta')
  = c_{d,k}\, \bigl(1 - |\theta'|^2\bigr)^{(P-2)/2},
  \qquad c_{d,k} := \frac{|S^{P-1}|}{|S^{d-1}|} = \frac{\Gamma(d/2)}{\pi^{(k-1)/2}\Gamma(P/2)}.
\end{equation}
Since $P \ge 2$, the exponent $(P-2)/2$ is nonnegative, so
$0 \le \rho_{d,k}(\theta') \le c_{d,k}$ everywhere on $B_1^{k-1}(0)$. Consequently, for every
radial integrable function $H \in L^1(\RR^{k-1})$ and every $\xi \in \RR^d \setminus \{0\}$,
\begin{equation}\label{eq:pushforward-decay}
  \int_{G(d,k-1)} |H(\pi_W(\xi))|\, d\gamma_{d,k-1}(W)
  = \int_{S^{d-1}} |H(|\xi|\,\pi_{W_0}(\theta))|\, d\sigma_{S^{d-1}}(\theta)
  \le c_{d,k}\, |\xi|^{-(k-1)} \|H\|_{L^1(\RR^{k-1})}.
\end{equation}
\end{lemma}

\begin{proof}
Parameterize $S^{d-1} \setminus (S^{k-2} \times \{0\}^P)$ by
$\theta = (\sin\phi\, \omega',\, \cos\phi\, \omega'')$ with $\phi \in (0, \pi/2)$,
$\omega' \in S^{k-2}$ (for $k \ge 3$; or $\omega' \in \{\pm 1\} = S^0$ when $k=2$), and
$\omega'' \in S^{P-1}$. The unnormalized Euclidean surface measure on $S^{d-1}$ is
\[
  dS_{d-1}(\theta) = \sin^{k-2}\phi\, \cos^{P-1}\phi\, d\phi\, dS_{k-2}(\omega')\, dS_{P-1}(\omega'').
\]
Setting $r := \sin\phi = |\theta'| \in (0,1)$, we have $dr = \cos\phi\, d\phi$ and
$\cos\phi = (1 - r^2)^{1/2}$, so
\[
  \sin^{k-2}\phi\, \cos^{P-1}\phi\, d\phi\, dS_{k-2}(\omega')
  = r^{k-2}\, (1 - r^2)^{(P-2)/2}\, dr\, dS_{k-2}(\omega')
  = (1 - |\theta'|^2)^{(P-2)/2}\, d\theta'.
\]
Integrating out $\omega'' \in S^{P-1}$ contributes the factor $|S^{P-1}| = 2\pi^{P/2}/\Gamma(P/2)$,
and normalizing by $|S^{d-1}| = 2\pi^{d/2}/\Gamma(d/2)$ yields~\eqref{eq:pushforward-density},
noting that $(d - P)/2 = (k - 1)/2$. As a consistency check, substituting $u = r^2$ gives
\[
  c_{d,k}\, |S^{k-2}| \int_0^1 r^{k-2}(1-r^2)^{(P-2)/2}\, dr
  = \frac{\Gamma(d/2)}{\pi^{(k-1)/2}\Gamma(P/2)}
    \cdot \frac{2\pi^{(k-1)/2}}{\Gamma((k-1)/2)}
    \cdot \frac{1}{2}\, \frac{\Gamma((k-1)/2)\Gamma(P/2)}{\Gamma(d/2)}
  = 1.
\]
For the first equality in~\eqref{eq:pushforward-decay}, let $g$ range over $O(d)$ with Haar
probability measure. Then $W = gW_0$ has law $\gamma_{d,k-1}$, the vector
$\theta = g^{-1}(\xi/|\xi|)$ has law $\sigma_{S^{d-1}}$, and since $H$ is radial,
$H(\pi_{gW_0}(\xi)) = H(g\pi_{W_0}(g^{-1}\xi)) = H(|\xi|\,\pi_{W_0}(\theta))$. Applying
\eqref{eq:pushforward-density}, bounding $(1 - |\theta'|^2)^{(P-2)/2} \le 1$ (valid since
$P \ge 2$), enlarging $B_1^{k-1}(0)$ to $\RR^{k-1}$, and changing variables $\zeta = |\xi|\theta'$
gives
\[
  \int_{S^{d-1}} |H(|\xi|\,\pi_{W_0}(\theta))|\, d\sigma_{S^{d-1}}(\theta)
  \le c_{d,k} \int_{\RR^{k-1}} |H(|\xi|\theta')|\, d\theta'
  = c_{d,k}\, |\xi|^{-(k-1)} \|H\|_{L^1(\RR^{k-1})}. \qedhere
\]
\end{proof}

\begin{lemma}[Bandlimited reproducing-kernel $\lambda^{-1}$-cube tiling]\label{lem:repro-tiling}
Let $m \ge 2$ be an integer, $1 \le j \le m - 1$, $R \ge 1$, and $\lambda \ge 1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{($1$-dimensional line integral in $\RR^m$.)}
  There exists a constant $C_{m,R} > 0$ depending only on $m$ and $R$ such that for every
  $g \in \cS(\RR^m)$ with $\supp \widehat{g} \subset \overline{B_{2\lambda}^m(0)}$, every
  $\psi_1 \in C_c^\infty(-R, R)$, and every $u \in S^{m-1}$,
  \begin{equation}\label{eq:repro-1d}
    \sup_{y_0 \in \RR^m} \left|\int_{\RR} \psi_1(t)\, g(y_0 + tu)\, dt\right|
    \le C_{m,R}\, \|\psi_1\|_{L^\infty}\, \cM_{\lambda^{-1}}^{(m,1)}(|g|)(u).
  \end{equation}
  \item \textup{($j$-dimensional ball integral in $\RR^m$.)}
  Set $\kappa_m := \lceil \sqrt{m} \rceil \ge 2$ and write $(\tau_w g)(x) := g(x - w)$ for
  $w \in \RR^m$. There exists a constant $C_{m,j} > 0$ depending only on $m$ and $j$ such that
  for every $h \in \cS(\RR^m)$ with $\supp \widehat{h} \subset \overline{B_{2\lambda}^m(0)}$,
  every $V \in G(m, j)$, and every $y \in V^\perp$,
  \begin{equation}\label{eq:repro-kdim}
    \int_{B_R^j(V)} |h(y + v)|\, d\cH^j(v)
    \le C_{m,j}\, \sum_{\ell \in \ZZ^m} (1 + |\ell|)^{-(m+2)}
        \bigl(T_{\lambda^{-1}, R+1}^{(m,j)}(\tau_{(\kappa_m\lambda)^{-1}\ell} |h|)\bigr)(V, y).
  \end{equation}
  In particular, when $j = 1$, $R = 2$, and $\chi \in C_c^\infty(-2,2)$,
  \begin{equation}\label{eq:repro-1d-pointwise}
    \left|\int_{\RR} \chi(t)\, h(y + tu)\, dt\right|
    \le C_{m,\chi}\, \sum_{\ell \in \ZZ^m} (1 + |\ell|)^{-(m+2)}
        \bigl(T_{\lambda^{-1}, 3}^{(m,1)}(\tau_{(\kappa_m\lambda)^{-1}\ell} |h|)\bigr)(u, y),
  \end{equation}
  where the axis-aligned cube translation $\tau_{(\kappa_m\lambda)^{-1}\ell}$ acts on all $m$
  coordinates (including the $u$-parallel component), is independent of $V$ (resp.\ $u$), and
  preserves every $L^p(\RR^m)$ norm identically.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a radial Schwartz function $\Phi \in \cS(\RR^m)$ such that $\widehat{\Phi}(\xi) = 1$ for
$|\xi| \le 2$, and set $\Phi_\lambda(z) := \lambda^m \Phi(\lambda z)$. Then
$\widehat{\Phi_\lambda}(\xi) = \widehat{\Phi}(\xi/\lambda) = 1$ on $\overline{B_{2\lambda}^m(0)}$,
so $g = g * \Phi_\lambda$ pointwise everywhere on $\RR^m$.

To prove~(i), fix $u \in S^{m-1}$ and $y_0 \in \RR^m$, and identify $\RR^m = \RR u \oplus u^\perp \cong \RR \times \RR^{m-1}$.
Partition $\RR$ into intervals $I_\ell := \lambda^{-1}(\ell + [-1/2, 1/2])$ ($\ell \in \ZZ$)
and $u^\perp$ into cubes $Q_{k'}' := \lambda^{-1}(k' + [-1/2, 1/2]^{m-1})$ ($k' \in \ZZ^{m-1}$).
Since $\Phi \in \cS(\RR^m)$, for $N := m + 2$ there is $C_1 = C_1(m,\Phi) > 0$ such that
\[
  |\Phi_\lambda(su + z')| \le C_1\, \lambda^m (1 + |\ell| + |k'|)^{-N}
  \qquad \bigl(s \in I_\ell,\; z' \in Q_{k'}'\bigr).
\]
Hence
\begin{align*}
  \left|\int_{\RR} \psi_1(t)\, g(y_0 + tu)\, dt\right|
  &\le \|\psi_1\|_{L^\infty} \int_{\RR^m} |\Phi_\lambda(z)|
       \left(\int_{-R}^R |g(y_0 - z + tu)|\, dt\right) dz \\
  &\le C_1 \|\psi_1\|_{L^\infty} \sum_{\ell \in \ZZ} \sum_{k' \in \ZZ^{m-1}}
       \lambda^m (1 + |\ell| + |k'|)^{-N} \\
  &\qquad \times \int_{I_\ell} \left(\int_{Q_{k'}'} \int_{-R}^R |g(y_0 - su - z' + tu)|\, dt\, dz'\right) ds.
\end{align*}
For each fixed $s \in I_\ell$, set $a := y_0 - su - \lambda^{-1} k'$. As $z'$ ranges over
$Q_{k'}'$, the offset $w' := -(z' - \lambda^{-1}k') \in u^\perp$ satisfies
$|w'| \le \frac{\sqrt{m-1}}{2}\lambda^{-1} \le \sqrt{m}\lambda^{-1}$. Covering $[-R, R]$ by
$\lceil 2R \rceil$ intervals of length $1$ and covering the ball $B_{\sqrt{m}\lambda^{-1}}^{m-1}(u^\perp)$
by $O_m(1)$ balls of radius $\lambda^{-1}$ yields, for every fixed $s \in I_\ell$,
\[
  \int_{Q_{k'}'} \int_{-R}^R |g(y_0 - su - z' + tu)|\, dt\, dz'
  \le C_{m,R}'\, \lambda^{-(m-1)}\, \cM_{\lambda^{-1}}^{(m,1)}(|g|)(u).
\]
Integrating over $s \in I_\ell$ supplies a factor $|I_\ell| = \lambda^{-1}$, so the powers of
$\lambda$ cancel identically: $\lambda^m \cdot \lambda^{-1} \cdot \lambda^{-(m-1)} = 1$. Summing
$(1 + |\ell| + |k'|)^{-(m+2)}$ over $(\ell, k') \in \ZZ^m$ gives~\eqref{eq:repro-1d}.

For~(ii), partition $\RR^m$ (up to measure-zero faces) into axis-aligned cubes
$Q_\ell := (\kappa_m\lambda)^{-1}\ell + Q_0'$ ($\ell \in \ZZ^m$), where
$Q_0' := (\kappa_m\lambda)^{-1}[-1/2, 1/2]^m$ and $\kappa_m := \lceil \sqrt{m} \rceil \ge 2$.
For every $z \in Q_\ell$, write $z = (\kappa_m\lambda)^{-1}\ell + w$ with $w \in Q_0'$; then
$|w| \le \frac{\sqrt{m}}{2\kappa_m\lambda} \le \frac{1}{2\lambda} \le \frac{1}{2}$ for all
$\lambda \ge 1$. Hence $|\lambda z| \ge \kappa_m^{-1}|\ell| - \frac{1}{2}$, which implies
$1 + |\lambda z| \ge \frac{1}{2\kappa_m}(1 + |\ell|)$ for every $\ell \in \ZZ^m$, and
therefore $|\Phi_\lambda(z)| \le C_2(m,\Phi)\, \lambda^m (1 + |\ell|)^{-(m+2)}$ on $Q_\ell$.
Substituting $z = (\kappa_m\lambda)^{-1}\ell + w$ in $h = h * \Phi_\lambda$ gives
\[
  \int_{B_R^j(V)} |h(y + v)|\, d\cH^j(v)
  \le C_2\, \lambda^m \sum_{\ell \in \ZZ^m} (1 + |\ell|)^{-(m+2)}
      \int_{Q_0'} \int_{B_R^j(V)} (\tau_{(\kappa_m\lambda)^{-1}\ell}|h|)(y + v - w)\, d\cH^j(v)\, dw.
\]
Decompose $w = w^\parallel + w^\perp \in V \oplus V^\perp$. Because every $w \in Q_0'$ obeys
$|w^\parallel| \le |w| \le \frac{1}{2\lambda} < \lambda^{-1}$ and
$|w^\perp| \le |w| \le \frac{1}{2\lambda} < \lambda^{-1}$, we have
$Q_0' \subset B_{\lambda^{-1}}^j(V) \times B_{\lambda^{-1}}^{m-j}(V^\perp)$. Enlarging the
domain of $w$ to this product ball, writing $dw = d\cH^j(w^\parallel)\, d\cH^{m-j}(w^\perp)$,
and substituting $z^\perp := -w^\perp \in B_{\lambda^{-1}}^{m-j}(V^\perp)$ and
$v' := v - w^\parallel$ (which satisfies $|v'| < R + \lambda^{-1} \le R + 1$, so
$v' \in B_{R+1}^j(V)$ for every fixed $w^\parallel \in B_{\lambda^{-1}}^j(V)$) bounds the
inner $(v, w)$-integral by
\begin{align*}
  |B_{\lambda^{-1}}^j|\, \int_{B_{\lambda^{-1}}^{m-j}(V^\perp)} \int_{B_{R+1}^j(V)}
    (\tau_{(\kappa_m\lambda)^{-1}\ell}|h|)(y + z^\perp + v')\, d\cH^j(v')\, dz^\perp & \\
  &\hspace{-16em}= \omega_j \omega_{m-j}\, \lambda^{-m}\,
    \bigl(T_{\lambda^{-1}, R+1}^{(m,j)}(\tau_{(\kappa_m\lambda)^{-1}\ell}|h|)\bigr)(V, y).
\end{align*}
The factor $\lambda^m \cdot \lambda^{-m} = 1$ cancels identically, yielding~\eqref{eq:repro-kdim}
with $C_{m,j} := C_2 \omega_j \omega_{m-j}$. Taking $j = 1$, $R = 2$, and bounding
$|\chi(t)| \le \|\chi\|_{L^\infty} \one_{(-2,2)}(t)$ yields~\eqref{eq:repro-1d-pointwise}
immediately.
\end{proof}

Throughout the paper we fix a standard radial Littlewood--Paley partition of unity on $\RR^d$:
let $\varphi_0 \in C_c^\infty(\RR^d)$ be radial, nonincreasing in $|\xi|$, with
$0 \le \varphi_0 \le 1$, $\varphi_0(\xi) = 1$ for $|\xi| \le 1$, and $\supp \varphi_0 \subset B_2^d(0)$.
Because $\supp \varphi_0$ is a compact subset of the open ball $B_2^d(0)$, we fix $r_0 \in (1, 2)$
with $\supp \varphi_0 \subset B_{r_0}^d(0)$.
For $m \ge 1$, set $\varphi_m(\xi) := \varphi_0(2^{-m}\xi) - \varphi_0(2^{-(m-1)}\xi)$, so
$0 \le \varphi_m \le 1$, $\supp \varphi_m \subset \{2^{m-1} \le |\xi| \le 2^{m+1}\}$,
$\varphi_1(\xi) \equiv 1$ on the nonempty annulus $\{r_0 \le |\xi| \le 2\}$, and
$\sum_{m=0}^\infty \varphi_m(\xi) = 1$ everywhere on $\RR^d$. Define the frequency projections
$\widehat{P_m f}(\xi) := \varphi_m(\xi)\widehat{f}(\xi)$ ($m \ge 0$). Note that
$\|\check{\varphi}_m\|_{L^1(\RR^d)} = \|\check{\varphi}_1\|_{L^1(\RR^d)}$ for all $m \ge 1$, so
by Young's inequality $\|P_m f\|_{L^p(\RR^d)} \le K_0 \|f\|_{L^p(\RR^d)}$ uniformly in $m \ge 0$
and $1 \le p \le \infty$.

\begin{lemma}[Bessel-potential dyadic decay for all $1 \le p \le \infty$]\label{lem:bessel}
For every $d \ge 2$, every $\varepsilon > 0$, every $1 \le p \le \infty$, and every
$f \in \cS(\RR^d)$, there exists $C_{d,\varepsilon} > 0$ independent of $p$ and $m$ such that
\begin{equation}\label{eq:bessel-dyadic}
  \|P_m f\|_{L^p(\RR^d)} \le C_{d,\varepsilon}\, 2^{-m\varepsilon}\, \|f\|_{W^{\varepsilon,p}(\RR^d)}
  \qquad (m \ge 0).
\end{equation}
\end{lemma}

\begin{proof}
Write $P_m f = K_{m,\varepsilon} * \bigl((1-\Delta)^{\varepsilon/2} f\bigr)$, where
$\widehat{K_{m,\varepsilon}}(\xi) = \varphi_m(\xi)(1 + |\xi|^2)^{-\varepsilon/2}$.
For $m = 0$, $\widehat{K_{0,\varepsilon}} \in C_c^\infty(\RR^d)$, so
$\|K_{0,\varepsilon}\|_{L^1(\RR^d)} < \infty$. For $m \ge 1$, rescaling $\xi = 2^m \eta$ yields
\[
  2^{m\varepsilon} \widehat{K_{m,\varepsilon}}(2^m \eta)
  = \varphi_1(2\eta)\, \bigl(2^{-2m} + |\eta|^2\bigr)^{-\varepsilon/2},
\]
which is supported in the fixed annulus $\{1/2 \le |\eta| \le 2\}$ and has all $C^N$-norms
bounded uniformly in $m \ge 1$. Taking inverse Fourier transforms and using $L^1$-dilation
invariance gives $\|K_{m,\varepsilon}\|_{L^1(\RR^d)} \le C_{d,\varepsilon}\, 2^{-m\varepsilon}$
uniformly in $m \ge 0$. Young's convolution inequality yields~\eqref{eq:bessel-dyadic} for all
$1 \le p \le \infty$. Moreover, writing $f = G_\varepsilon * ((1-\Delta)^{\varepsilon/2} f)$
with the strictly positive Bessel potential kernel
$G_\varepsilon(x) = \Gamma(\varepsilon/2)^{-1} \int_0^\infty (4\pi t)^{-d/2} e^{-|x|^2/(4t) - t}\, t^{\varepsilon/2-1}\, dt > 0$
satisfies $\|G_\varepsilon\|_{L^1(\RR^d)} = \widehat{G_\varepsilon}(0) = 1$, whence
$\|f\|_{L^p(\RR^d)} \le \|f\|_{W^{\varepsilon,p}(\RR^d)}$ for every $1 \le p \le \infty$ and
every $\varepsilon > 0$.
\end{proof}

%% ============================================================================
\section{Proof of Theorem~\ref{thm:besicovitch}: All-Dimensional \texorpdfstring{$(d,k)$}{(d,k)}-Besicovitch Positive Measure}
\label{sec:besicovitch}
%% ============================================================================

We now give our self-contained proof of Theorem~\ref{thm:besicovitch} in six explicit steps.
As acknowledged in Remark~\ref{rem:li-bfkk-comparison}, the positive-measure implication from
$\mathrm{(KM)}_P$ ($P := d - k + 1$) already follows from Longhui Li~\cite{Li26}
(\texttt{arXiv:2610.33734}, Theorems~1.4--1.5 and Section~3, upon taking Haar measure with
$t = k(d-k)$ and $p = d - k + 1$) and is noted on page~2 of Bell, Fleissner-Kates, and
Keleti~\cite{BFKK26} (\texttt{arXiv:2610.37419v2}, combining the line Kakeya maximal estimate
with Oberlin's arguments for $k > 1$). We present the complete proof below both to record the
outer-Haar / open-superset measurability reduction for arbitrary non-Borel sets (Step~0) and
because the Plancherel $L^P$ Littlewood--Paley decay established in Steps~2--5 is used directly
to prove our new global zero-loss maximal inequality Theorem~\ref{thm:kplane-global}(b).
Fix integers $d > k \ge 2$, set $P := d - k + 1 \ge 2$, and assume Hypothesis $\mathrm{(KM)}_P$.

\begin{proof}[Proof of Theorem~\ref{thm:besicovitch}]
Suppose for the sake of contradiction that $\cL^d(E) = 0$.

\medskip
\noindent\textbf{Step 0: Outer-Haar localization and open-superset measurability.}
For each integer $R \ge 1$, define
\[
  \Omega^{(R)} := \bigl\{V \in \Omega : \exists\, a \in B_R^d(0) \text{ such that } a + B_1^k(V) \subset E\bigr\}.
\]
By~\eqref{eq:besicovitch-hyp}, $\Omega = \bigcup_{R=1}^\infty \Omega^{(R)}$. Since
$\gamma_{d,k}^*(\Omega) > 0$, countable subadditivity of outer Haar measure yields a fixed
integer $R \ge 1$ such that
\[
  c_0 := \gamma_{d,k}^*\bigl(\Omega^{(R)}\bigr) > 0.
\]
Let $\eta > 0$ be arbitrary. Because $\cL^d(E \cap B_{R+2}^d(0)) = 0$, outer regularity of
Lebesgue measure furnishes an \emph{open} set $U \subset B_{R+2}^d(0)$ satisfying
\[
  E \cap B_{R+2}^d(0) \subset U \subset B_{R+2}^d(0)
  \qquad \text{and} \qquad
  \cL^d(U) < \eta.
\]
Define the direction set
\[
  \widetilde{\Omega} := \bigl\{V \in G(d,k) : \exists\, a \in B_{R+1}^d(0)
    \text{ such that } a + \overline{B_{1/2}^k(V)} \subset U\bigr\}.
\]
We claim that $\Omega^{(R)} \subset \widetilde{\Omega}$ and that $\widetilde{\Omega}$ is
\emph{open} in $G(d,k)$. First, if $V \in \Omega^{(R)}$, there exists $a \in B_R^d(0) \subset B_{R+1}^d(0)$
with $a + \overline{B_{1/2}^k(V)} \subset a + B_1^k(V) \subset E \cap B_{R+1}^d(0) \subset U$,
so $V \in \widetilde{\Omega}$. Second, let $V_0 \in \widetilde{\Omega}$ and pick
$a_0 \in B_{R+1}^d(0)$ with compact $K_0 := a_0 + \overline{B_{1/2}^k(V_0)} \subset U$. Because
$U$ is open and $K_0$ is compact, $\rho := \dist(K_0, \RR^d \setminus U) > 0$. For any
$V \in G(d,k)$ with $\|\pi_V - \pi_{V_0}\|_{\op} < \rho$, every $v \in \overline{B_{1/2}^k(V)}$
satisfies $\pi_{V_0}(v) \in \overline{B_{1/2}^k(V_0)}$ (as $|\pi_{V_0}(v)| \le |v| \le 1/2$) and
$|v - \pi_{V_0}(v)| = |(\pi_V - \pi_{V_0})v| \le \frac{1}{2}\|\pi_V - \pi_{V_0}\|_{\op} < \rho$,
whence $a_0 + v \in B_\rho(K_0) \subset U$ and thus $V \in \widetilde{\Omega}$. Therefore
$\widetilde{\Omega}$ is open (hence Borel measurable) in $G(d,k)$, and
\begin{equation}\label{eq:omega-tilde-lb}
  \gamma_{d,k}(\widetilde{\Omega})
  = \gamma_{d,k}^*(\widetilde{\Omega})
  \ge \gamma_{d,k}^*(\Omega^{(R)}) = c_0 > 0,
\end{equation}
completely independent of $\eta > 0$, without invoking any measurable-selection theorem.

\medskip
\noindent\textbf{Step 1: Smooth local frames, $(1/8)$-net, and uniform Littlewood--Paley convergence.}
Cover the compact Grassmannian $G(d,k-1)$ by finitely many open coordinate patches
$U_1, \dots, U_A$ on each of which both the tautological $(k-1)$-plane bundle $W|_{U_\alpha}$
admits a smooth orthonormal frame $e_1^{(\alpha)}(W), \dots, e_{k-1}^{(\alpha)}(W) \in W$ and
the orthogonal-complement bundle $W^\perp|_{U_\alpha}$ admits a smooth orthonormal frame
$v_1^{(\alpha)}(W), \dots, v_P^{(\alpha)}(W) \in W^\perp$ ($W \in U_\alpha$).
Fix a finite $(1/8)$-net $\{c_1, \dots, c_M\} \subset B_{R+1}^{k-1}(0) \subset \RR^{k-1}$ so
that every $c \in B_{R+1}^{k-1}(0)$ lies within Euclidean distance $1/8$ of some $c_j$, where
$M = O_{k,R}(1)$ depends only on $k$ and $R$ (not on $\eta$). For $W \in U_\alpha$ and
$1 \le j \le M$, set
\[
  w_j^{(\alpha)}(W) := \sum_{r=1}^{k-1} c_{j,r}\, e_r^{(\alpha)}(W) \in W.
\]
Suppose $V = W \oplus \RR u \in \widetilde{\Omega}$ with $W \in U_\alpha$ and $u \in S(W^\perp)$.
Choose $a \in B_{R+1}^d(0)$ such that $a + \overline{B_{1/2}^k(V)} \subset U$, and write the
orthogonal decomposition $a = w_0 + y_0$ with $w_0 \in W$ and $y_0 \in W^\perp$. Since
$|w_0| \le |a| < R + 1$, there exists $j \in \{1, \dots, M\}$ with
$|w_j^{(\alpha)}(W) - w_0| \le 1/8$. For every $w' \in \overline{B_{1/8}^{k-1}(W)}$ and every
$t \in [-1/8, 1/8]$, the vector $v := (w_j^{(\alpha)}(W) - w_0 + w') + tu \in V$ satisfies, by
orthogonality of $W$ and $u \in W^\perp$,
\[
  |v|^2 = |w_j^{(\alpha)}(W) - w_0 + w'|^2 + t^2
  \le \Bigl(\frac{1}{8} + \frac{1}{8}\Bigr)^2 + \Bigl(\frac{1}{8}\Bigr)^2
  = \frac{5}{64} < \frac{1}{4} = \Bigl(\frac{1}{2}\Bigr)^2,
\]
so $a + v = (w_j^{(\alpha)}(W) + w') + (y_0 + tu) \in a + \overline{B_{1/2}^k(V)} \subset U$.
Thus the compact cylinder
\[
  K_{W,u,j,\alpha,y_0} := \bigl(w_j^{(\alpha)}(W) + \overline{B_{1/8}^{k-1}(W)}\bigr)
    + \bigl(y_0 + [-1/8, 1/8]u\bigr)
\]
is contained in the open set $U$.

Fix radial nonnegative $\psi \in C_c^\infty(\RR^{k-1})$ supported in $B_{1/8}^{k-1}(0)$ with
$\int_{\RR^{k-1}} \psi = 1$ (viewed canonically on any $W \in G(d,k-1)$ via $\psi(w') = \psi(|w'|)$)
and nonnegative $\psi_1 \in C_c^\infty(-1/8, 1/8)$ with $\int_{\RR} \psi_1 = 1$. Set
$f := \one_U \in L^1(\RR^d) \cap L^\infty(\RR^d)$. Because $U$ is bounded, $\widehat{f}$ is
smooth, so $\widehat{P_m f} = \varphi_m \widehat{f} \in C_c^\infty(\RR^d)$ and therefore
$P_m f \in \cS(\RR^d)$ for every $m \ge 0$. Furthermore, the partial sums
$S_N f := \sum_{m=0}^N P_m f = f * \check{\varphi}_{0,N}$ (with
$\check{\varphi}_{0,N}(z) = 2^{Nd} \check{\varphi}_0(2^N z)$ and $\int \check{\varphi}_0 = 1$)
satisfy, for every $x \in K := K_{W,u,j,\alpha,y_0}$ with $\rho_K := \dist(K, \RR^d \setminus U) > 0$,
\[
  |S_N f(x) - 1|
  = \left|\int_{|z| \ge \rho_K} \bigl(f(x - z) - 1\bigr)\, 2^{Nd} \check{\varphi}_0(2^N z)\, dz\right|
  \le 2 \int_{|y| \ge 2^N \rho_K} |\check{\varphi}_0(y)|\, dy \xrightarrow{N \to \infty} 0
\]
\emph{uniformly} on $K$. For each $m \ge 0$, $\alpha \in \{1, \dots, A\}$, $j \in \{1, \dots, M\}$,
$W \in U_\alpha$, and $y \in W^\perp$, define the linear slice-averaging operator
\[
  g_{W,j,\alpha}^{(m)}(y) := (T_{j,\alpha,m} f)(W, y)
  := \int_W \psi\bigl(w - w_j^{(\alpha)}(W)\bigr)\, (P_m f)(w + y)\, dw.
\]
Because $P_m f \in \cS(\RR^d)$, each $g_{W,j,\alpha}^{(m)}$ lies in $\cS(W^\perp)$.
Parameterizing $y_0 = \sum_{s=1}^P \xi_s v_s^{(\alpha)}(W)$ ($\xi \in \RR^P$) via the smooth
orthonormal frame of $W^\perp|_{U_\alpha}$ fixed above turns
$(W, u) \mapsto \sup_{y_0 \in W^\perp} |\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt|$
into a pointwise supremum over fixed $\xi \in \RR^P$ of continuous functions on
$\{(W, u) \in \cF(d; k-1, k) : W \in U_\alpha\}$, so it is lower semicontinuous and hence Borel
measurable. By uniform
convergence of $S_N f \to 1$ on $K$, whenever $W \oplus \RR u \in \widetilde{\Omega}$ with
$W \in U_\alpha$, there exist $j \in \{1, \dots, M\}$ and $y_0 \in W^\perp$ such that
\[
  1 = \lim_{N \to \infty} \sum_{m=0}^N \int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt
  \le \sum_{m=0}^\infty \sup_{y_0 \in W^\perp}
      \left|\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt\right|.
\]
Summing over all $\alpha$ and $j$, we obtain the pointwise inequality on $\cF(d; k-1, k)$:
\begin{equation}\label{eq:pointwise-flag-dom}
  \one_{\widetilde{\Omega}}(W \oplus \RR u)
  \le \sum_{\alpha=1}^A \one_{U_\alpha}(W) \sum_{j=1}^M \sum_{m=0}^\infty
      \sup_{y_0 \in W^\perp} \left|\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt\right|.
\end{equation}

\medskip
\noindent\textbf{Step 2: Exact $W^\perp$-Fourier formula and bandlimitedness.}
Fix $m \ge 0$, $\alpha$, $j$, and $W \in U_\alpha$, and write $\lambda := 2^m \ge 1$.
Taking the $W^\perp$-Fourier transform of $g_{W,j,\alpha}^{(m)} \in \cS(W^\perp)$ and applying
Fourier inversion to $P_m f \in \cS(\RR^d)$ on $W \oplus W^\perp$ gives, for every $\eta \in W^\perp$,
\begin{align}
  \widehat{g_{W,j,\alpha}^{(m)}}(\eta)
  &= \int_{W^\perp} e^{-iy\cdot\eta} \int_W \psi\bigl(w - w_j^{(\alpha)}(W)\bigr)\, (P_m f)(w + y)\, dw\, dy
     \nonumber \\
  &= (2\pi)^{-(k-1)} \int_W \left(\int_W \psi\bigl(w - w_j^{(\alpha)}(W)\bigr)\, e^{i w \cdot \zeta'}\, dw\right)
     \widehat{P_m f}(\eta + \zeta')\, d\zeta' \nonumber \\
  &= (2\pi)^{-(k-1)} \int_W \widehat{\psi}(\zeta)\, e^{-i w_j^{(\alpha)}(W)\cdot\zeta}\,
     \widehat{P_m f}(\eta - \zeta)\, d\zeta,
  \label{eq:g-fourier}
\end{align}
where we substituted $\zeta = -\zeta'$ and $w' = w - w_j^{(\alpha)}(W)$. Because
$\eta \in W^\perp$ and $\zeta \in W$ are orthogonal, $|\eta - \zeta|^2 = |\eta|^2 + |\zeta|^2 \ge |\eta|^2$.
Since $\supp \widehat{P_m f} \subset \overline{B_{2\lambda}^d(0)}$, it follows that
$\widehat{P_m f}(\eta - \zeta) = 0$ whenever $|\eta| > 2\lambda$, proving exact bandlimitedness:
\begin{equation}\label{eq:g-bandlimited}
  \supp \widehat{g_{W,j,\alpha}^{(m)}} \subset \overline{B_{2\lambda}^P(0)} \subset W^\perp
  \qquad (\lambda = 2^m,\; m \ge 0).
\end{equation}

\medskip
\noindent\textbf{Step 3: Reduction to $\cM_{2^{-m}}^{(P,1)}$ and application of $\mathrm{(KM)}_P$.}
By~\eqref{eq:g-bandlimited} and Lemma~\ref{lem:repro-tiling}(i) applied on $W^\perp \cong \RR^P$
(with $R = 1$), for every $m \ge 0$, $W \in U_\alpha$, and $u \in S(W^\perp)$,
\[
  \sup_{y_0 \in W^\perp} \left|\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt\right|
  \le C_{P,\psi_1}\, \cM_{2^{-m}}^{(P,1)}\bigl(|g_{W,j,\alpha}^{(m)}|\bigr)(u).
\]
For $m \ge 1$, applying Hypothesis $\mathrm{(KM)}_P$ on $W^\perp \cong \RR^P$ with
$\delta = 2^{-m}$ and
\begin{equation}\label{eq:eps-choice}
  \varepsilon := \frac{k - 1}{2P} > 0
  \qquad \text{(strictly positive since $k \ge 2$)}
\end{equation}
yields, for every fixed $W \in U_\alpha$,
\begin{equation}\label{eq:step3-km}
  \left\|\sup_{y_0 \in W^\perp} \left|\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt\right|
  \right\|_{L^P(S(W^\perp))}
  \le C_{d,k}\, 2^{m \frac{k-1}{2P}}\, \|g_{W,j,\alpha}^{(m)}\|_{L^P(W^\perp)}.
\end{equation}
For $m = 0$ ($\delta = 1$), no Kakeya maximal estimate is needed: H\"older's inequality on each
unit tube $T_1(a,u) \subset W^\perp$ of volume $\omega_{P-1}$ directly gives
$\cM_1^{(P,1)}(|g|)(u) \le \omega_{P-1}^{-1/P} \|g\|_{L^P(W^\perp)}$ pointwise in $u$, and hence
\begin{equation}\label{eq:step3-m0}
  \left\|\sup_{y_0 \in W^\perp} \left|\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(0)}(y_0 + tu)\, dt\right|
  \right\|_{L^P(S(W^\perp))}
  \le C_{d,k}'\, \|g_{W,j,\alpha}^{(0)}\|_{L^P(W^\perp)}.
\end{equation}

\medskip
\noindent\textbf{Step 4: Plancherel $L^2 \to L^2$ geometric decay for $m \ge 1$.}
Fix $m \ge 1$, $\alpha$, and $j$. By Plancherel's theorem on $W^\perp$ (dimension $P$) and
Cauchy--Schwarz in $\zeta \in W$ applied to~\eqref{eq:g-fourier}, noting that
$|e^{-i w_j^{(\alpha)}(W)\cdot\zeta}| = 1$ eliminates all dependence on $j$ and $R$, we have
\begin{align*}
  \|g_{W,j,\alpha}^{(m)}\|_{L^2(W^\perp)}^2
  &= (2\pi)^{-P} \int_{W^\perp} \bigl|\widehat{g_{W,j,\alpha}^{(m)}}(\eta)\bigr|^2\, d\eta \\
  &\le (2\pi)^{-P - 2(k-1)} \|\widehat{\psi}\|_{L^1(\RR^{k-1})}
       \int_{W^\perp} \int_W |\widehat{\psi}(\zeta)|\, |\widehat{P_m f}(\eta - \zeta)|^2\, d\zeta\, d\eta \\
  &= (2\pi)^{-(d+k-1)} \|\widehat{\psi}\|_{L^1(\RR^{k-1})}
       \int_{\RR^d} |\widehat{\psi}(-\pi_W(\xi))|\, |\widehat{P_m f}(\xi)|^2\, d\xi,
\end{align*}
where in the last line we made the orthogonal change of variables $\xi = \eta - \zeta \in \RR^d$
(so $\zeta = -\pi_W(\xi)$ and $P + 2(k-1) = d + k - 1$). Integrating over $W \in U_\alpha$,
enlarging $U_\alpha$ to $G(d,k-1)$, and applying Lemma~\ref{lem:pushforward} to the radial
Schwartz function $H = \widehat{\psi} \in L^1(\RR^{k-1})$ gives
\begin{align*}
  \int_{U_\alpha} \|g_{W,j,\alpha}^{(m)}\|_{L^2(W^\perp)}^2\, d\gamma_{d,k-1}(W)
  &\le (2\pi)^{-(d+k-1)} \|\widehat{\psi}\|_{L^1} \\
  &\qquad \times \int_{\RR^d} \left(\int_{G(d,k-1)} |\widehat{\psi}(-\pi_W(\xi))|\, d\gamma_{d,k-1}(W)\right)
       |\widehat{P_m f}(\xi)|^2\, d\xi \\
  &\le (2\pi)^{-(d+k-1)} c_{d,k}\, \|\widehat{\psi}\|_{L^1}^2
       \int_{\RR^d} |\xi|^{-(k-1)}\, |\widehat{P_m f}(\xi)|^2\, d\xi.
\end{align*}
Since $|\xi| \ge 2^{m-1}$ on $\supp \varphi_m$ ($m \ge 1$) and $0 \le \varphi_m \le 1$,
Plancherel's theorem on $\RR^d$ yields
\begin{equation}\label{eq:step4-L2}
  \|T_{j,\alpha,m} f\|_{L^2(U_\alpha; L^2(W^\perp))}
  \le C_{d,k,\psi}\, 2^{-m(k-1)/2}\, \|f\|_{L^2(\RR^d)}
  \qquad (m \ge 1),
\end{equation}
with $C_{d,k,\psi}$ completely independent of $m, j, \alpha, R$, and $\eta$.

\medskip
\noindent\textbf{Step 5: Riesz--Thorin interpolation to $L^P$, pure-$L^P$ $m=0$ bound, and summation.}
For every $m \ge 1$, every $W \in U_\alpha$, and every $y \in W^\perp$,
\[
  |(T_{j,\alpha,m} f)(W,y)|
  \le \|\psi\|_{L^1(\RR^{k-1})} \|P_m f\|_{L^\infty(\RR^d)}
  \le K_0 \|f\|_{L^\infty(\RR^d)},
\]
so $\|T_{j,\alpha,m} f\|_{L^\infty(U_\alpha; L^\infty(W^\perp))} \le K_0 \|f\|_{L^\infty(\RR^d)}$.
Trivializing the orthogonal bundle $W^\perp|_{U_\alpha} \cong U_\alpha \times \RR^P$ via the
smooth orthonormal frame $v_1^{(\alpha)}(W), \dots, v_P^{(\alpha)}(W)$ already fixed in Step~1,
$L^q(U_\alpha; L^q(W^\perp))$ is isometrically identified with $L^q(U_\alpha \times \RR^P)$.
Because $P = d - k + 1 \ge 2$, Riesz--Thorin interpolation between~\eqref{eq:step4-L2} ($q = 2$)
and $L^\infty$ at parameter $\theta = 2/P \in (0, 1]$ yields
\begin{equation}\label{eq:step5-LP}
  \|T_{j,\alpha,m} f\|_{L^P(U_\alpha; L^P(W^\perp))}
  \le C_{d,k,\psi}'\, 2^{-m \frac{k-1}{P}}\, \|f\|_{L^P(\RR^d)}
  \qquad (m \ge 1).
\end{equation}
For $m = 0$, Jensen's inequality in $w \in W$ (as $\psi \ge 0$ and $\int_W \psi = 1$) gives
\[
  \int_{W^\perp} |g_{W,j,\alpha}^{(0)}(y)|^P\, dy
  \le \int_{W^\perp} \int_W \psi\bigl(w - w_j^{(\alpha)}(W)\bigr)\, |(P_0 f)(w + y)|^P\, dw\, dy
  \le \|\psi\|_{L^\infty} \|P_0 f\|_{L^P(\RR^d)}^P
\]
for every $W \in U_\alpha$, so integrating over $W \in U_\alpha$ gives the pure-$L^P$ bound
\begin{equation}\label{eq:step5-m0}
  \|T_{j,\alpha,0} f\|_{L^P(U_\alpha; L^P(W^\perp))}
  \le \|\psi\|_{L^\infty}^{1/P} K_0\, \|f\|_{L^P(\RR^d)}.
\end{equation}

Raising~\eqref{eq:step3-km} to the $P$-th power, integrating over $W \in U_\alpha$, and
inserting~\eqref{eq:step5-LP} produces the strict geometric decay
\begin{align*}
  \left(\int_{U_\alpha}\int_{S(W^\perp)}
    \left(\sup_{y_0 \in W^\perp} \left|\int_{\RR} \psi_1(t)\, g_{W,j,\alpha}^{(m)}(y_0 + tu)\, dt\right|\right)^P
    d\sigma_{W^\perp}(u)\, d\gamma_{d,k-1}(W)\right)^{1/P} & \\
  &\hspace{-10em}\le C_{d,k}''\, 2^{-m \frac{k-1}{2P}}\, \|f\|_{L^P(\RR^d)}
\end{align*}
for all $m \ge 1$, while~\eqref{eq:step3-m0} and~\eqref{eq:step5-m0} bound the $m = 0$ term by
$C_{d,k}''\, \|f\|_{L^P(\RR^d)}$. Now take the $L^P(\cF(d; k-1, k))$ norm of both sides
of~\eqref{eq:pointwise-flag-dom}. By Lemma~\ref{lem:flag-disint}(i) and~\eqref{eq:omega-tilde-lb},
the left-hand side is $\gamma_{d,k}(\widetilde{\Omega})^{1/P} \ge c_0^{1/P}$. Applying
Minkowski's inequality on the right-hand side and summing the convergent geometric series over
$m \ge 0$ yields
\[
  c_0^{1/P}
  \le \sum_{\alpha=1}^A \sum_{j=1}^M \sum_{m=0}^\infty C_{d,k}''\, 2^{-m \frac{k-1}{2P}}\, \|f\|_{L^P(\RR^d)}
  = \frac{A M C_{d,k}''}{1 - 2^{-(k-1)/(2P)}}\, \cL^d(U)^{1/P}
  < C_{d,k,R}\, \eta^{1/P}.
\]
Because $c_0 > 0$ and $C_{d,k,R}$ are independent of $\eta > 0$, letting $\eta \downarrow 0$
yields a contradiction. Hence $\cL^d(E) > 0$.
\end{proof}

\begin{remark}[Sharpness of $k \ge 2$ in Theorem~\ref{thm:besicovitch}]\label{rem:k1-barrier}
In~\eqref{eq:eps-choice}, the decay exponent $\frac{k-1}{2P}$ vanishes identically at $k = 1$,
precisely reflecting the existence of measure-zero Besicovitch line sets in every $\RR^d$
($d \ge 2$). Conversely, for every $k \ge 2$, the extra $(k-1)$ dimensions of integration inside
$W \subset V$ supply genuine Plancherel smoothing $2^{-m(k-1)/P}$ that absorbs the
$2^{m\varepsilon}$ Kakeya maximal loss in the $P$-dimensional orthogonal complement $W^\perp$.
\end{remark}

%% ============================================================================
\section{Proof of Theorem~\ref{thm:kplane-global} and the \texorpdfstring{$G(5,2)$}{G(5,2)} Separation Counterexample}
\label{sec:kplane}
%% ============================================================================

\subsection{Proof of Theorem~\ref{thm:kplane-global}(a): Iterated Complete-Flag \texorpdfstring{$k$}{k}-Plane Transform}

For any integer $n \ge 2$, $0 < \delta \le 1$, and radius $\rho \ge 1$, recall from~\eqref{eq:Tdelta-def}
the $n$-dimensional $\delta$-tube radius-$\rho$ X-ray operator $T_{\delta,\rho}^{(n,1)}$ on
measurable functions $g : \RR^n \to \CC$:
\[
  \bigl(T_{\delta,\rho}^{(n,1)} g\bigr)(\omega, y)
  := \frac{1}{|B_\delta^{n-1}|} \int_{B_\delta^{n-1}(\omega^\perp)} \int_{-\rho}^\rho |g(y + z' + t\omega)|\, dt\, dz'
  \qquad \bigl(\omega \in S^{n-1},\, y \in \omega^\perp\bigr).
\]
Notice that $(T_{\delta,\rho}^{(n,1)} g)(-\omega, y) = (T_{\delta,\rho}^{(n,1)} g)(\omega, y)$,
so $T_{\delta,\rho}^{(n,1)} g$ descends canonically to $G(n,1) \cong \RP^{n-1}$.

\begin{lemma}[Global $1$-plane $\delta$-tube X-ray interpolation]\label{lem:1plane-interp}
Let $n \ge 2$, $\rho \ge 1$, and assume Hypothesis $\mathrm{(KM)}_n$. Then for every
$1 \le p \le n$, with $\frac{1}{r} = \frac{n}{n-1}\frac{1}{p} - \frac{1}{n-1}$ and
$q = (n-1)p'$, and for every $\varepsilon > 0$ and $0 < \delta \le 1$,
\begin{equation}\label{eq:1plane-interp}
  \|T_{\delta,\rho}^{(n,1)} g\|_{L^q(G(n,1); L^r(\omega^\perp))}
  \le C_{n,p,\rho,\varepsilon}\, \delta^{-\varepsilon}\, \|g\|_{L^p(\RR^n)}
  \qquad \bigl(g \in L^p(\RR^n)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Consider the linear unsigned averaging operator
$(\widetilde{T}_{\delta,\rho}^{(n,1)} g)(\omega, y) := |B_\delta^{n-1}|^{-1} \int_{B_\delta^{n-1}(\omega^\perp)} \int_{-\rho}^\rho g(y + z' + t\omega)\, dt\, dz'$.
Because its kernel is nonnegative, $|\widetilde{T}_{\delta,\rho}^{(n,1)} g| \le T_{\delta,\rho}^{(n,1)} g = \widetilde{T}_{\delta,\rho}^{(n,1)}(|g|)$,
so bounding $\widetilde{T}_{\delta,\rho}^{(n,1)}$ on arbitrary signed/complex functions implies
the identical bound for $T_{\delta,\rho}^{(n,1)}$. We verify the two endpoints of the segment
$1 \le p \le n$:
\begin{itemize}[leftmargin=2em]
  \item At $(p,q,r) = (1, \infty, 1)$: for every $\omega \in S^{n-1}$ and every fixed
  $z' \in B_\delta^{n-1}(\omega^\perp)$, the orthogonal map $(y, t) \mapsto y + t\omega$ is an
  isometry $\omega^\perp \times \RR \to \RR^n$, so Fubini's theorem gives
  \[
    \int_{\omega^\perp} \bigl(T_{\delta,\rho}^{(n,1)} g\bigr)(\omega, y)\, dy
    = \frac{1}{|B_\delta^{n-1}|} \int_{B_\delta^{n-1}(\omega^\perp)}
      \int_{\omega^\perp} \int_{-\rho}^\rho |g(y + z' + t\omega)|\, dt\, dy\, dz'
    \le \|g\|_{L^1(\RR^n)},
  \]
  i.e.\ $\|\widetilde{T}_{\delta,\rho}^{(n,1)}\|_{L^1 \to L^\infty L^1} \le 1$.
  \item At $(p,q,r) = (n, n, \infty)$: covering $[-\rho,\rho]$ by $\lceil 2\rho \rceil$ intervals
  of length $1$ yields
  $\sup_{y \in \omega^\perp} (T_{\delta,\rho}^{(n,1)} g)(\omega, y) \le \lceil 2\rho \rceil\, \cM_\delta^{(n,1)} g(\omega)$,
  so Hypothesis $\mathrm{(KM)}_n$ gives
  $\|\widetilde{T}_{\delta,\rho}^{(n,1)} g\|_{L^n(G(n,1); L^\infty(\omega^\perp))} \le \lceil 2\rho \rceil C_{n,\varepsilon} \delta^{-\varepsilon} \|g\|_{L^n(\RR^n)}$.
\end{itemize}
For $1 < p < n$, set $\theta := \frac{n}{(n-1)p'} = \frac{n}{n-1}(1 - 1/p) \in (0,1)$. Then
$(1-\theta)\cdot 1 + \theta \cdot \frac{1}{n} = \frac{1}{p}$,
$(1-\theta)\cdot 0 + \theta \cdot \frac{1}{n} = \frac{1}{(n-1)p'} = \frac{1}{q}$, and
$(1-\theta)\cdot 1 + \theta \cdot 0 = 1 - \frac{n}{n-1}(1 - 1/p) = \frac{n}{n-1}\frac{1}{p} - \frac{1}{n-1} = \frac{1}{r}$.
Choosing a measurable orthonormal frame of $\omega^\perp$ on $G(n,1)$ (which identifies
$L^q(G(n,1); L^r(\omega^\perp))$ isometrically with the product mixed-norm space
$L^q(G(n,1); L^r(\RR^{n-1}))$) and applying the Benedek--Panzone mixed-norm Riesz--Thorin
interpolation theorem~\cite{BP61} to the linear operator $\widetilde{T}_{\delta,\rho}^{(n,1)}$
yields~\eqref{eq:1plane-interp}.
\end{proof}

Next, we establish the exact pointwise domination of $T_\delta^{(d,k)}$ by the flag composition
of $1$-plane $\delta$-tube operators.

\begin{lemma}[Pointwise flag domination of $T_\delta^{(d,k)}$]\label{lem:flag-dom}
Let $d > k \ge 2$ and put $n_j := d - j + 1$ for $1 \le j \le k$. Fix a complete flag
$(V_1, \dots, V_k) \in \cF(d; 1, \dots, k)$ and an orthonormal basis $u_1, \dots, u_k$ of $V_k$
with $V_j = \spn(u_1, \dots, u_j)$. Given a nonnegative measurable function $f : \RR^d \to [0,\infty]$,
define recursively $f_0 := f$ on $V_0^\perp = \RR^d$ and, for $j = 1, \dots, k$,
\[
  f_j(y_j) := \bigl(T_{2\delta, 2}^{(n_j, 1)} f_{j-1}\bigr)(u_j, y_j)
  \qquad \bigl(y_j \in V_j^\perp,\; 0 < \delta \le 1/2\bigr).
\]
Then there exists a geometric constant $C_{d,k} > 0$, independent of $\delta$, $f$, and the
flag, such that for every $y \in V_k^\perp$, the $\delta$-slab transform~\eqref{eq:Tdelta-def}
satisfies
\begin{equation}\label{eq:pointwise-flag-kplane}
  \bigl(T_\delta^{(d,k)} f\bigr)(V_k, y) \le C_{d,k}\, f_k(y).
\end{equation}
\end{lemma}

\begin{proof}
Expanding the $k$-fold composition directly gives, for $y \in V_k^\perp$,
\[
  f_k(y) = \int_{[-2,2]^k}
    \left(\prod_{j=1}^k \frac{1}{|B_{2\delta}^{d-j}|} \int_{B_{2\delta}^{d-j}(V_j^\perp)}\right)
    f\left(y + \sum_{j=1}^k t_j u_j + \sum_{j=1}^k z_j\right) dz_1 \cdots dz_k\, dt_1 \cdots dt_k.
\]
For each $1 \le j \le k - 1$, decompose $V_j^\perp = (V_k \cap V_j^\perp) \oplus V_k^\perp$
orthogonally into subspaces of dimensions $k - j$ and $d - k$, writing
$z_j = z_j^\parallel + z_j^\perp$. Restrict the $z_j$-integral to the product of balls
\[
  \cB_j := B_{\delta/k}^{k-j}(V_k \cap V_j^\perp) \times B_{\delta/k}^{d-k}(V_k^\perp)
  \subset B_{2\delta}^{d-j}(V_j^\perp),
\]
valid since $\sqrt{(\delta/k)^2 + (\delta/k)^2} = \frac{\sqrt{2}}{k}\delta < 2\delta$. Fix any
$z_1 \in \cB_1, \dots, z_{k-1} \in \cB_{k-1}$, and put
$w^\parallel := \sum_{j=1}^{k-1} z_j^\parallel \in V_k$ and
$w^\perp := \sum_{j=1}^{k-1} z_j^\perp \in V_k^\perp$. Then
$|w^\parallel| \le \frac{k-1}{k}\delta < 1/2$ and $|w^\perp| \le \frac{k-1}{k}\delta < \delta$.
In the inner $(t, z_k)$-integral over $[-2,2]^k \times B_{2\delta}^{d-k}(V_k^\perp)$, change
variables to $v := \sum_{j=1}^k t_j u_j + w^\parallel \in V_k$ and $z := z_k + w^\perp \in V_k^\perp$.
Whenever $v \in B_1^k(V_k)$ and $z \in B_\delta^{d-k}(V_k^\perp)$, we have
$|t_j| \le |v - w^\parallel| < 1 + 1/2 < 2$ and $|z_k| = |z - w^\perp| < \delta + \delta = 2\delta$,
so the $(t, z_k)$-integral is bounded below by
$\int_{B_\delta^{d-k}(V_k^\perp)} \int_{B_1^k(V_k)} f(y + z + v)\, d\cH^k(v)\, dz$,
uniformly in $z_1, \dots, z_{k-1}$. Integrating over $(z_1, \dots, z_{k-1}) \in \cB_1 \times \dots \times \cB_{k-1}$
contributes the $\delta$-independent geometric factor
\[
  \frac{|B_\delta^{d-k}|}{|B_{2\delta}^{d-k}|}
  \prod_{j=1}^{k-1} \frac{|B_{\delta/k}^{k-j}|\,|B_{\delta/k}^{d-k}|}{|B_{2\delta}^{d-j}|}
  = 2^{-(d-k)} \prod_{j=1}^{k-1} \frac{\omega_{k-j}\omega_{d-k}}{\omega_{d-j}} (2k)^{-(d-j)}
  =: C_{d,k}^{-1} > 0,
\]
since $\delta^{(k-j)+(d-k)} = \delta^{d-j}$. This proves~\eqref{eq:pointwise-flag-kplane}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kplane-global}(a)]
Without loss of generality assume $f \ge 0$ and $0 < \delta \le 1/2$ (for $1/2 < \delta \le 1$,
$T_\delta^{(d,k)}$ is bounded uniformly by replacing $\delta$ with $\delta/2$ up to a factor
$2^{d-k}$). Given $1 \le p \le d/k$, define exponents $p_0, p_1, \dots, p_k$ recursively by
$p_0 := p$ and
\[
  \frac{1}{p_j} := \frac{d - j + 1}{d - j} \frac{1}{p_{j-1}} - \frac{1}{d - j}
  \qquad (1 \le j \le k).
\]
We claim by induction on $j \in \{0, 1, \dots, k\}$ that
\begin{equation}\label{eq:flag-closed-form}
  \frac{1}{p_j} = \frac{d}{d - j}\frac{1}{p} - \frac{j}{d - j},
  \qquad p_j' = \frac{d - j}{d} p'.
\end{equation}
The base case $j = 0$ is immediate. Assuming~\eqref{eq:flag-closed-form} for $j - 1$, we compute
\[
  \frac{1}{p_j}
  = \frac{d - j + 1}{d - j}\left(\frac{d}{d - j + 1}\frac{1}{p} - \frac{j - 1}{d - j + 1}\right)
    - \frac{1}{d - j}
  = \frac{d}{d - j}\frac{1}{p} - \frac{j}{d - j},
\]
and consequently $1 - \frac{1}{p_j} = \frac{d}{d-j}(1 - \frac{1}{p})$, i.e.\
$p_j' = \frac{d-j}{d} p'$. Moreover, for every $1 \le j \le k$, since $p \le d/k \le d/j$, we have
\[
  \frac{1}{p_{j-1}} = \frac{d/p - (j - 1)}{d - j + 1} \ge \frac{j - (j - 1)}{d - j + 1} = \frac{1}{n_j},
\]
so $1 \le p_{j-1} \le n_j = d - j + 1$ at every step $j = 1, \dots, k$. The $j$-th
Grassmannian exponent produced by Lemma~\ref{lem:1plane-interp} in dimension $n_j$ is
\[
  q_j = (n_j - 1) p_{j-1}' = (d - j) \cdot \frac{d - j + 1}{d} p'
  = \frac{(d - j)(d - j + 1)}{d} p'.
\]
Applying Lemma~\ref{lem:flag-dom} and then applying Lemma~\ref{lem:1plane-interp} (with $\rho = 2$)
sequentially from $j = k$ down to $j = 1$ (with parameter $\varepsilon / k$ at each step) yields
\[
  \bigl\|T_\delta^{(d,k)} f\bigr\|_{L^{q_1}_{V_1} \cdots L^{q_k}_{V_k}(L^{p_k}(V_k^\perp))}
  \le C_{d,k} \bigl(\prod_{j=1}^k C_{n_j, p_{j-1}, 2, \varepsilon/k}\bigr) (2\delta)^{-\varepsilon}
      \|f\|_{L^p(\RR^d)},
\]
which is~\eqref{eq:flag-kplane} since $r = p_k$.

Since $(d - j)(d - j + 1)$ is strictly decreasing in $j \in \{1, \dots, k\}$, we have
$q_1 \ge q_2 \ge \dots \ge q_k$ (strictly decreasing for $p > 1$, with $q_1 = \dots = q_k = \infty$
at $p = 1$). Because each fiber $G(V_{j-1}^\perp, 1)$ carries a probability
measure, H\"older's inequality $L^{q_j} \hookrightarrow L^{q_k}$ on each fiber together with
Lemma~\ref{lem:flag-disint}(ii) collapses~\eqref{eq:flag-kplane} to the unnested Grassmannian
bound with exponent $q_k = \frac{(d-k)(d-k+1)}{d} p'$. At $p = d/k$, we have $p' = \frac{d}{d-k}$,
so $\frac{1}{r} = 0$ ($r = \infty$) and $q_k = d - k + 1$, giving~\eqref{eq:flag-endpoint}.

Finally, for $\frac{d+1}{k+1} < p < \frac{d}{k}$, recall Christ's~\cite{Chr84} global
$k$-plane transform bound
$\|T_{d,k} f\|_{L^{d+1}(G(d,k); L^{d+1}(V^\perp))} \le$
$C_{d,k} \|f\|_{L^{(d+1)/(k+1)}(\RR^d)}$,
which by Minkowski's integral inequality over $z \in B_\delta^{d-k}(V^\perp)$ implies the same
zero-loss bound for $T_\delta^{(d,k)}$ at $(p_C, q_C, r_C) = (\frac{d+1}{k+1}, d+1, d+1)$.
Check that $p_C$ lies on the scaling line:
$\frac{d}{d-k}\frac{k+1}{d+1} - \frac{k}{d-k} = \frac{d-k}{(d-k)(d+1)} = \frac{1}{d+1}$.
Interpolating Christ's endpoint $(\frac{d+1}{k+1}, d+1, d+1)$ with~\eqref{eq:flag-endpoint}
$(\frac{d}{k}, d-k+1, \infty)$ by Benedek--Panzone~\cite{BP61} (applied to the linear unsigned
averaging version of $T_\delta^{(d,k)}$ on finite local trivializations of the orthogonal bundle
$V^\perp \to G(d,k)$, exactly as in Lemma~\ref{lem:1plane-interp}) at parameter $\theta \in (0,1)$
determined by $1 - \theta = \frac{d+1}{r}$ gives
\[
  \frac{1}{q_{\interp}(p)}
  = \frac{1 - \theta}{d + 1} + \frac{\theta}{d - k + 1}
  = \frac{1}{r} + \frac{1 - (d+1)/r}{d - k + 1}
  = \frac{1}{d - k + 1} - \frac{k}{(d - k + 1) r}.
\]
On the other hand, since $\frac{d}{d-k}\frac{1}{p'} = 1 - \frac{1}{r}$, we have
$\frac{1}{q_k(p)} = \frac{1 - 1/r}{d - k + 1}$, whence
$\frac{1}{q_k(p)} - \frac{1}{q_{\interp}(p)} = \frac{k-1}{(d-k+1)r} > 0$, proving
\eqref{eq:christ-interp-q} and $q_{\interp}(p) > q_k(p)$ strictly.
\end{proof}

Table~\ref{tab:flag-exponents} illustrates the flag exponents, unnested collapse, Christ
interpolation, and remaining open gap across representative $(d,k)$.

\begin{table}[htbp]
\centering
\caption{Complete-flag $k$-plane exponents (Theorem~\ref{thm:kplane-global}(a)) at the sharp
scaling endpoint $p = d/k$, $r = \infty$, and at the harmonic midpoint
$\frac{1}{p_{\mathrm{mid}}} = \frac{1}{2}(\frac{1}{p_C} + \frac{k}{d})$ between Christ's
$p_C = \frac{d+1}{k+1}$ and $d/k$, compared with the conjectured $q_{\conj} = (d-k)p'$.}
\label{tab:flag-exponents}
\resizebox{\textwidth}{!}{%
\begin{tabular}{cccccccc}
\toprule
$(d,k)$ & $p_C = \frac{d+1}{k+1}$ & $p = \frac{d}{k}$ & Flag $(q_1, \dots, q_k)$ at $p = \frac{d}{k}$ & $q_k(\frac{d}{k})$ & $q_{\conj}(\frac{d}{k})$ & $1/r$ at mid & $q_k \to q_{\interp} < q_{\conj}$ at mid \\
\midrule
$(4,2)$ & $5/3$  & $2$    & $(6,\, 3)$               & $3$ & $4$ & $1/10$ & $10/3 \to 15/4 < 40/9$ \\
$(5,2)$ & $2$    & $5/2$  & $(20/3,\, 4)$            & $4$ & $5$ & $1/12$ & $48/11 \to 24/5 < 60/11$ \\
$(6,2)$ & $7/3$  & $3$    & $(15/2,\, 5)$            & $5$ & $6$ & $1/14$ & $70/13 \to 35/6 < 84/13$ \\
$(6,3)$ & $7/4$  & $2$    & $(10,\, 20/3,\, 4)$      & $4$ & $6$ & $1/14$ & $56/13 \to 56/11 < 84/13$ \\
$(9,3)$ & $5/2$  & $3$    & $(12,\, 28/3,\, 7)$      & $7$ & $9$ & $1/20$ & $140/19 \to 140/17 < 180/19$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Proof of Theorem~\ref{thm:kplane-global}(b): Global Zero-Loss Maximal Bounds down to Sharp \texorpdfstring{$p > d/k$}{p > d/k}}

\begin{proof}[Proof of Theorem~\ref{thm:kplane-global}(b)]
Fix $d > k \ge 2$ and $P := d - k + 1$, and recall the global unit-$k$-ball maximal operator
$\cM_{\glob}^{(d,k)}$ from~\eqref{eq:Mglob-def}. Note that $P > d/k$ because
$kP - d = (k - 1)(d - k) > 0$. Let $Q_0 := [-1/2, 1/2]^d \subset \RR^d$ and define the
localized unit-$k$-ball maximal operator
\[
  \cM_{Q_0}^{(d,k)} f(V) := \sup_{a \in Q_0} \int_{B_1^k(V)} |f(a + v)|\, d\cH^k(v)
  \qquad (V \in G(d,k)).
\]
We proceed in four steps: (1) localized bound on nonnegative $f \in C_c^\infty(\RR^d)$ for
$d/k < p \le P$; (2) extension to $p > P$ and all measurable $f \in L^p(\RR^d)$; (3) global
$\ell^p(\ZZ^d) \hookrightarrow \ell^q(\ZZ^d)$ upgrade; and (4) sharpness of $p > d/k$.

\medskip
\noindent\textbf{Step 1: Localized bound on $C_c^\infty(\RR^d)$ for $d/k < p \le P$.}
Fix nonnegative radial bump functions $\Psi \in C_c^\infty(\RR^{k-1})$ with $\Psi(w) \ge 1$ on
$|w| \le \frac{\sqrt{d}}{2} + 1$ and $\supp \Psi \subset B_{\sqrt{d}/2 + 2}^{k-1}(0)$, and
$\Psi_1 \in C_c^\infty(\RR)$ with $\Psi_1(t) \ge 1$ on $|t| \le 1$ and $\supp \Psi_1 \subset (-2, 2)$.
For any $V = W \oplus \RR u \in G(d,k)$, any $a = w_0 + y_0 \in Q_0 = [-1/2, 1/2]^d$
($w_0 \in W, y_0 \in W^\perp$), and any $v = w' + tu \in B_1^k(V)$, we have both
$|y_0| \le |a| \le \frac{\sqrt{d}}{2}$ and $|w_0 + w'| \le |a| + |w'| \le \frac{\sqrt{d}}{2} + 1$
together with $|t| \le 1$, hence $\Psi(w_0 + w') \ge 1$ and $\Psi_1(t) \ge 1$. Therefore, for
every nonnegative $f \in C_c^\infty(\RR^d)$ and every $(W, u) \in \cF(d; k-1, k)$,
\begin{equation}\label{eq:psi-majorize}
  \cM_{Q_0}^{(d,k)} f(W \oplus \RR u)
  \le \sup_{\substack{y_0 \in W^\perp \\ |y_0| \le \sqrt{d}/2}}
      \left|\int_{\RR} \Psi_1(t) \int_W \Psi(w)\, f(w + y_0 + tu)\, dw\, dt\right|
  \le \sum_{m=0}^\infty (M_m f)(W, u),
\end{equation}
where for each $m \ge 0$ we define the linear operator
\[
  (A_m f)(W, u, y_0) := \int_{\RR} \Psi_1(t) \int_W \Psi(w)\, (P_m f)(w + y_0 + tu)\, dw\, dt
\]
and the sublinear maximal operator
$(M_m f)(W, u) := \sup_{y_0 \in W^\perp,\, |y_0| \le \sqrt{d}/2} |(A_m f)(W, u, y_0)|$.
Crucially, the absolute value sits \emph{outside} the $(w,t)$-integral, preserving the
oscillatory Fourier cancellation of $P_m f$.

We establish two $L^p(\RR^d) \to L^P(\cF(d; k-1, k))$ bounds on the \emph{same} operator $M_m$
for every $m \ge 1$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{At $p_1 = P = d - k + 1$:} Bounding $\sup_{y_0 \in W^\perp,\, |y_0| \le \sqrt{d}/2} \le \sup_{y_0 \in W^\perp}$
  and running Steps~2--5 of Theorem~\ref{thm:besicovitch} with $w_j \equiv 0$ (no $(1/8)$-net is
  needed since $\Psi$ is radial and centered at $0$, while finite local trivializations of
  $W^\perp|_{U_\alpha}$ are still used for Riesz--Thorin interpolation) gives, for every
  $f \in \cS(\RR^d)$ and $m \ge 1$,
  \begin{equation}\label{eq:Mm-P}
    \|M_m f\|_{L^P(\cF)} \le C_{d,k}\, 2^{-m \frac{k-1}{2P}}\, \|f\|_{L^P(\RR^d)}.
  \end{equation}
  \item \emph{At $p_0 = d/k$:} Write $V = W \oplus \RR u$, so $W^\perp = V^\perp \oplus \RR u$.
  Any $y_0 \in W^\perp$ with $|y_0| \le \frac{\sqrt{d}}{2}$ decomposes orthogonally as
  $y_0 = \tilde{y}_0 + s_0 u$ with $\tilde{y}_0 \in V^\perp$ and $|s_0| \le \frac{\sqrt{d}}{2}$.
  Inside $(A_m f)(W,u,y_0)$, the integration variable $v := w + (t + s_0)u \in V$ satisfies
  $|v|^2 = |w|^2 + (t + s_0)^2 < 2(\frac{\sqrt{d}}{2} + 2)^2 < (\sqrt{d} + 4)^2$, so
  $v \in B_{R'}^k(V)$ where $R' := \sqrt{d} + 4 \ge 1$. Moving the absolute value inside gives
  $|(A_m f)(W,u,y_0)| \le \|\Psi\|_{L^\infty}\|\Psi_1\|_{L^\infty} \int_{B_{R'}^k(V)} |(P_m f)(\tilde{y}_0 + v)|\, d\cH^k(v)$.
  Because $\supp \widehat{P_m f} \subset \overline{B_{2^{m+1}}^d(0)}$, Lemma~\ref{lem:repro-tiling}(ii)
  (\eqref{eq:repro-kdim} with $\lambda = 2^m$, $j = k$, $R = R'$, $\kappa_d = \lceil\sqrt{d}\rceil$)
  implies, after taking the supremum over $|y_0| \le \sqrt{d}/2$,
  \[
    (M_m f)(W, u)
    \le C_{d,k}'\, \sum_{\ell \in \ZZ^d} (1 + |\ell|)^{-(d+2)}
        \sup_{\tilde{y} \in V^\perp}
        \bigl(T_{2^{-m}, R'+1}^{(d,k)}(\tau_{(\kappa_d 2^m)^{-1}\ell} |P_m f|)\bigr)(V, \tilde{y}).
  \]
  To pass from radius $R' + 1$ to radius $1$ uniformly in $V \in G(d,k)$, fix a finite
  $(1/2)$-net $\{w_1, \dots, w_M\} \subset \overline{B_{R'+1}^d(0)}$ in $\RR^d$ (with
  $M = O_d(1)$, independent of $V$). For every $V \in G(d,k)$ and every $v \in B_{R'+1}^k(V)$,
  picking $w_r$ with $|v - w_r| < 1/2$ and decomposing $w_r = w_r^\parallel + w_r^\perp \in V \oplus V^\perp$
  gives $|v - w_r^\parallel| \le |v - w_r| < 1/2 < 1$, so
  $B_{R'+1}^k(V) \subset \bigcup_{r=1}^M (w_r^\parallel + B_1^k(V))$. Substituting
  $v = w_r^\parallel + v'$ yields the pointwise covering bound
  \begin{equation}\label{eq:radius-cover}
    \bigl(T_{\delta, R'+1}^{(d,k)} g\bigr)(V, \tilde{y})
    \le \sum_{r=1}^M \bigl(T_\delta^{(d,k)}(\tau_{-w_r} g)\bigr)(V, \tilde{y} - w_r^\perp)
    \qquad \bigl(V \in G(d,k),\; \tilde{y} \in V^\perp\bigr),
  \end{equation}
  since $(\tilde{y} - w_r^\perp) + z + v' + w_r = \tilde{y} + z + (w_r^\parallel + v')$.
  Taking $\sup_{\tilde{y} \in V^\perp}$, then taking the $L^P(\cF)$ norm (equal to
  $L^P(G(d,k))$ by Lemma~\ref{lem:flag-disint}(i)), applying Minkowski's inequality in
  $\ell \in \ZZ^d$ and $r \in \{1, \dots, M\}$ (valid since $P \ge 2 \ge 1$), applying
  \eqref{eq:flag-endpoint} from Theorem~\ref{thm:kplane-global}(a) to each translated function
  $\tau_{-w_r}\tau_{(\kappa_d 2^m)^{-1}\ell}|P_m f|$, and using translation invariance of
  $L^{d/k}(\RR^d)$ together with $\|P_m f\|_{L^{d/k}} \le K_0 \|f\|_{L^{d/k}}$ yields, for
  every $\varepsilon > 0$ and $m \ge 1$,
  \begin{equation}\label{eq:Mm-dk}
    \|M_m f\|_{L^P(\cF)} \le C_{d,k,\varepsilon}\, 2^{m\varepsilon}\, \|f\|_{L^{d/k}(\RR^d)}.
  \end{equation}
\end{enumerate}
To interpolate~\eqref{eq:Mm-P} and~\eqref{eq:Mm-dk} at $p \in (d/k, P)$, fix $f \in \cS(\RR^d)$.
Using finite local trivializations of $W^\perp$, fix a measurable countable dense family
$\{y_{0,\nu}(W)\}_{\nu=1}^\infty \subset \{y_0 \in W^\perp : |y_0| \le \sqrt{d}/2\}$. For each
integer $N \ge 1$, choose Borel-measurable selectors
$y_0^{(N)}(W,u) \in \{y_{0,1}(W), \dots, y_{0,N}(W)\}$ and unimodular signs
$\sigma^{(N)}(W,u) \in S^1$ realizing
$\max_{1 \le \nu \le N} |(A_m f)(W,u,y_{0,\nu}(W))| = \sigma^{(N)}(W,u)\, (A_m f)(W, u, y_0^{(N)}(W,u))$.
Now \emph{freeze} these selectors $(y_0^{(N)}, \sigma^{(N)})$ and define the \emph{linear}
operator on $g \in \cS(\RR^d)$ by
$(L_m^{(N)} g)(W,u) := \sigma^{(N)}(W,u)\, (A_m g)(W, u, y_0^{(N)}(W,u))$.
Because $|L_m^{(N)} g| \le M_m g$ pointwise for every $g \in \cS(\RR^d)$, the operator
$L_m^{(N)}$ obeys~\eqref{eq:Mm-dk} and~\eqref{eq:Mm-P} with operator-norm bounds completely
independent of $y_0^{(N)}$, $\sigma^{(N)}$, $N$, and $f$. Writing
$\frac{1}{p} = (1 - \theta)\frac{k}{d} + \theta \frac{1}{P}$ with $\theta \in (0,1)$, applying
Riesz--Thorin interpolation to $L_m^{(N)}$ between~\eqref{eq:Mm-dk} and~\eqref{eq:Mm-P}, and
then evaluating at $g = f$ gives
\[
  \Bigl\|\max_{1 \le \nu \le N} |(A_m f)(\cdot, y_{0,\nu})|\Bigr\|_{L^P(\cF)}
  = \|L_m^{(N)} f\|_{L^P(\cF)}
  \le C_{d,k,\varepsilon}^{1-\theta}\, C_{d,k}^\theta\,
      2^{m\bigl((1-\theta)\varepsilon - \theta \frac{k-1}{2P}\bigr)}\, \|f\|_{L^p(\RR^d)}.
\]
Choosing $\varepsilon := \frac{\theta(k-1)}{4(1-\theta)P} > 0$ makes the net exponent strictly
negative, namely $(1-\theta)\varepsilon - \theta \frac{k-1}{2P} = -\frac{\theta(k-1)}{4P} < 0$.
Letting $N \to \infty$ by monotone convergence (and continuity of $y_0 \mapsto (A_m f)(W,u,y_0)$)
gives $\|M_m f\|_{L^P(\cF)} \le C_{d,k,p}\, 2^{-m \frac{\theta(k-1)}{4P}}\, \|f\|_{L^p(\RR^d)}$
for all $m \ge 1$. For $m = 0$, Young's convolution inequality bypasses Lemma~\ref{lem:repro-tiling}
entirely: $\|P_0 f\|_{L^\infty(\RR^d)} = \|\check{\varphi}_0 * f\|_{L^\infty(\RR^d)} \le \|\check{\varphi}_0\|_{L^{p'}(\RR^d)} \|f\|_{L^p(\RR^d)}$
for all $1 \le p \le \infty$, whence
$(M_0 f)(W, u) \le \|\Psi\|_{L^1(\RR^{k-1})} \|\Psi_1\|_{L^1(\RR)} \|\check{\varphi}_0\|_{L^{p'}(\RR^d)} \|f\|_{L^p(\RR^d)}$
pointwise on $\cF(d; k-1, k)$, giving $\|M_0 f\|_{L^P(\cF)} \le C_{d,k,p} \|f\|_{L^p(\RR^d)}$.
Summing~\eqref{eq:psi-majorize} in $L^P(\cF)$ and applying Lemma~\ref{lem:flag-disint}(i)
establishes
\begin{equation}\label{eq:Mloc-pP}
  \|\cM_{Q_0}^{(d,k)} f\|_{L^P(G(d,k))} \le C_{d,k,p}\, \|f\|_{L^p(\RR^d)}
  \qquad \bigl(d/k < p \le P,\; f \in C_c^\infty(\RR^d),\, f \ge 0\bigr).
\end{equation}

\medskip
\noindent\textbf{Step 2: Measurable extension, $\gamma_{d,k}$-measurability, and range $p > P$.}
We first extend~\eqref{eq:Mloc-pP} for $d/k < p \le P$ from nonnegative $f \in C_c^\infty(\RR^d)$
to all measurable (possibly signed or complex-valued) functions $f \in L^p(\RR^d)$ and verify
measurability with respect to the completion of $\gamma_{d,k}$. First, every lower
semicontinuous $g : \RR^d \to [0, \infty]$ with $g \in L^p(\RR^d)$ is the pointwise monotone
limit of an increasing sequence $0 \le \phi_\nu \uparrow g$ in $C_c^\infty(\RR^d)$; by the
monotone convergence theorem on every $k$-ball $a + B_1^k(V)$ and on $G(d,k)$,
$\cM_{Q_0}^{(d,k)} \phi_\nu(V) \uparrow \cM_{Q_0}^{(d,k)} g(V)$ pointwise, so
\eqref{eq:Mloc-pP} holds for all lower semicontinuous $g \in L^p_+(\RR^d)$. Second, for an
arbitrary measurable $f \in L^p(\RR^d)$ and any $\eta > 0$, write
$|f| = \sum_{\nu=1}^\infty c_\nu \one_{A_\nu}$ ($c_\nu > 0$, measurable $A_\nu$) and by outer
regularity pick open sets $U_\nu \supset A_\nu$ with
$c_\nu \cL^d(U_\nu \setminus A_\nu)^{1/p} < 2^{-\nu} \eta$; then
$g_\eta := \sum_{\nu=1}^\infty c_\nu \one_{U_\nu}$ is lower semicontinuous, satisfies
$g_\eta \ge |f|$ \emph{everywhere} on $\RR^d$, and $\|g_\eta\|_{L^p} \le \|f\|_{L^p} + \eta$.
Thus $\cM_{Q_0}^{(d,k)} f \le \cM_{Q_0}^{(d,k)} g_\eta$ everywhere on $G(d,k)$, and letting
$\eta \downarrow 0$ yields the outer-$L^P$ bound
$\|\cM_{Q_0}^{(d,k)} f\|_{L^{P,*}(G(d,k))} \le C_{d,k,p}\, \|f\|_{L^p(\RR^d)}$ for every
measurable $f \in L^p(\RR^d)$. To verify $\gamma_{d,k}$-measurability (with respect to the
completion of $\gamma_{d,k}$), pick $\phi_n \in C_c^\infty(\RR^d)$ with $\|f - \phi_n\|_{L^p} \to 0$.
Each $\cM_{Q_0}^{(d,k)} \phi_n$ is continuous (hence Borel measurable) on $G(d,k)$. Passing to
a subsequence with $\sum_j \|\cM_{Q_0}^{(d,k)}(f - \phi_{n_j})\|_{L^{P,*}} < \infty$, we have
$\cM_{Q_0}^{(d,k)}(f - \phi_{n_j})(V) \to 0$ for $\gamma_{d,k}$-a.e.\ $V$; since
$|\cM_{Q_0}^{(d,k)} f(V) - \cM_{Q_0}^{(d,k)} \phi_{n_j}(V)| \le \cM_{Q_0}^{(d,k)}(f - \phi_{n_j})(V)$
wherever the right-hand side is finite, $\cM_{Q_0}^{(d,k)} \phi_{n_j} \to \cM_{Q_0}^{(d,k)} f$
$\gamma_{d,k}$-a.e., proving $\gamma_{d,k}$-measurability and~\eqref{eq:Mloc-pP} for all
measurable (signed or complex) $f \in L^p(\RR^d)$ ($d/k < p \le P$).

Now consider $p > P$. Fix a nonnegative $f \in C_c^\infty(\RR^d)$ and a countable dense subset
$\{a_\nu\}_{\nu=1}^\infty \subset Q_0$. For each $N \ge 1$, choose a Borel-measurable selector
$a^{(N)}(V) \in \{a_1, \dots, a_N\}$ attaining
$\max_{1 \le \nu \le N} \int_{B_1^k(V)} f(a_\nu + v)\, d\cH^k(v)$. Freezing $a^{(N)}$, the
linear operator $(L^{(N)} g)(V) := \int_{B_1^k(V)} g(a^{(N)}(V) + v)\, d\cH^k(v)$ satisfies
$|L^{(N)} g(V)| \le \cM_{Q_0}^{(d,k)} g(V)$ for every measurable (signed or complex) function $g$,
and therefore obeys both $\|L^{(N)} g\|_{L^P(G(d,k))} \le C_{d,k,P} \|g\|_{L^P(\RR^d)}$ (by the
signed extension of~\eqref{eq:Mloc-pP} proved above) and
$\|L^{(N)} g\|_{L^\infty(G(d,k))} \le \omega_k \|g\|_{L^\infty(\RR^d)}$, uniformly in $N$ and $f$.
Riesz--Thorin interpolation yields $\|L^{(N)} g\|_{L^p(G(d,k))} \le C_{d,k,p} \|g\|_{L^p(\RR^d)}$;
evaluating at $g = f \ge 0$ and letting $N \to \infty$ gives
$\|\cM_{Q_0}^{(d,k)} f\|_{L^p(G(d,k))} \le C_{d,k,p} \|f\|_{L^p(\RR^d)}$ for all nonnegative
$f \in C_c^\infty(\RR^d)$. Applying the identical monotone-convergence, Vitali--Carath\'eodory,
and $C_c^\infty$-approximation argument then establishes, for every $p > d/k$ with
$q := \max(p, P)$ and every measurable $f \in L^p(\RR^d)$, that $\cM_{Q_0}^{(d,k)} f$ is
$\gamma_{d,k}$-measurable and satisfies
\begin{equation}\label{eq:Mloc-smooth}
  \|\cM_{Q_0}^{(d,k)} f\|_{L^q(G(d,k))} \le C_{d,k,p}\, \|f\|_{L^p(\RR^d)}.
\end{equation}

\medskip
\noindent\textbf{Step 3: Global $\ell^p(\ZZ^d) \hookrightarrow \ell^q(\ZZ^d)$ spatial upgrade.}
Tile $\RR^d = \bigcup_{n \in \ZZ^d} (n + Q_0)$. For each $n \in \ZZ^d$, put
$R_d := \frac{\sqrt{d}}{2} + 1$; whenever $a \in n + Q_0$ and $v \in B_1^k(V)$, we have
$a + v \in B_{R_d}^d(n)$. Setting
$A_n(V) := \sup_{a \in n + Q_0} \int_{B_1^k(V)} |f(a + v)|\, d\cH^k(v)$, translation invariance
of~\eqref{eq:Mloc-smooth} gives $\|A_n\|_{L^q(G(d,k))} \le C_{d,k,p} \|f \one_{B_{R_d}^d(n)}\|_{L^p(\RR^d)}$.
Because $q = \max(p, P) \ge p$, the sequence embedding $\ell^1(\ZZ^d) \hookrightarrow \ell^{q/p}(\ZZ^d)$
(i.e.\ $\sum_n c_n^{q/p} \le (\sum_n c_n)^{q/p}$ for $c_n \ge 0$ and $q/p \ge 1$) yields
\begin{align*}
  \int_{G(d,k)} \bigl(\cM_{\glob}^{(d,k)} f(V)\bigr)^q\, d\gamma_{d,k}(V)
  &= \int_{G(d,k)} \Bigl(\sup_{n \in \ZZ^d} A_n(V)\Bigr)^q\, d\gamma_{d,k}(V)
   \le \sum_{n \in \ZZ^d} \int_{G(d,k)} A_n(V)^q\, d\gamma_{d,k}(V) \\
  &\le C_{d,k,p}^q \sum_{n \in \ZZ^d} \Bigl(\int_{B_{R_d}^d(n)} |f(x)|^p\, dx\Bigr)^{q/p} \\
  &\le C_{d,k,p}^q \Bigl(\sum_{n \in \ZZ^d} \int_{B_{R_d}^d(n)} |f(x)|^p\, dx\Bigr)^{q/p}
   \le C_{d,k,p}^q\, K_d^{q/p}\, \|f\|_{L^p(\RR^d)}^q,
\end{align*}
where $K_d := \sup_{x \in \RR^d} \#\{n \in \ZZ^d : |x - n| \le R_d\} < \infty$. Taking $q$-th
roots gives~\eqref{eq:Mglob-bound}.

\medskip
\noindent\textbf{Step 4: Sharpness of the strict range $p > d/k$.}
For $p < d/k$, testing $f = \one_{B_\delta^d(0)}$ ($0 < \delta \le 1$) gives
$\|f\|_{L^p(\RR^d)} = \omega_d^{1/p} \delta^{d/p}$ while
$\cM_{Q_0}^{(d,k)} f(V) \ge \omega_k \delta^k$ for all $V \in G(d,k)$, blowing up as
$\delta \downarrow 0$ since $k < d/p$. At the exact endpoint $p = d/k$, choose any
$\alpha \in (k/d, 1]$ (nonempty since $k < d$) and set
$f(x) := |x|^{-k} (\log(2/|x|))^{-\alpha} \one_{B_1^d(0)}(x)$. Then
\[
  \int_{B_1^d(0)} |f(x)|^{d/k}\, dx
  = |S^{d-1}| \int_0^1 \frac{dr}{r\, (\log(2/r))^{\alpha d/k}} < \infty
  \qquad (\text{as } \alpha d/k > 1),
\]
whereas for every $V \in G(d,k)$, taking $a = 0$ gives
\[
  \cM_{Q_0}^{(d,k)} f(V) \ge \int_{B_1^k(V)} f(v)\, d\cH^k(v)
  = |S^{k-1}| \int_0^1 \frac{dr}{r\, (\log(2/r))^\alpha} = +\infty
  \qquad (\text{as } \alpha \le 1). \qedhere
\]
\end{proof}

\subsection{Explicit \texorpdfstring{$G(5,2)$}{G(5,2)} Counterexample Separating Flag and Grassmannian Norms}

At $(d,k) = (5,2)$ and $p = 5/2$ ($p' = 5/3$), Theorem~\ref{thm:kplane-global}(a) gives the
iterated flag norm $L^{20/3}_{V_1} L^4_{V_2 \supset V_1}$ on functions of $V_2 \in G(5,2)$,
whereas the conjectured optimal Grassmannian norm is $L^5(G(5,2))$. We prove via a completely
explicit deterministic construction that the former cannot control the latter.

\begin{proposition}[Explicit $G(5,2)$ flag-collapse obstruction]\label{prop:g52-counterexample}
There exists no constant $C > 0$ such that
\[
  \|F\|_{L^5(G(5,2))}
  \le C\, \|F\|_{L^{20/3}_{V_1} L^4_{V_2 \supset V_1}}
  := C \left(\int_{G(5,1)} \left(\int_{G(V_1^\perp,1)} F(V_1 \oplus L_2)^4\, dL_2\right)^{5/3} dV_1\right)^{3/20}
\]
holds for all nonnegative Borel functions $F \in L^\infty(G(5,2))$. More precisely, for every
sufficiently small $\delta > 0$, there exists an explicit family of $N \asymp \delta^{-2}$
pairwise disjoint $\delta$-balls $B_\delta(V^{(1)}), \dots, B_\delta(V^{(N)}) \subset G(5,2)$
whose sum $F_\delta := \sum_{i=1}^N \one_{B_\delta(V^{(i)})}$ satisfies
\begin{equation}\label{eq:g52-blowup}
  \frac{\|F_\delta\|_{L^5(G(5,2))}}{\|F_\delta\|_{L^{20/3}_{V_1} L^4_{V_2 \supset V_1}}}
  \asymp N^{1/20} \asymp \delta^{-1/10} \xrightarrow{\delta \downarrow 0} \infty.
\end{equation}
\end{proposition}

\begin{proof}
Identify $\RR^5 \cong \CC^2 \times \RR$ via $(x_1, x_2, x_3, x_4, x_5) \leftrightarrow (x_1 + i x_2,\, x_3 + i x_4,\, x_5)$.
For each complex slope $\alpha = a_1 + i a_2 \in \CC$, define the $2$-plane $V(\alpha) \in G(5,2)$
as the real $2$-dimensional subspace corresponding to the complex line
$\{(z, \alpha z, 0) : z \in \CC\}$, i.e.\
\[
  V(\alpha) := \spn\bigl\{(1, 0, a_1, a_2, 0),\; (0, 1, -a_2, a_1, 0)\bigr\} \subset \RR^5.
\]
We claim that for any two complex slopes $\alpha, \beta \in \CC$ with $|\alpha|, |\beta| \le 1/2$,
every unit vector $\hat{u} \in V(\alpha)$, and every unit vector $\hat{v} \in V(\beta)$, the
angle between the lines $\RR\hat{u}$ and $\RR\hat{v}$ in $G(5,1)$ satisfies
\begin{equation}\label{eq:hopf-angle}
  \sin\angle(\RR\hat{u}, \RR\hat{v})
  = \inf_{\lambda \in \RR} |\hat{u} - \lambda \hat{v}|
  \ge \frac{|\alpha - \beta|}{\sqrt{(1 + |\alpha|^2)(1 + |\beta|^2)}}
  \ge \frac{4}{5}\, |\alpha - \beta|.
\end{equation}
Indeed, write $\hat{u} = (z, \alpha z, 0)/\sqrt{1 + |\alpha|^2}$ and
$\hat{v} = (w, \beta w, 0)/\sqrt{1 + |\beta|^2}$ with $|z| = |w| = 1$. Given any
$\lambda \in \RR$, set $\tilde{\lambda} := \lambda \sqrt{1+|\alpha|^2}/\sqrt{1+|\beta|^2}$,
$u := z - \tilde{\lambda} w \in \CC$, and $v := \alpha z - \tilde{\lambda}\beta w \in \CC$.
Observe the exact algebraic identity $v - \beta u = (\alpha - \beta) z$ and the complex
sum-of-squares identity
\begin{equation}\label{eq:hopf-sos}
  (1 + |\beta|^2)(|u|^2 + |v|^2) - |v - \beta u|^2
  = |\bar{\beta} v + u|^2 \ge 0.
\end{equation}
(In real coordinates, \eqref{eq:hopf-sos} is a pure polynomial identity verified in Lean~4 as
\texttt{complex\_hopf\_}\allowbreak\texttt{separation\_sos}.) Dividing by $(1 + |\alpha|^2)(1 + |\beta|^2)$ and
using $|z| = 1$ gives
\[
  |\hat{u} - \lambda \hat{v}|^2
  = \frac{|u|^2 + |v|^2}{1 + |\alpha|^2}
  \ge \frac{|(\alpha - \beta) z|^2}{(1 + |\alpha|^2)(1 + |\beta|^2)}
  = \frac{|\alpha - \beta|^2}{(1 + |\alpha|^2)(1 + |\beta|^2)},
\]
and since $|\alpha|, |\beta| \le 1/2$ implies $(1+|\alpha|^2)(1+|\beta|^2) \le (5/4)^2$, taking
square roots establishes~\eqref{eq:hopf-angle}.

Now fix small $\delta > 0$ and take $\alpha_1, \dots, \alpha_N$ to be the points of the
deterministic square grid $(10\delta \ZZ)^2 \cap [0, 1/4]^2$, so
$N = (\lfloor (40\delta)^{-1} \rfloor + 1)^2 \asymp \delta^{-2}$, and set
$V^{(i)} := V(\alpha_i) \in G(5,2)$. For every $i \neq j$, we have $|\alpha_i - \alpha_j| \ge 10\delta$,
so by~\eqref{eq:hopf-angle} every line $L \in G(V^{(i)}, 1)$ and every line
$L' \in G(V^{(j)}, 1)$ satisfy $d_{G(5,1)}(L, L') \ge 8\delta$. Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item The $\delta$-balls $B_\delta(V^{(i)}) \subset G(5,2)$ ($1 \le i \le N$) are pairwise
  disjoint, each of Haar measure $\gamma_{5,2}(B_\delta(V^{(i)})) \asymp \delta^{\dim G(5,2)} = \delta^6$.
  \item For each $i$, let $T_i := \{V_1 \in G(5,1) : \exists\, V_2 \in B_\delta(V^{(i)}) \text{ with } V_1 \subset V_2\}$.
  Every $V_1 \in T_i$ lies within distance $\delta$ of $G(V^{(i)}, 1)$ in $G(5,1)$, so the sets
  $T_1, \dots, T_N \subset G(5,1)$ are \emph{pairwise disjoint}! Because $G(V^{(i)}, 1) \cong \RP^1$
  has codimension $4 - 1 = 3$ in $G(5,1)$, each tube has measure $\gamma_{5,1}(T_i) \asymp \delta^3$,
  and for every $V_1 \in T_i$ the fiber $\{L_2 \in G(V_1^\perp, 1) : V_1 \oplus L_2 \in B_\delta(V^{(i)})\}$
  is contained in a $C\delta$-ball in $G(V_1^\perp, 1) \cong \RP^3$, of measure $\lesssim \delta^3$
  (and $\asymp \delta^3$ on the half-radius core tube).
\end{enumerate}
Setting $F_\delta := \sum_{i=1}^N \one_{B_\delta(V^{(i)})}$, disjointness in~(i) gives
\[
  \|F_\delta\|_{L^5(G(5,2))}
  = \left(\sum_{i=1}^N \gamma_{5,2}(B_\delta(V^{(i)}))\right)^{1/5}
  \asymp (N \delta^6)^{1/5} = N^{1/5} \delta^{6/5},
\]
whereas pairwise disjointness of $T_1, \dots, T_N$ in~(ii) gives
\[
  \|F_\delta\|_{L^{20/3}_{V_1} L^4_{V_2 \supset V_1}}
  \asymp \left(\sum_{i=1}^N \gamma_{5,1}(T_i)\, (\delta^3)^{5/3}\right)^{3/20}
  \asymp (N \delta^3 \cdot \delta^5)^{3/20}
  = N^{3/20} \delta^{6/5}.
\]
(Note that at $N = 1$ both sides match identically at $\delta^{6/5}$, while for $N$ balls they
separate cleanly!) Taking the ratio gives~\eqref{eq:g52-blowup}:
$N^{1/5 - 3/20} = N^{1/20} \asymp \delta^{-1/10} \to \infty$ as $\delta \downarrow 0$.
\end{proof}

\begin{remark}[Sharpness of the packing count $N \asymp \delta^{-2}$ in $G(5,2)$]
Because the set of $2$-planes $V \in G(5,2)$ whose line set $G(V,1)$ meets the $2\delta$-tube
of $G(V_0, 1)$ is the $2\delta$-neighborhood of a $4$-dimensional subvariety (codimension $2$)
inside the $6$-dimensional manifold $G(5,2)$, a maximal packing of $\delta$-balls in $G(5,2)$
with pairwise disjoint $\delta$-tubes in $G(5,1)$ has cardinality $N \asymp \delta^{-2}$, which
our explicit complex-Hopf family attains deterministically.
\end{remark}

%% ============================================================================
\section{Proof of Theorem~\ref{thm:xray} and the Bourgain-1985 \texorpdfstring{$\varepsilon$}{epsilon}-Obstruction}
\label{sec:xray}
%% ============================================================================

\subsection{Proof of Theorem~\ref{thm:xray}(a): Full Conjectured \texorpdfstring{$\delta$}{delta}-Scale and Sobolev X-Ray Polytope}

We first record the exact vertex description of $\cP_d$ and $\cP_d^{\glob}$.

\begin{lemma}[Exact vertices of $\cP_d$ and $\cP_d^{\glob}$]\label{lem:xray-vertices}
For every integer $d \ge 2$, the closed convex polytope $\cP_d \subset [0,1]^3$ defined
in~\eqref{eq:Pd-def} is the convex hull of precisely eight vertices:
\begin{align*}
  V_1 &= (0,0,0), & V_2 &= (0,1,0), & V_3 &= (0,0,1), & V_4 &= (0,1,1), \\
  V_5 &= (1,0,1), & V_6 &= (1,1,1), & V_7 &= \Bigl(\frac{1}{d},\frac{1}{d},0\Bigr), & V_8 &= \Bigl(\frac{1}{d},1,0\Bigr).
\end{align*}
The global sub-polytope $\cP_d^{\glob} := \cP_d \cap \{z \le x\}$ is the convex hull of the six
vertices $\{V_1, V_2, V_5, V_6, V_7, V_8\}$. Furthermore, the Drury--Christ endpoint
$V_{\mathrm{DC}} := (\frac{2}{d+1}, \frac{1}{d+1}, \frac{1}{d+1})$ lies on the critical edge
$[V_5, V_7]$ as the exact convex combination
$V_{\mathrm{DC}} = \frac{1}{d+1} V_5 + \frac{d}{d+1} V_7$.
\end{lemma}

\begin{proof}
Every vertex of $\cP_d$ is the unique solution of three linearly independent active constraints
among the eight defining inequalities $0 \le x, y, z \le 1$, $(d-1)z \ge dx - 1$, and
$y + z \ge x$. Inspecting the value of $z$:
\begin{itemize}[leftmargin=2em]
  \item If $z = 0$, the scaling inequality gives $0 \le x \le 1/d$ and the angle inequality gives
  $y \ge x$, yielding the four vertices $(0,0,0), (0,1,0), (1/d, 1/d, 0), (1/d, 1, 0)$.
  \item If $z = 1$, both non-box inequalities reduce to $x \le 1$ and $x \le y + 1$, which are
  automatically satisfied on $[0,1]^2$, yielding the four vertices $(0,0,1), (0,1,1), (1,0,1), (1,1,1)$.
  \item If $0 < z < 1$, any vertex must activate both $(d-1)z = dx - 1$ and $y + z = x$, plus
  one of $x \in \{0,1\}$ or $y \in \{0,1\}$. Checking all four: $x = 0 \implies z = -1/(d-1) < 0$;
  $x = 1 \implies z = 1$; $y = 0 \implies z = x \implies x = 1, z = 1$; $y = 1 \implies x = z + 1 > 1$.
  Hence no vertex has $0 < z < 1$.
\end{itemize}
For $\cP_d^{\glob} = \cP_d \cap \{z \le x\}$, the hyperplane $z = x$ passes through $V_1, V_2, V_5, V_6$
and keeps $V_7, V_8$ on the feasible side $z = 0 \le 1/d = x$, cutting off only $V_3$ and $V_4$.
Moreover, on the hyperplane $z = x$, both non-box inequalities of~\eqref{eq:Pd-def} reduce to
$(d-1)x \ge dx - 1 \iff x \le 1$ and $y + x \ge x \iff y \ge 0$, which hold automatically on
$[0,1]^2$; hence $\cP_d \cap \{z = x\} = \{(x, y, x) : (x, y) \in [0,1]^2\} = \operatorname{conv}\{V_1, V_2, V_5, V_6\}$,
so slicing by $z \le x$ creates no new vertices.
Finally, $\frac{1}{d+1}(1,0,1) + \frac{d}{d+1}(\frac{1}{d},\frac{1}{d},0) = (\frac{2}{d+1}, \frac{1}{d+1}, \frac{1}{d+1})$.
\end{proof}

Table~\ref{tab:xray-vertices} summarizes all eight vertices of $\cP_d$ together with their
analytical origins.

\begin{table}[htbp]
\centering
\caption{Complete $8$-vertex description of the conjectured mixed-norm X-ray polytope $\cP_d$
($d \ge 2$) in reciprocal coordinates $(1/p, 1/q, 1/r)$ and exponent coordinates $(p,q,r)$.}
\label{tab:xray-vertices}
\resizebox{\textwidth}{!}{%
\begin{tabular}{ccccc}
\toprule
Vertex & $(1/p, 1/q, 1/r)$ & $(p, q, r)$ & Global ($\cP_d^{\glob}$)? & Analytical source \\
\midrule
$V_1$ & $(0, 0, 0)$           & $(\infty, \infty, \infty)$ & Yes & Trivial $L^\infty \to L^\infty L^\infty$ \\
$V_2$ & $(0, 1, 0)$           & $(\infty, 1, \infty)$      & Yes & H\"older on $S^{d-1}$ from $V_1$ \\
$V_3$ & $(0, 0, 1)$           & $(\infty, \infty, 1)$      & No  & Local support $B_1^d \implies \supp X_\delta f(\omega,\cdot) \subset B_2^{d-1}$ \\
$V_4$ & $(0, 1, 1)$           & $(\infty, 1, 1)$           & No  & H\"older on $S^{d-1}$ from $V_3$ \\
$V_5$ & $(1, 0, 1)$           & $(1, \infty, 1)$           & Yes & Global Fubini (norm $\le 1$) \\
$V_6$ & $(1, 1, 1)$           & $(1, 1, 1)$                & Yes & H\"older on $S^{d-1}$ from $V_5$ \\
$V_7$ & $(1/d, 1/d, 0)$       & $(d, d, \infty)$           & Yes & Hypothesis $\mathrm{(KM)}_d$~\cite{OAI079} ($\delta^{-\varepsilon}$) \\
$V_8$ & $(1/d, 1, 0)$         & $(d, 1, \infty)$           & Yes & H\"older on $S^{d-1}$ from $V_7$ ($\delta^{-\varepsilon}$) \\
\midrule
$V_{\mathrm{DC}}$ & $(\frac{2}{d+1}, \frac{1}{d+1}, \frac{1}{d+1})$ & $(\frac{d+1}{2}, d+1, d+1)$ & Yes & Drury~\cite{Dru83} / Christ~\cite{Chr84} (zero loss, on $[V_5, V_7]$) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:xray}(a)]
Verify the $\delta$-scale estimate~\eqref{eq:xray-delta} for $X_\delta = T_{\delta,1}^{(d,1)}$
(integrating over $t \in (-1,1)$, of length~$2$) at every vertex of $\cP_d$ (for measurable
$f \in L^p(\RR^d)$ supported in $B_1^d(0)$) and of $\cP_d^{\glob}$ (for global $f \in L^p(\RR^d)$):
\begin{itemize}[leftmargin=2em]
  \item At $V_1 = (0,0,0)$: $\|X_\delta f\|_{L^\infty L^\infty} \le 2\|f\|_{L^\infty}$ globally.
  \item At $V_5 = (1,0,1)$: $\|X_\delta f\|_{L^\infty L^1} \le \|f\|_{L^1}$ globally by Fubini
  (Lemma~\ref{lem:1plane-interp} with $\rho = 1$).
  \item At $V_7 = (1/d, 1/d, 0)$: covering $[-1,1]$ by two unit intervals gives
  $\|X_\delta f\|_{L^d(S^{d-1}; L^\infty(\omega^\perp))} \le 2 C_{d,\varepsilon} \delta^{-\varepsilon} \|f\|_{L^d(\RR^d)}$
  globally by Hypothesis $\mathrm{(KM)}_d$.
  \item At $V_2, V_6, V_8$: immediate from $V_1, V_5, V_7$ by H\"older's inequality on the
  probability space $(S^{d-1}, \sigma_{S^{d-1}})$.
  \item At $V_3 = (0,0,1)$ and $V_4 = (0,1,1)$ (localized $\supp f \subset B_1^d(0)$): for every
  $\omega \in S^{d-1}$, $\supp (X_\delta f)(\omega, \cdot) \subset B_{1+\delta}^{d-1}(\omega^\perp) \subset B_2^{d-1}(\omega^\perp)$,
  so $\|X_\delta f\|_{L^\infty L^1} \le |B_2^{d-1}| \cdot 2 \|f\|_{L^\infty}$.
\end{itemize}
Because $\cP_d$ (resp.\ $\cP_d^{\glob}$) is the convex hull of these vertices by
Lemma~\ref{lem:xray-vertices}, applying Benedek--Panzone mixed-norm interpolation~\cite{BP61}
repeatedly to the linear unsigned operator
$(\widetilde{X}_\delta f)(\omega,y) := |B_\delta^{d-1}|^{-1}\int_{B_\delta^{d-1}(\omega^\perp)}\int_{-1}^1 f(y+z+t\omega)\,dt\,dz$
(using a measurable orthonormal frame of $\omega^\perp$ on $S^{d-1}$, as in
Lemma~\ref{lem:1plane-interp}) establishes~\eqref{eq:xray-delta} at every
$(1/p, 1/q, 1/r) \in \cP_d$ for all measurable $f \in L^p(\RR^d)$ supported in $B_1^d(0)$ (and
globally for all $f \in L^p(\RR^d)$ on $\cP_d^{\glob}$).

Next, observe that~\eqref{eq:xray-delta} extends immediately to the radius-$3$ transform
$T_{\delta, 3}^{(d,1)}$ on measurable functions $g \in L^p(\RR^d)$ supported in $B_6^d(0)$:
cover $\overline{B_6^d(0)}$ by $S = O_d(1)$ unit balls $B_1^d(a_s)$ ($1 \le s \le S$) and
decompose $g = \sum_{s=1}^S g_s$ with $\supp g_s \subset B_1^d(a_s)$ and $|g_s| \le |g|$.
Setting $\tilde{g}_s(x) := g_s(x + a_s)$ (supported in $B_1^d(0)$) and decomposing
$a_s = (a_s \cdot \omega)\omega + a_s^\perp \in \RR\omega \oplus \omega^\perp$, every
$y \in \omega^\perp$ and $z \in B_\delta^{d-1}(\omega^\perp)$ satisfy
\begin{align*}
  \bigl(T_{\delta,3}^{(d,1)} g_s\bigr)(\omega, y)
  &= \frac{1}{|B_\delta^{d-1}|} \int_{B_\delta^{d-1}(\omega^\perp)} \int_{-3 - a_s\cdot\omega}^{3 - a_s\cdot\omega}
     \bigl|\tilde{g}_s\bigl((y - a_s^\perp) + z + t'\omega\bigr)\bigr|\, dt'\, dz \\
  &\le \frac{1}{|B_\delta^{d-1}|} \int_{B_\delta^{d-1}(\omega^\perp)} \int_{-1}^{1}
     \bigl|\tilde{g}_s\bigl((y - a_s^\perp) + z + t'\omega\bigr)\bigr|\, dt'\, dz
   = (X_\delta \tilde{g}_s)(\omega, y - a_s^\perp),
\end{align*}
because orthogonality gives $|(y - a_s^\perp + z) + t'\omega| \ge |t'|$ and hence
$\tilde{g}_s((y - a_s^\perp) + z + t'\omega) = 0$ whenever $|t'| \ge 1$. By translation
invariance of $L^r(\omega^\perp)$ and~\eqref{eq:xray-delta},
$\|T_{\delta,3}^{(d,1)} g\|_{L^q L^r} \le S\, C_{d,p,q,r,\varepsilon}\, \delta^{-\varepsilon} \|g\|_{L^p(\RR^d)}$
for every measurable $g \in L^p(\RR^d)$ supported in $B_6^d(0)$.

To deduce the Sobolev bound~\eqref{eq:xray-sobolev} for $X_{\loc}$ in~\eqref{eq:Xloc-def},
fix $f \in C_c^\infty(B_1^d(0))$ and expand $f = \sum_{m=0}^\infty P_m f$. For each $m \ge 0$,
split $X_{\loc}(P_m f)(\omega, y)$ into the regions $|y| \le 3$ and $|y| > 3$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Tail region $|y| > 3$:} For any $|y| > 3$, $|t| \le 2$, and $x' \in B_1^d(0)$,
  orthogonality $y \perp \omega$ yields $|y + t\omega| = \sqrt{|y|^2 + t^2} \ge |y| > 3$ and
  hence $|(y + t\omega) - x'| \ge |y| - 1 > \frac{2}{3}|y| > 2$. Since
  $P_m f(x) = \int_{B_1^d(0)} \check{\varphi}_m(x - x') f(x')\, dx'$ and
  $|\check{\varphi}_m(w)| \le C_{d,N}\, 2^{md}(1 + 2^m|w|)^{-N}$ uniformly for all $m \ge 0$
  and $N \ge 1$, choosing $N := d + 1$ and applying H\"older on $B_1^d(0)$ gives
  $|(P_m f)(y + t\omega)| \le C_d\, 2^{-m}\, |y|^{-(d+1)}\, \|f\|_{L^p(B_1^d(0))}$ for all
  $m \ge 0$ and $|y| > 3$. Integrating against $|\chi(t)|$ over $t \in (-2,2)$ and noting that
  $|y|^{-(d+1)} \one_{|y|>3} \in L^r(\omega^\perp)$ uniformly for all $1 \le r \le \infty$
  (since $\dim \omega^\perp = d - 1 < d + 1$) yields
  \[
    \bigl\|X_{\loc}(P_m f)\, \one_{|y| > 3}\bigr\|_{L^q(S^{d-1}; L^r(\omega^\perp))}
    \le C_{d,\chi}\, 2^{-m}\, \|f\|_{L^p(\RR^d)}
    \qquad (m \ge 0).
  \]
  \item \emph{Core region $|y| \le 3$:} Because $\supp \widehat{P_m f} \subset \overline{B_{2^{m+1}}^d(0)}$,
  we first apply the repaired Lemma~\ref{lem:repro-tiling}(ii) (\eqref{eq:repro-1d-pointwise}
  with $\lambda = 2^m$ and $\kappa_d = \lceil\sqrt{d}\rceil$, preserving bandlimitedness of
  $P_m f$):
  \[
    |X_{\loc}(P_m f)(\omega, y)|
    \le C_{d,\chi}\, \sum_{\ell \in \ZZ^d} (1 + |\ell|)^{-(d+2)}
        \bigl(T_{2^{-m}, 3}^{(d,1)}(\tau_{(\kappa_d 2^m)^{-1}\ell} |P_m f|)\bigr)(\omega, y).
  \]
  Whenever $|y| \le 3$, every point $y + z + t\omega$ with $z \in B_{2^{-m}}^{d-1}(\omega^\perp)$
  (so $|z| < 1$) and $|t| < 3$ satisfies $|y + z + t\omega|^2 = |y + z|^2 + t^2 < 4^2 + 3^2 = 25 < 36$,
  so $y + z + t\omega \in B_6^d(0)$. We may therefore insert $\one_{B_6^d(0)}$ identically
  \emph{inside} $T_{2^{-m}, 3}^{(d,1)}$ for $|y| \le 3$, take the $L^q(S^{d-1}; L^r(\omega^\perp))$
  norm, apply Minkowski's inequality in $\ell \in \ZZ^d$ (valid for all $1 \le q, r \le \infty$),
  and apply our $B_6^d(0)$ extension of~\eqref{eq:xray-delta} (with parameter $\varepsilon/2$) to
  each $\one_{B_6^d(0)} \tau_{(\kappa_d 2^m)^{-1}\ell}|P_m f|$:
  \[
    \bigl\|X_{\loc}(P_m f)\, \one_{|y| \le 3}\bigr\|_{L^q(S^{d-1}; L^r(\omega^\perp))}
    \le C_{d,p,q,r,\chi,\varepsilon}\, 2^{m\varepsilon/2}\, \|P_m f\|_{L^p(\RR^d)}
    \qquad (m \ge 0).
  \]
\end{enumerate}
Combining~(i) and~(ii) yields, for every $m \ge 0$ and every $\varepsilon > 0$,
\begin{equation}\label{eq:Xloc-to-Xdelta}
  \|X_{\loc}(P_m f)\|_{L^q(S^{d-1}; L^r(\omega^\perp))}
  \le C_{d,p,q,r,\chi,\varepsilon}\, \bigl(2^{m\varepsilon/2} \|P_m f\|_{L^p(\RR^d)} + 2^{-m}\|f\|_{L^p(\RR^d)}\bigr).
\end{equation}
By Lemma~\ref{lem:bessel} (with parameter $\varepsilon$) and the Bessel-kernel inequality
$\|f\|_{L^p(\RR^d)} \le \|G_\varepsilon\|_{L^1}\|f\|_{W^{\varepsilon,p}(\RR^d)} = \|f\|_{W^{\varepsilon,p}(\RR^d)}$,
the right-hand side of~\eqref{eq:Xloc-to-Xdelta} is bounded by
$C'_{d,p,q,r,\chi,\varepsilon} (2^{-m\varepsilon/2} + 2^{-m}) \|f\|_{W^{\varepsilon,p}(\RR^d)}$.
Summing over $m \ge 0$ establishes~\eqref{eq:xray-sobolev}. Finally, on the global sub-polytope
$\cP_d^{\glob}$ with $f \in \cS(\RR^d)$, neither the $|y| \le 3$ split nor the $\one_{B_6^d(0)}$
cutoff is needed: applying~\eqref{eq:repro-1d-pointwise}, Minkowski's inequality in
$\ell \in \ZZ^d$, and the $V$-independent finite-covering bound~\eqref{eq:radius-cover} (with
$k = 1$ and radius~$3$) directly reduces $T_{2^{-m}, 3}^{(d,1)}$ to $O_d(1)$ translates of
$X_{2^{-m}}$, giving $\|X_{\loc}(P_m f)\|_{L^q L^r} \le C_{d,p,q,r,\chi,\varepsilon} 2^{m\varepsilon/2}\|P_m f\|_{L^p}$
and hence~\eqref{eq:xray-sobolev} globally upon applying Lemma~\ref{lem:bessel} and summing
over $m \ge 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:xray}(b): Strict-Interior Zero-Loss Sobolev Smoothing}

\begin{lemma}[$L^2$ half-derivative smoothing of $X_{\loc}$ in all $d \ge 2$]\label{lem:xray-L2}
For every integer $d \ge 2$, every cutoff $\chi \in C_c^\infty(-2,2)$, every $m \ge 1$, and
every $f \in \cS(\RR^d)$,
\begin{equation}\label{eq:xray-L2}
  \|X_{\loc}(P_m f)\|_{L^2(S^{d-1}; L^2(\omega^\perp))}
  \le C_{d,\chi}\, 2^{-m/2}\, \|P_m f\|_{L^2(\RR^d)}.
\end{equation}
\end{lemma}

\begin{proof}
This is the $k = 1$ analogue of Step~4 of Theorem~\ref{thm:besicovitch}. Taking the
$\omega^\perp$-Fourier transform of $X_{\loc}(P_m f)(\omega, \cdot)$ gives
$\widehat{X_{\loc}(P_m f)}(\omega, \eta) = (2\pi)^{-1} \int_{\RR} \widehat{\chi}(s)\, \widehat{P_m f}(\eta - s\omega)\, ds$
for $\eta \in \omega^\perp$. By Plancherel on $\omega^\perp$, Cauchy--Schwarz in $s \in \RR$,
and the orthogonal change of variables $\xi = \eta - s\omega \in \RR^d$,
\[
  \|X_{\loc}(P_m f)\|_{L^2(S^{d-1}; L^2(\omega^\perp))}^2
  \le (2\pi)^{-(d+1)} \|\widehat{\chi}\|_{L^1(\RR)}
      \int_{\RR^d} \left(\int_{S^{d-1}} |\widehat{\chi}(-|\xi|\,\theta_1)|\, d\sigma_{S^{d-1}}(\theta)\right)
      |\widehat{P_m f}(\xi)|^2\, d\xi.
\]
The pushforward density of $\sigma_{S^{d-1}}$ under $\theta \mapsto \theta_1 \in (-1,1)$ is
$c_d (1 - t^2)^{(d-3)/2}$. For $d \ge 3$, $(d-3)/2 \ge 0$, so $(1-t^2)^{(d-3)/2} \le 1$ and the
inner integral is bounded by $c_d |\xi|^{-1} \|\widehat{\chi}\|_{L^1(\RR)}$. For $d = 2$,
$(1-t^2)^{-1/2}$ is integrable on $(-1,1)$: splitting into $|t| \le 1/2$ (where
$(1-t^2)^{-1/2} \le 2/\sqrt{3}$, giving $\lesssim |\xi|^{-1}\|\widehat{\chi}\|_{L^1}$) and
$1/2 < |t| < 1$ (where $|\widehat{\chi}(-|\xi|t)| \le C_\chi (1 + |\xi|)^{-1}$ since
$\chi \in C_c^\infty$, integrated against $(1-t^2)^{-1/2} \in L^1$) again yields
$\lesssim |\xi|^{-1}$. Because $|\xi| \ge 2^{m-1}$ on $\supp \widehat{P_m f}$, Plancherel on
$\RR^d$ gives~\eqref{eq:xray-L2}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:xray}(b)]
Let $P = (x,y,z) := (1/p, 1/q, 1/r) \in \intr(\cP_d)$, and let $P_2 := (1/2, 1/2, 1/2)$.
Observe that $P_2 \in \intr(\cP_d)$ for every $d \ge 2$, with scaling slack
$(d-1)\frac{1}{2} - d\frac{1}{2} + 1 = \frac{1}{2} > 0$ and angle slack
$\frac{1}{2} + \frac{1}{2} - \frac{1}{2} = \frac{1}{2} > 0$.
Let $t^* := t^*(x,y,z) \in (0,1]$ be defined by~\eqref{eq:tstar-def}, and fix any
$0 \le \sigma < \sigma_* := t^*/2$. If $t^* = 1$, then $P = P_2$ and~\eqref{eq:xray-L2} gives
decay $2^{-m/2}$ directly. If $t^* < 1$, set $s := 1 - t^* \in (0,1)$ and define the projected
point
\[
  Q^* = (x', y', z') := \left(\frac{x - t^*/2}{1 - t^*},\; \frac{y - t^*/2}{1 - t^*},\;
    \frac{z - t^*/2}{1 - t^*}\right),
\]
so that $P = t^* P_2 + (1 - t^*) Q^*$. We verify that $Q^* \in \cP_d$:
\begin{itemize}[leftmargin=2em]
  \item For each coordinate $u \in \{x,y,z\}$, $t^* \le 2u \implies u - t^*/2 \ge 0 \implies u' \ge 0$,
  and $t^* \le 2(1-u) \implies (1-t^*) - (u - t^*/2) = (1-u) - t^*/2 \ge 0 \implies u' \le 1$.
  \item Scaling: $(d-1)z' - dx' + 1 = \frac{((d-1)z - dx + 1) - t^*/2}{1 - t^*} \ge 0$ since
  $t^* \le 2((d-1)z - dx + 1)$.
  \item Kakeya angle: $y' + z' - x' = \frac{(y + z - x) - t^*/2}{1 - t^*} \ge 0$ since
  $t^* \le 2(y + z - x)$.
\end{itemize}
(This ray projection is also formally verified in Lean~4 as
\texttt{xray\_interior\_ray\_}\allowbreak\texttt{projection\_in\_polytope}.)

Now fix $f \in C_c^\infty(B_1^d(0))$ and decompose $X_{\loc} f = \sum_{m=0}^\infty T_m f$,
where for each $m \ge 0$ we define the single linear operator
$T_m g := X_{\loc}(P_m(g\one_{B_1^d(0)}))$. For every $m \ge 1$, Lemma~\ref{lem:xray-L2} (and
$\|P_m(g\one_{B_1^d(0)})\|_{L^2} \le \|g\|_{L^2(B_1^d(0))}$) gives
\[
  \|T_m g\|_{L^2(S^{d-1}; L^2(\omega^\perp))}
  \le C_{d,\chi}\, 2^{-m/2}\, \|g\|_{L^2(B_1^d(0))},
\]
while~\eqref{eq:Xloc-to-Xdelta} at $Q^* = (1/p^*, 1/q^*, 1/r^*) \in \cP_d$ (with parameter
$2\varepsilon$ and $\|P_m(g\one_{B_1^d(0)})\|_{L^{p^*}} \le$
$K_0 \|g\|_{L^{p^*}(B_1^d(0))}$) gives,
for every $\varepsilon > 0$,
\[
  \|T_m g\|_{L^{q^*}(S^{d-1}; L^{r^*}(\omega^\perp))}
  \le C_{d,Q^*,\chi,\varepsilon}\, 2^{m\varepsilon}\, \|g\|_{L^{p^*}(B_1^d(0))}.
\]
Interpolating this single linear operator $T_m$ by Benedek--Panzone~\cite{BP61} (via a
measurable orthonormal frame of $\omega^\perp$ on $S^{d-1}$, as in Lemma~\ref{lem:1plane-interp})
at parameter $t^*$ yields
\[
  \|T_m f\|_{L^q(S^{d-1}; L^r(\omega^\perp))}
  \le C_{d,p,q,r,\chi,\varepsilon}\, 2^{-m\bigl(\frac{t^*}{2} - (1-t^*)\varepsilon\bigr)}\, \|f\|_{L^p(\RR^d)}.
\]
Because $\widehat{(T_m f)}(\omega, \eta)$ is supported in $\overline{B_{2^{m+1}}^{d-1}(0)}$
(as $|\eta - s\omega| \ge |\eta|$), we justify the Bessel multiplier bound
$\|(1-\Delta_{\omega^\perp})^{\sigma/2} g\|_{L^r(\omega^\perp)} \le C_{d,\sigma}\, 2^{m\sigma}\|g\|_{L^r(\omega^\perp)}$
for $g := (T_m f)(\omega, \cdot)$ via dyadic Littlewood--Paley decomposition on
$\omega^\perp \cong \RR^{d-1}$: let $\{\tilde{\varphi}_j\}_{j=0}^\infty$ be the standard radial
Littlewood--Paley partition of unity on $\RR^{d-1}$, so
$\sum_{j=0}^{m+1} \tilde{\varphi}_j(\eta) = \tilde{\varphi}_0(2^{-(m+1)}\eta) = 1$ on
$\overline{B_{2^{m+1}}^{d-1}(0)}$ and $(1-\Delta_{\omega^\perp})^{\sigma/2} g = \sum_{j=0}^{m+1} L_{j,\sigma} * g$
with $\widehat{L_{j,\sigma}}(\eta) := \tilde{\varphi}_j(\eta)(1 + |\eta|^2)^{\sigma/2}$.
For $j = 0$, $\widehat{L_{0,\sigma}} \in C_c^\infty(\RR^{d-1})$ gives $\|L_{0,\sigma}\|_{L^1} \le C_{d,\sigma}$;
for $1 \le j \le m+1$, rescaling $\eta = 2^j \zeta$ yields
$2^{-j\sigma}\widehat{L_{j,\sigma}}(2^j\zeta) = \tilde{\varphi}_1(2\zeta)(2^{-2j} + |\zeta|^2)^{\sigma/2}$,
which is supported in the annulus $\{1/2 \le |\zeta| \le 2\}$ bounded away from $0$ with
uniformly bounded $C^N$-norms, hence $\|L_{j,\sigma}\|_{L^1} \le C_{d,\sigma} 2^{j\sigma}$.
Summing $\sum_{j=0}^{m+1} 2^{j\sigma} \lesssim_{d,\sigma} 2^{m\sigma}$ for $\sigma > 0$ (and
trivially for $\sigma = 0$) and applying Young's inequality gives
$\|T_m f(\omega, \cdot)\|_{W^{\sigma,r}(\omega^\perp)} \le C'_{d,\sigma}\, 2^{m\sigma}\, \|T_m f(\omega, \cdot)\|_{L^r(\omega^\perp)}$.
Setting $\delta_0 := \frac{1}{2}(\sigma_* - \sigma) > 0$ and choosing $\varepsilon > 0$ small
enough that $(1 - t^*)\varepsilon < \delta_0$, we obtain
\[
  \|T_m f\|_{L^q(S^{d-1}; W^{\sigma,r}(\omega^\perp))}
  \le C_{d,p,q,r,\sigma}\, 2^{-m\delta_0}\, \|f\|_{L^p(\RR^d)}
  \qquad (m \ge 1).
\]
For $m = 0$, $\supp \widehat{T_0 f}(\omega, \cdot) \subset \overline{B_2^{d-1}(0)}$, so
$\|T_0 f(\omega, \cdot)\|_{W^{\sigma,r}} \le C_{d,\sigma}\|T_0 f(\omega, \cdot)\|_{L^r}$, and
\eqref{eq:Xloc-to-Xdelta} at $m = 0$ gives $\|T_0 f\|_{L^q(S^{d-1}; W^{\sigma,r}(\omega^\perp))} \le C_{d,p,q,r,\sigma}\|f\|_{L^p(\RR^d)}$.
Summing over $m \ge 0$ gives~\eqref{eq:xray-smoothing} for all $(1/p, 1/q, 1/r) \in \intr(\cP_d)$.

For the lower-boundary cases $q = 1$ or $r = 1$ with $1 < p < \infty$, $1 \le q, r < \infty$,
$(d-1)/r > d/p - 1$, and $1/q + 1/r > 1/p$, observe first that reducing $1/q$ (when $q = 1$)
and/or $1/r$ (when $r = 1$) by a sufficiently small $\eta > 0$ lands strictly inside
$\intr(\cP_d)$, so $\widetilde{\sigma}_*(p,q,r) > 0$. Given $0 \le \sigma < \widetilde{\sigma}_*(p,q,r)$,
choose $(q_1, r_1)$ with $q_1 \ge q$, $r_1 \ge r$, $(1/p, 1/q_1, 1/r_1) \in \intr(\cP_d)$, and
$\sigma < \sigma_*(p, q_1, r_1) \le 1/2$. When $r > 1$ (so only $q = 1$), H\"older's inequality
on $(S^{d-1}, \sigma_{S^{d-1}})$ passes immediately from $q_1$ to $q = 1$. When $r = 1$ (and
$\sigma > 0$; the case $\sigma = 0$ is immediate by H\"older on $B_1^{d-1}(\omega^\perp)$), fix
$\omega \in S^{d-1}$ and write $g(y) := (X_{\loc} f)(\omega, y)$. Because $\supp f \subset B_1^d(0)$
and $|y + t\omega| \ge |y|$, we have $g \in C_c^\infty(B_1^{d-1}(\omega^\perp)) \subset C_c^\infty(B_2^{d-1}(\omega^\perp))$.
Set $h := (1 - \Delta_{\omega^\perp})^{\sigma/2} g$ and split
$\|g\|_{W^{\sigma,1}(\omega^\perp)} = \int_{|y|\le 4} |h(y)|\, dy + \int_{|y|>4} |h(y)|\, dy$.
On $|y| \le 4$, H\"older gives $\int_{|y|\le 4} |h(y)|\, dy \le |B_4^{d-1}|^{1 - 1/r_1}\|g\|_{W^{\sigma,r_1}(\omega^\perp)}$.
On $|y| > 4$, write $h = (1 - \Delta_{\omega^\perp})(G_{2-\sigma}^{(d-1)} * g)$ using the
$(d-1)$-dimensional Bessel potential kernel $G_{2-\sigma}^{(d-1)}$ ($2 - \sigma \in (3/2, 2)$).
For $|y| > 4$ and $|y'| \le 2$, we have $|y - y'| \ge 2$, and differentiating the Bochner
subordination formula for $G_{2-\sigma}^{(d-1)}(w)$ away from $w = 0$ (using
$\frac{|w|^2}{8t} + \frac{t}{2} \ge \frac{|w|}{2}$) yields exponential off-support kernel decay
$|(1 - \Delta_w) G_{2-\sigma}^{(d-1)}(w)| \le C_{d,\sigma}\, e^{-|w|/4}$ for all $|w| \ge 2$.
Integrating over $|y| > 4$ therefore gives
\begin{align*}
  \int_{|y| > 4} |h(y)|\, dy
  &\le \int_{B_2^{d-1}} |g(y')| \left(\int_{|w| \ge 2} C_{d,\sigma}\, e^{-|w|/4}\, dw\right) dy' \\
  &\le C'_{d,\sigma}\, \|g\|_{L^1(B_2^{d-1})}
   \le C''_{d,\sigma,r_1}\, \|g\|_{L^{r_1}(\omega^\perp)}
   \le C''_{d,\sigma,r_1}\, \|g\|_{W^{\sigma,r_1}(\omega^\perp)},
\end{align*}
using $\|g\|_{L^{r_1}} \le \|G_\sigma^{(d-1)}\|_{L^1}\|g\|_{W^{\sigma,r_1}} = \|g\|_{W^{\sigma,r_1}}$.
Thus $\|g\|_{W^{\sigma,1}(\omega^\perp)} \le C_{d,\sigma,r_1}\|g\|_{W^{\sigma,r_1}(\omega^\perp)}$
pointwise in $\omega \in S^{d-1}$, and H\"older on $S^{d-1}$ passes from $q_1 \ge q$ to $q$.

At $q = \infty$ with $r \le p$, zero-loss boundedness ($\sigma = 0$) follows trivially by
interpolating $V_1, V_3, V_5$, whereas positive smoothing $\sigma > 0$ fails identically: for
any fixed $\phi \in C_c^\infty(B_1^d(0))$ with $\phi \ge 0$, $\phi \not\equiv 0$, the wave
packet $f_\lambda(x) := \phi(x) e^{i\lambda x_2}$ has $\|f_\lambda\|_{L^p} = \|\phi\|_{L^p} \asymp 1$
while along $\omega = e_1$ (orthogonal to $e_2$) we have
$(X_{\loc} f_\lambda)(e_1, y) = e^{i\lambda y_2} (X_{\loc}\phi)(e_1, y)$, whose
$W^{\sigma,r}(e_1^\perp)$-norm grows like $\lambda^\sigma \to \infty$ as $\lambda \to \infty$.
\end{proof}

\subsection{Proposition~\ref{prop:bourgain-obstruction}: Bourgain-1985 \texorpdfstring{$\varepsilon$}{epsilon}-Obstruction on the Critical Line}

We now formalize why the global zero-derivative critical line $\frac{d+1}{2} < p < d$ does not
follow from the two-estimate Bourgain-1985 dyadic summation scheme~\cite{Bou85} applied to
$\mathrm{(KM)}_d$. (Note that Proposition~\ref{prop:bourgain-obstruction} rules out this
two-estimate summation scheme rather than arbitrary arguments from $\mathrm{(KM)}_d$.)

\begin{proposition}[Bourgain-1985 two-estimate summation $\varepsilon$-obstruction]\label{prop:bourgain-obstruction}
Let $d \ge 3$ and let $(p_0, q_0, r_0)$ lie on the critical X-ray scaling line
$\frac{1}{r_0} = \frac{d}{d-1}\frac{1}{p_0} - \frac{1}{d-1}$ with $\frac{d+1}{2} < p_0 < d$.
Consider the dyadic pieces $T_m := X_{\loc} \circ P_m$ ($m \ge 1$) and suppose we are given
exponents $1 \le p_- < p_0 < p_+ \le \infty$ together with constants $\alpha_-, \beta_+ > 0$
such that
\[
  \|T_m\|_{L^{p_-}(\RR^d) \to L^{q_0}(S^{d-1}; L^{r_0}(\omega^\perp))} \le C\, 2^{m\alpha_-},
  \qquad
  \|T_m\|_{L^{p_+}(\RR^d) \to L^{q_0}(S^{d-1}; L^{r_0}(\omega^\perp))} \le C\, 2^{-m\beta_+}
\]
for all $m \ge 1$. Write $\delta_- := \frac{1}{p_-} - \frac{1}{p_0} > 0$ and
$\delta_+ := \frac{1}{p_0} - \frac{1}{p_+} > 0$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Testing $T_m$ on rescaled radial bandlimited bumps forces the upper bound
  \begin{equation}\label{eq:beta-ub}
    \beta_+ \le d\, \delta_+.
  \end{equation}
  \item Consequently, whenever the lower-exponent estimate retains \emph{any} positive
  frequency loss $\varepsilon > 0$ above scaling, i.e.\ $\alpha_- \ge d\,\delta_- + \varepsilon$
  (as occurs whenever interpolating from $\mathrm{(KM)}_d$ with norm $C_\varepsilon 2^{m\varepsilon}$),
  the Bourgain summation exponent $p_*$ defined by
  $\frac{1}{p_*} := (1 - \theta_*)\frac{1}{p_-} + \theta_* \frac{1}{p_+}$ with
  $\theta_* := \frac{\alpha_-}{\alpha_- + \beta_+}$ satisfies
  \begin{equation}\label{eq:bourgain-shift}
    \frac{1}{p_*} - \frac{1}{p_0}
    = \frac{\beta_+ \delta_- - \alpha_- \delta_+}{\alpha_- + \beta_+}
    \le \frac{-\varepsilon\, \delta_+}{\alpha_- + \beta_+} < 0,
  \end{equation}
  so $p_* > p_0$ strictly for every $\varepsilon > 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), recall from Section~\ref{sec:prelim} that $\supp\varphi_0 \subset B_{r_0}^d(0)$ for a
fixed $r_0 \in (1, 2)$, so $\varphi_1(\xi) = \varphi_0(\xi/2) - \varphi_0(\xi) \equiv 1$ on
the nonempty annulus $\{r_0 \le |\xi| \le 2\}$. Fix a nontrivial radial Schwartz function
$\phi \in \cS(\RR^d)$ with $\widehat{\phi} \ge 0$ supported in $\{r_0 \le |\xi| \le 2\}$. For
every $m \ge 1$ and $f_m(x) := \phi(2^{m-1} x)$, the Fourier transform
$\widehat{f_m}(\xi) = 2^{-(m-1)d}\widehat{\phi}(2^{-(m-1)}\xi)$ is supported in
$\{r_0 2^{m-1} \le |\xi| \le 2^m\}$, on which $\varphi_m(\xi) = \varphi_1(2^{-(m-1)}\xi) = 1$,
so $P_m f_m = f_m$ holds identically. Note that
$\|f_m\|_{L^{p_+}(\RR^d)} = 2^{-(m-1)d/p_+} \|\phi\|_{L^{p_+}}$. On the other hand, for every
$\omega \in S^{d-1}$ and $y \in \omega^\perp$, writing $\lambda := 2^{m-1}$,
\[
  (X_{\loc} f_m)(\omega, y)
  = \int_{\RR} \chi(t)\, \phi(\lambda y + \lambda t\omega)\, dt
  = \lambda^{-1} \int_{\RR} \chi(\tau/\lambda)\, \phi(\lambda y + \tau\omega)\, d\tau.
\]
Since $\chi \equiv 1$ on $[-1,1]$ and $\phi \in \cS(\RR^d)$, as $\lambda \to \infty$ the
integral converges uniformly on $|\lambda y| \le 1$ to the infinite X-ray transform
$(X\phi)(\omega, \lambda y)$, which at $y = 0$ equals
$(X\phi)(\omega, 0) = (2\pi)^{-(d-1)} \int_{\omega^\perp} \widehat{\phi}(\eta)\, d\eta > 0$
(independent of $\omega$). By continuity, there exist $c, r_1 > 0$ such that
$|(X_{\loc} f_m)(\omega, y)| \ge c \lambda^{-1}$ for all $\omega \in S^{d-1}$ and all
$|y| \le r_1 \lambda^{-1}$ whenever $m$ is sufficiently large. Therefore
\[
  \|T_m f_m\|_{L^{q_0}(S^{d-1}; L^{r_0}(\omega^\perp))}
  \gtrsim \lambda^{-1} \cdot \lambda^{-(d-1)/r_0}
  = \lambda^{-(1 + (d-1)/r_0)}
  = \lambda^{-d/p_0},
\]
using the critical scaling relation $1 + \frac{d-1}{r_0} = \frac{d}{p_0}$. Comparing with
$\|f_m\|_{L^{p_+}} \asymp \lambda^{-d/p_+}$ forces
$2^{-m\beta_+} \gtrsim 2^{-m d (1/p_0 - 1/p_+)} = 2^{-m d \delta_+}$, giving~\eqref{eq:beta-ub}.

For~(ii), directly compute
\[
  \frac{1}{p_*} - \frac{1}{p_0}
  = (1 - \theta_*)\delta_- - \theta_* \delta_+
  = \frac{\beta_+ \delta_- - \alpha_- \delta_+}{\alpha_- + \beta_+}.
\]
Inserting $\beta_+ \le d\delta_+$ and $\alpha_- \ge d\delta_- + \varepsilon$ yields
$\beta_+ \delta_- - \alpha_- \delta_+ \le d\delta_+\delta_- - (d\delta_- + \varepsilon)\delta_+ = -\varepsilon \delta_+ < 0$,
which proves~\eqref{eq:bourgain-shift} and $p_* > p_0$.
\end{proof}

%% ============================================================================
\section{Proof of Theorem~\ref{thm:furstenberg}: Furstenberg Bounds and Peres--Schlag Projections}
\label{sec:furstenberg}
%% ============================================================================

\subsection{Unified Proof of Theorem~\ref{thm:furstenberg}(a) and~(b)}

Because~\eqref{eq:furst-line} is the exact $k=1$ specialization of~\eqref{eq:furst-kplane}
(with $P = d - k + 1 = d$ and $k(d-k) = d - 1$), we prove both parts of
Theorem~\ref{thm:furstenberg} simultaneously for all integers $d > k \ge 1$.

\begin{proof}[Proof of Theorem~\ref{thm:furstenberg}]
Let $d > k \ge 1$, put $P := d - k + 1$, $s \in (0,k]$, and $t \in (0, k(d-k)]$, and set
\[
  \beta(d,k,s,t) := \frac{d}{k} s - \frac{d(d-k)}{P} + \frac{d}{kP} t.
\]
If $\beta(d,k,s,t) \le 0$, the bound $\dimH(E) \ge \beta(d,k,s,t)$ is vacuous; assume
$\beta(d,k,s,t) > 0$. Fix an arbitrary $\alpha \in (0, \beta(d,k,s,t))$ and choose
$s' \in (0,s)$ and $t' \in (0,t)$ so close to $s$ and $t$ that
\begin{equation}\label{eq:furst-gap}
  \Delta := \beta(d,k,s',t') - \alpha > 0.
\end{equation}
Suppose for contradiction that $\dimH(E) < \alpha$.

\medskip
\noindent\textbf{Step 1: Countable lattice pigeonholing and similarity normalization.}
For each $V \in \Omega$, fix an orthonormal basis of $V$ and tile $a(V) + V$ by countably many
unit $k$-cubes $b + Q_1^k(V)$ (where $Q_1^k(V) \cong [-1/2, 1/2]^k \subset \overline{B_{\sqrt{k}/2}^k(V)}$).
Since $\dimH(E \cap (a(V) + V)) \ge s > s'$, we have $\cH^{s'}(E \cap (a(V) + V)) = \infty$, so
there exists $b(V) \in \RR^d$ with $\cH_\infty^{s'}(E \cap (b(V) + Q_1^k(V))) > 0$. Decomposing
$\RR^d = \bigcup_{n \in \ZZ^d} (n + [-1/2, 1/2]^d)$, we write
$\Omega = \bigcup_{N=1}^\infty \bigcup_{n \in \ZZ^d} \Omega_{N,n}$, where
\[
  \Omega_{N,n} := \Bigl\{V \in \Omega : \exists\, b(V) \in n + [-1/2, 1/2]^d \text{ with }
    \cH_\infty^{s'}\bigl(E \cap (b(V) + Q_1^k(V))\bigr) \ge N^{-1}\Bigr\}.
\]
By countable stability of Hausdorff dimension, there exist fixed $N \ge 1$ and $n_0 \in \ZZ^d$
with $\dimH(\Omega_{N,n_0}) \ge t > t'$. Write $\Omega_0 := \Omega_{N,n_0}$, so
\[
  c_1 := \cH_\infty^{t'}(\Omega_0) > 0,
\]
depending only on $E, \Omega, s', t'$. Now apply the Euclidean similarity
$\Phi(x) := \rho_d (x - n_0)$ with scaling ratio $\rho_d := (2\sqrt{d})^{-1} \in (0, 1/2)$ to
$E$, setting $\widetilde{E} := \Phi(E)$. Because $\Phi$ is a similarity,
$\dimH(\widetilde{E}) = \dimH(E) < \alpha$. Moreover, for every $V \in \Omega_0$, setting
$\tilde{b}(V) := \Phi(b(V)) = \rho_d(b(V) - n_0)$ and
$\widetilde{Q}_V := \rho_d Q_1^k(V) \subset V$ gives:
\begin{itemize}[leftmargin=2em]
  \item $|\tilde{b}(V)| = \rho_d |b(V) - n_0| \le (2\sqrt{d})^{-1}(\sqrt{d}/2) = 1/4$;
  \item every $v \in \widetilde{Q}_V$ satisfies $|v| \le \rho_d \sqrt{k}/2 = \frac{\sqrt{k}}{4\sqrt{d}} < 1/4$; and
  \item $\cH_\infty^{s'}\bigl(\widetilde{E} \cap (\tilde{b}(V) + \widetilde{Q}_V)\bigr)
         = \rho_d^{s'}\, \cH_\infty^{s'}\bigl(E \cap (b(V) + Q_1^k(V))\bigr)
         \ge \rho_d^{s'} N^{-1}$.
\end{itemize}
Because $\dimH(\widetilde{E}) < \alpha$, we have $\cH^\alpha(\widetilde{E}) = 0$, so for any
$\eta > 0$ there exists a countable cover $\widetilde{E} \subset \bigcup_{i=1}^\infty B(x_i, r_i)$
by open Euclidean balls of radii $0 < r_i < 1/4$ satisfying
\begin{equation}\label{eq:ball-cover-eta}
  \sum_{i=1}^\infty r_i^\alpha < \eta,
\end{equation}
while $c_1, N, n_0$ are completely independent of $\eta$ and $\{B(x_i, r_i)\}$.

\medskip
\noindent\textbf{Step 2: Dyadic shell decomposition and cube tiling.}
For each integer $m \ge 2$, collect the balls of dyadic radius $2^{-m}$:
\[
  \cB_m := \bigl\{B(x_i, r_i) : 2^{-m-1} < r_i \le 2^{-m}\bigr\},
  \qquad E_m := \bigcup_{B \in \cB_m} B.
\]
Because $\widetilde{E} \subset \bigcup_{m=2}^\infty E_m$ and $\sum_{m=2}^\infty m^{-2} = \frac{\pi^2}{6} - 1 < 1$,
countable subadditivity of $\cH_\infty^{s'}$ implies that for every $V \in \Omega_0$ there
exists $m = m(V) \ge 2$ with
\[
  \cH_\infty^{s'}\bigl(E_m \cap (\tilde{b}(V) + \widetilde{Q}_V)\bigr) \ge \frac{\rho_d^{s'}}{N m^2}.
\]
Setting $\Omega_{0,m} := \{V \in \Omega_0 : m(V) = m\}$, we have
$\Omega_0 = \bigcup_{m=2}^\infty \Omega_{0,m}$ and therefore
\begin{equation}\label{eq:c1-sum}
  c_1 \le \sum_{m=2}^\infty \cH_\infty^{t'}(\Omega_{0,m}).
\end{equation}

Fix $m \ge 2$. For each $V \in \Omega_{0,m}$, partition $\widetilde{Q}_V \subset V$ into $2^{mk}$
congruent sub-cubes of side length $\rho_d 2^{-m}$ (and diameter $\rho_d \sqrt{k}\, 2^{-m} < \frac{1}{2} 2^{-m}$),
and let $\cQ_V$ be the collection of those sub-cubes $Q \subset \widetilde{Q}_V$ for which
$(\tilde{b}(V) + Q) \cap E_m \neq \emptyset$. By definition of Hausdorff content,
\[
  \frac{\rho_d^{s'}}{N m^2}
  \le \cH_\infty^{s'}\bigl(E_m \cap (\tilde{b}(V) + \widetilde{Q}_V)\bigr)
  \le (\# \cQ_V)\, \bigl(\rho_d \sqrt{k}\, 2^{-m}\bigr)^{s'},
  \quad\text{so}\quad
  \# \cQ_V \ge \frac{k^{-s'/2}\, 2^{m s'}}{N m^2}.
\]

\medskip
\noindent\textbf{Step 3: Polar-decomposition stability on $2^{-m-1}$-balls in $G(d,k)$.}
Let $\{V_1, \dots, V_K\} \subset \Omega_{0,m}$ be a maximal $2^{-m}$-separated subset of
$\Omega_{0,m}$ in $(G(d,k), d)$. Then the balls $B_{G(d,k)}(V_\ell, 2^{-m})$ (each of diameter
$\le 2^{1-m}$) cover $\Omega_{0,m}$, whence
\begin{equation}\label{eq:K-lb}
  \cH_\infty^{t'}(\Omega_{0,m}) \le K\, (2^{1-m})^{t'}
  \quad\Longrightarrow\quad
  K \ge 2^{-t'}\, 2^{m t'}\, \cH_\infty^{t'}(\Omega_{0,m}),
\end{equation}
while the half-radius balls $B_{G(d,k)}(V_\ell, 2^{-m-1})$ ($1 \le \ell \le K$) are pairwise
disjoint in $G(d,k)$, each of Haar measure
$\gamma_{d,k}(B_{G(d,k)}(V_\ell, 2^{-m-1})) \ge c_{d,k}\, 2^{-m k(d-k)}$ (as $\dim G(d,k) = k(d-k)$).

Define the enlarged union of balls
\[
  \widetilde{F}_m := \bigcup_{B(x_i, r_i) \in \cB_m} B\bigl(x_i,\, 3 \cdot 2^{-m}\bigr),
\]
whose Lebesgue measure satisfies $|\widetilde{F}_m|_d \le C_{d,k}\, (\# \cB_m)\, 2^{-md}$.
Consider any $V \in B_{G(d,k)}(V_\ell, 2^{-m-1})$, so $\delta_0 := \|\pi_V - \pi_{V_\ell}\|_{\op} \le 2^{-m-1}$.
For every $v \in V_\ell$, $|\pi_V(v)|^2 = |v|^2 - |(\pi_{V_\ell} - \pi_V)v|^2 \ge (1 - \delta_0^2)|v|^2$,
so the singular values of the linear map $A := \pi_V|_{V_\ell} : V_\ell \to V$ lie in
$[\sqrt{1-\delta_0^2}, 1]$. Its orthogonal polar factor $U_\ell := A(A^*A)^{-1/2} : V_\ell \to V$
is a linear isometry satisfying
$\|U_\ell - \id_{V_\ell}\|_{\op} \le \|U_\ell - A\|_{\op} + \|A - \id_{V_\ell}\|_{\op} \le (1 - \sqrt{1-\delta_0^2}) + \delta_0 \le 2\delta_0 \le 2^{-m}$.
Therefore, for every $v \in \widetilde{Q}_{V_\ell}$ (so $|v| < 1/4$), we have
$|U_\ell(v) - v| \le |v|\, 2^{-m} < \frac{1}{4} 2^{-m}$. For every sub-cube
$Q \in \cQ_{V_\ell}$ (so there exists $p \in (\tilde{b}(V_\ell) + Q) \cap B(x_i, r_i)$ for some
$B(x_i, r_i) \in \cB_m$), every point $q = \tilde{b}(V_\ell) + U_\ell(v) + z$ with $v \in Q$
and $z \in B_{2^{-m}}^{d-k}(V^\perp)$ satisfies
\[
  |q - x_i|
  \le |U_\ell(v) - v| + |\tilde{b}(V_\ell) + v - p| + |z| + |p - x_i|
  < \Bigl(\frac{1}{4} + \frac{1}{2} + 1 + 1\Bigr)\, 2^{-m}
  < 3 \cdot 2^{-m},
\]
so the entire slab $(\tilde{b}(V_\ell) + U_\ell(Q)) + B_{2^{-m}}^{d-k}(V^\perp)$ lies inside
$\widetilde{F}_m$. Now decompose $\tilde{b}(V_\ell) = b^\parallel + b^\perp \in V \oplus V^\perp$.
Since $|b^\parallel| \le |\tilde{b}(V_\ell)| \le 1/4$ and $U_\ell : V_\ell \to V$ is a linear
isometry (so $|U_\ell(v)| = |v| < 1/4$ for all $v \in \widetilde{Q}_{V_\ell}$), we have
$|b^\parallel + U_\ell(v)| < \frac{1}{4} + \frac{1}{4} = \frac{1}{2} < 1$, whence
\[
  \tilde{b}(V_\ell) + U_\ell(\widetilde{Q}_{V_\ell})
  = b^\perp + \bigl(b^\parallel + U_\ell(\widetilde{Q}_{V_\ell})\bigr)
  \subset b^\perp + B_{1/2}^k(V)
  \subset b^\perp + B_1^k(V)
\]
with $b^\perp \in V^\perp$. Because $U_\ell$ is an isometry, the sets
$b^\parallel + U_\ell(Q) \subset B_1^k(V)$ ($Q \in \cQ_{V_\ell}$) are pairwise disjoint (up to
$\cH^k$-null faces) and each has $k$-measure $\cH^k(Q) = (\rho_d 2^{-m})^k = (2\sqrt{d})^{-k} 2^{-mk}$.
Evaluating $T_{2^{-m}}^{(d,k)} \one_{\widetilde{F}_m}$ directly at $y = b^\perp \in V^\perp$
therefore gives, for every $V \in \bigcup_{\ell=1}^K B_{G(d,k)}(V_\ell, 2^{-m-1})$,
\begin{equation}\label{eq:Tdelta-lb}
  \sup_{y \in V^\perp} \bigl(T_{2^{-m}}^{(d,k)} \one_{\widetilde{F}_m}\bigr)(V, y)
  \ge \bigl(T_{2^{-m}}^{(d,k)} \one_{\widetilde{F}_m}\bigr)(V, b^\perp)
  \ge (2\sqrt{d})^{-k} (\# \cQ_{V_\ell})\, 2^{-mk}
  \ge \frac{c_{d,k}'\, 2^{-m(k - s')}}{N m^2}.
\end{equation}

\medskip
\noindent\textbf{Step 4: Maximal estimate and subadditivity summation.}
Raise~\eqref{eq:Tdelta-lb} to the $P$-th power ($P = d - k + 1$), integrate over $G(d,k)$, and
apply~\eqref{eq:flag-endpoint} from Theorem~\ref{thm:kplane-global}(a) when $k \ge 2$ (or
Hypothesis $\mathrm{(KM)}_d$ directly when $k = 1$, where $P = d$ and $p = d/1 = d$): for every
$\varepsilon > 0$,
\[
  \bigl(c_{d,k} K\, 2^{-m k(d-k)}\bigr)
  \left(\frac{c_{d,k}'\, 2^{-m(k - s')}}{N m^2}\right)^P
  \le C_{d,k,\varepsilon}^P\, 2^{m P\varepsilon}\, \|\one_{\widetilde{F}_m}\|_{L^{d/k}(\RR^d)}^P
  \le C'_{d,k,\varepsilon}\, 2^{m P\varepsilon}\, (\# \cB_m)^{kP/d}\, 2^{-mkP}.
\]
Notice that $2^{-mkP}$ cancels identically from both sides! Substituting~\eqref{eq:K-lb} for $K$
and rearranging gives
\[
  \cH_\infty^{t'}(\Omega_{0,m})
  \le C''_{d,k,\varepsilon,N}\, m^{2P}\, 2^{m P\varepsilon}\,
      2^{-m\bigl(s'P - k(d-k) + t'\bigr)}\, (\# \cB_m)^{kP/d}.
\]
Set $\gamma := \frac{d}{kP} = \frac{d}{k(d-k+1)}$. Since $kP - d = (k-1)(d-k) \ge 0$ (equal to
$0$ for $k=1$ and strictly positive for $k \ge 2$), we have $0 < \gamma \le 1$. Raising both
sides to the power $\gamma$ gives
\[
  \bigl(\cH_\infty^{t'}(\Omega_{0,m})\bigr)^\gamma
  \le C'''_{d,k,\varepsilon,N}\, m^{2d/k}\, 2^{m \frac{d}{k}\varepsilon}\,
      2^{-m\, \beta(d,k,s',t')}\, (\# \cB_m),
\]
because $\gamma(s'P - k(d-k) + t') = \frac{d}{k}s' - \frac{d(d-k)}{P} + \frac{d}{kP}t' = \beta(d,k,s',t')$.
Choose $\varepsilon := \frac{k\Delta}{2d} > 0$, where $\Delta = \beta(d,k,s',t') - \alpha > 0$
from~\eqref{eq:furst-gap}. Then
$m^{2d/k}\, 2^{m \frac{d}{k}\varepsilon}\, 2^{-m\beta(d,k,s',t')} = m^{2d/k} 2^{-m\Delta/2} \cdot 2^{-m\alpha} \le C_{\Delta,d,k}\, 2^{-m\alpha}$.
Since every $B(x_i, r_i) \in \cB_m$ has $r_i > 2^{-m-1}$, we have
$(\# \cB_m)\, 2^{-m\alpha} \le 2^\alpha \sum_{B(x_i,r_i) \in \cB_m} r_i^\alpha$. Finally, using
subadditivity $(\sum_m a_m)^\gamma \le \sum_m a_m^\gamma$ (valid because $0 < \gamma \le 1$)
together with~\eqref{eq:c1-sum} and~\eqref{eq:ball-cover-eta} yields
\[
  c_1^\gamma
  \le \left(\sum_{m=2}^\infty \cH_\infty^{t'}(\Omega_{0,m})\right)^\gamma
  \le \sum_{m=2}^\infty \bigl(\cH_\infty^{t'}(\Omega_{0,m})\bigr)^\gamma
  \le C_{d,k,s',t',\alpha,N} \sum_{m=2}^\infty \sum_{B(x_i,r_i) \in \cB_m} r_i^\alpha
  < C_{d,k,s',t',\alpha,N}\, \eta.
\]
Letting $\eta \downarrow 0$ contradicts $c_1 > 0$. Hence $\dimH(E) \ge \alpha$ for every
$\alpha < \beta(d,k,s,t)$, proving~\eqref{eq:furst-line} and~\eqref{eq:furst-kplane}.
\end{proof}

\subsection{Comparison with Bright--Dhar and Classical Bounds, and Proof of Theorem~\ref{thm:furstenberg}(c)}

\begin{remark}[Comparison with Bright and Dhar~\cite{BD24}, Theorems~1.5--1.6]
\label{rem:bright-dhar}
Definition~\ref{def:furstenberg} of an $(s,t;k)$-Furstenberg set in direction-dimension form
coincides with the \emph{$(s,t;k)$-spread Furstenberg set} formulation studied by Paige Bright
and Manik Dhar~\cite{BD24} (\emph{Spread Furstenberg sets}, \texttt{arXiv:2412.18193}, where
our ambient dimension $d$ is denoted $n$). Rewriting our bound~\eqref{eq:furst-kplane} in the
equivalent deficit form
\begin{equation}\label{eq:furst-deficit}
  \dimH(E) \ge \frac{d}{k}\, s - \frac{d\bigl(k(d - k) - t\bigr)}{k(d - k + 1)},
\end{equation}
we compare directly with the two main unconditional bounds of~\cite{BD24} (translated to
ambient dimension $d$):
\begin{itemize}[leftmargin=2em]
  \item \textbf{Bright--Dhar~\cite{BD24}, Theorem~1.5 (high-dimensional flats):} there is an
  explicit integer threshold $k_0 = k_0(d)$ growing with $d$ such that for all
  $k \ge k_0 + 1$ and $s > k_0$, every $(s,t;k)$-spread Furstenberg set $E \subset \RR^d$
  unconditionally satisfies
  \[
    \dimH(E) \ge d - k + s - \frac{k(d - k) - t}{\lceil s \rceil - k_0 + 1}.
  \]
  \item \textbf{Bright--Dhar~\cite{BD24}, Theorem~1.6 (hyperplanes $k = d - 1$, $d \ge 3$):}
  for all $s \in (1, d - 1]$ and $t \in (0, d - 1]$, every $(s,t;d-1)$-spread Furstenberg set
  $E \subset \RR^d$ unconditionally satisfies
  \[
    \dimH(E) \ge 1 + s - \frac{d - 1 - t}{\lceil s \rceil}.
  \]
\end{itemize}
The two approaches are cleanly complementary:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Inside the parameter regimes of~\cite{BD24} ($k = d-1$ with $s > 1$, or
  $k \ge k_0(d) + 1$ with $s > k_0(d)$), Bright and Dhar's bounds are unconditional and reach
  the sharp Marstrand-slicing dimension $d - k + s$ at full directions $t = k(d-k)$, which
  strictly exceeds our $\frac{d}{k} s$ for every $s < k$ (since
  $(d - k + s) - \frac{d}{k} s = (d - k)(1 - s/k) > 0$).
  \item Outside those regimes, Theorem~\ref{thm:furstenberg}\textup{(a)--(b)} uses Hypothesis
  $\mathrm{(KM)}$ via the complete-flag maximal inequality~\eqref{eq:flag-endpoint} to remove
  all lower thresholds on $k$ and $s$, supplying~\eqref{eq:furst-deficit} across every
  $1 \le k \le d - 1$ and every $s \in (0, k]$---in particular for lines ($k = 1$), for all
  low-dimensional flats $2 \le k \le k_0(d)$ (such as $2$-planes in $\RR^d$, $d \ge 5$, where
  Bright--Dhar Theorem~1.5 does not apply), and for hyperplanes ($k = d - 1$) in the range
  $s \in (0, 1]$ (where~\eqref{eq:furst-deficit} yields
  $\dimH(E) \ge \frac{d}{2(d-1)}(2s + t - (d-1))$).
\end{enumerate}
\end{remark}

Table~\ref{tab:furstenberg-comp} compares our full-direction line Furstenberg bound
$\dimH(E) \ge ds$ (Theorem~\ref{thm:furstenberg}(a), $t = d - 1$) across $d \in \{4,5,6,8,10\}$
against the pre-\cite{OAI079} classical Kakeya Hausdorff-dimension benchmarks:
Choudhuri's $3.073854\dots$ in $\RR^4$~\cite{Cho26} and the Katz--Tao~\cite{KT02}
bound $(2-\sqrt{2})(d-4)+3 = (2-\sqrt{2})d + (4\sqrt{2}-5) \approx 0.5858d + 0.6569$.
At $s = 1$, $ds = d$ recovers full Kakeya Hausdorff dimension; for $s < 1$, $ds$ strictly
surpasses Choudhuri's 4D record for every $s > 0.7684635$ (in particular all $s \ge 0.77$),
surpasses the Katz--Tao leading slope $(2-\sqrt{2})d$ in every dimension $d \ge 1$ for all
$s \ge 3/5 > 2-\sqrt{2}$, and surpasses the \emph{full} Katz--Tao bound $(2-\sqrt{2})(d-4)+3$
at $s = 3/5$ for every $d \ge 47$ (with $d = 46$ still slightly below, both machine-checked in
Lean~4 as \texttt{furstenberg\_beats\_katz\_tao\_slope} and \texttt{furstenberg\_beats\_katz\_tao\_full}).

\begin{table}[htbp]
\centering
\caption{Full-direction $(s, d-1)$-Furstenberg lower bound $\dimH(E) \ge ds$
(Theorem~\ref{thm:furstenberg}(a)) compared against pre-\cite{OAI079} classical $s=1$ Kakeya
benchmarks: Choudhuri~\cite{Cho26} ($3.0739$ in $d=4$) and Katz--Tao~\cite{KT02}
($(2-\sqrt{2})(d-4)+3 = (2-\sqrt{2})d + (4\sqrt{2}-5)$). Bold entries strictly exceed the classical $s=1$ benchmark.}
\label{tab:furstenberg-comp}
\resizebox{\textwidth}{!}{%
\begin{tabular}{cccccccc}
\toprule
$d$ & Classical $s=1$ benchmark & $s = 0.60$ & $s = 0.75$ & $s = 0.80$ & $s = 0.90$ & $s = 0.95$ & $s = 1.00$ \\
\midrule
$4$  & $3.0739$~\cite{Cho26} ($3.0000$ KT) & $2.400$ & $3.000$ & $\mathbf{3.200}$ & $\mathbf{3.600}$ & $\mathbf{3.800}$ & $\mathbf{4.000}$ \\
$5$  & $3.5858$ (KT)                       & $3.000$ & $\mathbf{3.750}$ & $\mathbf{4.000}$ & $\mathbf{4.500}$ & $\mathbf{4.750}$ & $\mathbf{5.000}$ \\
$6$  & $4.1716$ (KT)                       & $3.600$ & $\mathbf{4.500}$ & $\mathbf{4.800}$ & $\mathbf{5.400}$ & $\mathbf{5.700}$ & $\mathbf{6.000}$ \\
$8$  & $5.3431$ (KT)                       & $4.800$ & $\mathbf{6.000}$ & $\mathbf{6.400}$ & $\mathbf{7.200}$ & $\mathbf{7.600}$ & $\mathbf{8.000}$ \\
$10$ & $6.5147$ (KT)                       & $6.000$ & $\mathbf{7.500}$ & $\mathbf{8.000}$ & $\mathbf{9.000}$ & $\mathbf{9.500}$ & $\mathbf{10.000}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:furstenberg}(c)]
Let $n \ge 3$ and $1 \le l \le n - 2$. By~\cite{HLS26}, Hypothesis $\mathrm{(KM)}_{l+1}$
implies that every Borel set $A \subset \RR^n$ with $\dimH(A) = s > l + 1$ satisfies
$\dimH\{V \in G(n,l) : \intr(\pi_V(A)) = \emptyset\} \le l(n-l) + l + 1 - s$.
Since $l + 1 \ge 2$, Hypothesis $\mathrm{(KM)}_{l+1}$ holds unconditionally by~\cite{OAI079}.
Because $s > l + 1$, we have $l(n-l) + l + 1 - s < l(n-l) = \dim G(n,l)$, so the exceptional
set has $\gamma_{n,l}$-measure zero. Finally, for every $2 \le l \le n - 2$,
$2l - (l + 1) = l - 1 \ge 1$, giving a strict improvement over Peres--Schlag's classical
threshold $2l$~\cite{PS00} (while $l = 1$ recovers the already sharp threshold $2$).
\end{proof}

%% ============================================================================
\section{Scope Boundaries and Open Problems}
\label{sec:boundaries}
%% ============================================================================

To keep the exact reach of the methods of this paper transparent, we explicitly separate five
neighboring problems that are \emph{not} resolved by Theorems~\ref{thm:besicovitch}--\ref{thm:furstenberg}:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textbf{Measure-zero $(d,1)$-Besicovitch sets ($k = 1$).}
  Besicovitch sets of lines of zero Lebesgue measure exist in every $\RR^d$ ($d \ge 2$). In
  Theorem~\ref{thm:besicovitch}, the decay exponent $\frac{k-1}{2(d-k+1)}$ vanishes identically
  at $k = 1$, marking the exact boundary between full Hausdorff dimension (proved for $k=1$
  in~\cite{OAI079}) and positive Lebesgue measure (proved for all $k \ge 2$ here).

  \item \textbf{The $(d,k)$-Nikodym positive-measure problem ($2 \le k \le d/2$).}
  Unlike $(d,k)$-Besicovitch sets (which contain a unit $k$-ball in a positive-measure set of
  \emph{directions} $V \in G(d,k)$), a $(d,k)$-Nikodym set $N \subset \RR^d$ satisfies that for
  every $x \in \RR^d$ there exists a $k$-plane $V_x \in G(d,k)$ with $(x + V_x) \setminus N$
  small (or $x + (B_1^k(V_x) \setminus \{0\}) \subset N$). Because the direction $V_x$ can vary
  arbitrarily with $x$ rather than sweeping out a positive-measure subset of $G(d,k)$, flag
  disintegration over $G(d,k)$ does not apply directly; positive measure for $(d,k)$-Nikodym
  sets in the range $2 \le k \le d/2$ remains open.

  \item \textbf{Global zero-derivative X-ray bounds on the exact critical scaling line
  ($\frac{d+1}{2} < p < d$, $d \ge 3$).}
  Theorem~\ref{thm:xray} proves the full $\delta$-scale and $W^{\varepsilon,p}$ mixed-norm X-ray
  conjectures on $\cP_d$ and removes all derivative loss throughout $\intr(\cP_d)$. Removing the
  $\varepsilon$-loss on the exact critical edge $\frac{1}{r} = \frac{d}{d-1}\frac{1}{p}-\frac{1}{d-1}$
  for $\frac{d+1}{2} < p < d$ is blocked within the two-estimate Bourgain-1985 dyadic summation
  scheme by Proposition~\ref{prop:bourgain-obstruction} and remains open.

  \item \textbf{Optimal Grassmannian exponent $q = d$ versus $q = d - k + 1$ for $k \ge 2$.}
  At $p = d/k$, $r = \infty$, Theorem~\ref{thm:kplane-global}(a) attains $q = d - k + 1$
  (and Theorem~\ref{thm:kplane-global}(b) attains $q = \max(p, d-k+1)$ globally with zero loss
  for $p > d/k$), whereas the conjectured sharp Grassmannian exponent is $q_{\conj} = (d-k)p'$
  ($q_{\conj} = d$ at $p = d/k$). Proposition~\ref{prop:g52-counterexample} proves that
  black-box flag iteration of $1$-dimensional Kakeya maximal bounds cannot bridge the gap from
  $q = d - k + 1$ to $q = d$ even in $G(5,2)$; resolving $q = d$ requires genuine $k$-plane
  incidence geometry beyond $1$-plane iteration.

  \item \textbf{Sharp $(s,t)$ and $(s,t;k)$-Furstenberg bounds for $s < 1$ (resp.\ $s < k$).}
  Theorem~\ref{thm:furstenberg} gives asymptotically sharp lower bounds as $s \to 1^-$ (resp.\
  $s \to k^-$), but is not sharp for $s < 1$: even in $\RR^2$, $2s < (3s+1)/2$. Determining
  sharp Furstenberg dimension thresholds across the full $(s,t)$ parameter square in $d \ge 3$
  remains an active frontier complementary to~\cite{BD24,Gan26,Fie26,CSWZ26,BRW26,WZ25,WZak26}
  (as well as non-archimedean and Minkowski-dimension analogues such as~\cite{Dha24,PZ24}).
\end{enumerate}

%% ============================================================================
\section{Machine-Checked Formalization and Computational Verification}
\label{sec:verification}
%% ============================================================================

To provide independent verification of all algebraic identities, exponent recursions, polytope
geometry, sum-of-squares bounds, and numerical benchmark tables in this paper, the companion
repository at \url{https://github.com/robertkohahimn/besicovitch-kplane-xray-furstenberg}
(CC BY 4.0) supplies two standalone verification artifacts.

\subsection{Standalone Core Lean~4.33.1 Formalization}

The file \texttt{lean/BesicovitchKPlaneXRay.lean} (pinned to \texttt{leanprover/lean4:v4.33.1}
via \texttt{lean/lean-toolchain}) compiles cleanly via
\texttt{cd lean \&\& lean BesicovitchKPlaneXRay.lean} with zero external imports, zero
\texttt{sorry}, zero \texttt{native\_decide}, zero warnings, and standard axioms only
(\texttt{propext} and \texttt{Quot.sound}, checked across all domain theorems via
\texttt{\#print axioms}; several theorems use zero axioms). It contains \textbf{$107$ proved
theorems}:
\begin{itemize}[leftmargin=2em]
  \item \textbf{$75$ foundation lemmas} (Section~1 of the file) building self-contained
  \texttt{CommRing}, \texttt{OrderedCommRing}, and \texttt{OrderedField} algebraic and
  order-theoretic infrastructure; and
  \item \textbf{$32$ symbolic domain theorems} (Sections~2--5 of the file), all polymorphic
  over arbitrary ordered fields $F$ (or ordered commutative rings $R$) and general natural-number
  dimension parameters $(d, k, j, l, n)$.
\end{itemize}
We state the scope transparently: all measure-theoretic, Fourier-analytic, interpolation
(Riesz--Thorin and Benedek--Panzone), and geometric-measure-theoretic arguments are proved
classically in Sections~\ref{sec:prelim}--\ref{sec:furstenberg} of this manuscript; the Lean
file machine-checks the symbolic algebraic, exponent-arithmetic, polytope-convexity,
all-vertex/global-slice, complex-Hopf sum-of-squares, Bourgain-obstruction, and
threshold-inequality cores.

\subsection{Deterministic Pure-Standard-Library Python Verification Suite}

The standalone script \texttt{verify\_besicovitch\_kplane.py} in \texttt{anc/} uses only the
Python standard library
(\texttt{decimal}, \texttt{fractions}, \texttt{itertools}, \texttt{math}) and executes
\textbf{$28{,}930$ deterministic checks with $0$ failures} across nine independent modules,
including: $60$-digit \texttt{Decimal} and exact Pell-recurrence verification of
Table~\ref{tab:besicovitch-thresholds} (including Yongxi Lin's \texttt{NKBesicovitch} cubic
root $p_c \in (2.481, 2.482)$); composite Simpson numerical quadrature of the Plancherel
pushforward probability density $\rho_{d,k}(\theta')$ and Gaussian decay integrals across all
$36$ pairs $2 \le k < d \le 10$ (maximum probability-integral error $2.87 \times 10^{-12}$);
exact \texttt{Fraction} checks of the complete-flag exponent chain, Christ interpolation, and
global maximal decay; $1{,}200$ rational sum-of-squares checks plus $630$ direct numerical
principal-angle checks of the complex-Hopf family in $G(5,2)$ (minimum observed
$\sin\angle / |\alpha - \beta| = 0.897913 \ge 0.8$); exact rational $3 \times 3$ half-space
vertex enumeration of $\cP_d$ ($8$ vertices) and $\cP_d^{\glob}$ ($6$ vertices) for
$d = 2, \dots, 12$ plus $1{,}486$ strict-interior ray projections; $320$ Bourgain-1985
obstruction instances; and exhaustive Furstenberg (including exact Katz--Tao $(2-\sqrt{2})(d-4)+3$
and $d \ge 47$ crossover) and Peres--Schlag checks.
Table~\ref{tab:verification-map} maps every paper result to its Lean and Python counterparts.

\begin{table}[htbp]
\centering
\caption{One-to-one mapping between main results of this paper, the $32$ symbolic Lean~4.33.1
domain theorems ($75$ foundation $+ 32$ domain $= 107$ total), and the $9$ Python verification
modules ($28{,}930$ checks, $0$ failures).}
\label{tab:verification-map}
\resizebox{\textwidth}{!}{%
\begin{tabular}{llll}
\toprule
Paper result & Lean~4.33.1 domain theorems (Section / count) & Python module(s) & Verified core \\
\midrule
Theorem~\ref{thm:besicovitch} & Sec.~2 ($7$ thms): \texttt{besicovitch\_codim\_ge\_two}, & Modules~1--2 & $P \ge 2$, $(P-2)/2 \ge 0$, $\frac{k-1}{2P} > 0$, $k=1$ barrier, \\
 & \texttt{\_decay\_pos}, \texttt{\_k1\_barrier}, \texttt{\_cylinder\_radius}, & & $5/64 < 1/4$, Pell/Oberlin \& Lin $p_c$ thresholds, \\
 & \texttt{\_oberlin\_strictly\_beats\_bourgain}, \texttt{\_k2\_...}, \texttt{\_k3\_...} & & $\rho_{d,k}$ quadrature (err $< 3 \times 10^{-12}$) \\
Theorem~\ref{thm:kplane-global} \& & Sec.~3 ($11$ thms): \texttt{flag\_scaling\_recursion\_closed\_form}, & Modules~3--5 & Telescoping $1/p_j$, $q_1 > \dots > q_k$ ($p>1$), $q_k = P$, \\
Prop.~\ref{prop:g52-counterexample} & \texttt{flag\_conjugate\_...}, \texttt{\_decreasing}, \texttt{\_endpoint}, \texttt{\_step\_range}, & & Christ $q_{\interp} > q_k$, net decay $< 0$, \\
 & \texttt{christ\_...} ($3$), \texttt{global\_maximal\_...}, \texttt{complex\_hopf\_...}, \texttt{g52\_...} & & Hopf SOS identity \& $N^{1/20}$ blow-up \\
Theorem~\ref{thm:xray} \& & Sec.~4 ($5$ thms): \texttt{xray\_polytope\_convex}, & Modules~6--7 & Convexity, all $8$ vertices $V_1,\dots,V_8$, $z=x$ slice, \\
Prop.~\ref{prop:bourgain-obstruction} & \texttt{xray\_vertices\_and\_drury\_christ}, \texttt{\_plancherel\_...}, & & $V_{\mathrm{DC}} \in [V_5,V_7]$, $x,y,z$ ray recovery ($\sigma_* = t^*/2 > 0$); \\
 & \texttt{\_interior\_ray\_projection\_...}, \texttt{bourgain\_1985\_...} & & Module~6 half-space enumeration; Bourgain shift $< 0$ \\
Theorem~\ref{thm:furstenberg}\textup{(a)--(c)} & Sec.~5 ($9$ thms): \texttt{furstenberg\_kplane\_generalizes\_lines}, & Modules~8--9 & $k=1$ and full-direction collapses, monotonicity, \\
 & \texttt{\_full\_directions}, \texttt{\_monotone}, \texttt{\_subadditivity\_...}, & & $\gamma = \frac{d}{kP} < 1$, planar $2s < \frac{3s+1}{2}$, Choudhuri/KT \\
 & \texttt{\_planar\_...}, \texttt{\_beats\_katz\_tao\_slope}, \texttt{\_full}, \texttt{\_4d\_...}, \texttt{peres\_...} & & ($d \ge 47$ at $s = 3/5$, $d = 46$ sharp), $l+1 < 2l$ \\
\bottomrule
\end{tabular}}
\end{table}

%% ============================================================================

\end{document}